\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=27mm,right=27mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\XeTeXversion
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{11}{11}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\DeclareMathSizes{7}{7}{6}{6}
\DeclareMathSizes{6}{6}{6}{6}
\DeclareMathSizes{9}{9}{7}{6}
\DeclareMathSizes{10}{10}{8}{6}
\fi
\ifdefined\XeTeXversion\else\usepackage{microtype}\fi
\usepackage{booktabs,xcolor}
\definecolor{ink}{RGB}{18,57,81}
\definecolor{lake}{RGB}{0,99,102}
\usepackage{hyperref}
\hypersetup{pdfstartpage={},colorlinks=true,linkcolor=ink,citecolor=lake,urlcolor=lake,bookmarksnumbered=true,
pdftitle={Sharp four-cycle supersaturation on q²+q+1 vertices},
pdfauthor={Yeongjun Kim},
pdfsubject={Extremal graphs and four-cycle supersaturation},
pdfkeywords={Four-cycles, supersaturation, extremal graphs, polarity graphs, projective planes, stability}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{plain}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf{1}}
\newcommand{\headingshort}{Four-cycles on $q^2+q+1$ vertices}
\makeatletter
\def\ps@paper{\def\@oddhead{\color{ink}\small\itshape\headingshort\hfil\normalfont\small Yeongjun Kim}
\let\@evenhead\@oddhead\def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\allowdisplaybreaks[2]
\newcommand{\proofheading}[1]{\par\noindent\textit{#1}\enspace\ignorespaces}
\AddToHook{env/proof/begin}{\let\paragraph\proofheading}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Sharp four-cycle supersaturation\\[2pt] on $q^2+q+1$ vertices}\\[10pt]
{\large Yeongjun Kim}\\[4pt]
{\small Department of Mathematics Education, Seoul National University}\\[1pt]
{\small \href{https://orcid.org/0000-0001-8809-2154}{ORCID 0000-0001-8809-2154}
\quad January 2027}
\end{center}
\begin{abstract}
For a power of two $q\ge2$, the maximum number of edges in a
four-cycle-free graph on $N=q^2+q+1$ vertices is $E=q(q+1)^2/2$,
and a polarity graph with $q+1$ absolute points attains it.
Adding a matching of $t$ edges on the absolute points creates
exactly $t(q-1)$ four-cycles, and $q/2$ is the largest possible
size of such a matching. We prove that the construction is optimal
for as long as it exists. For every sufficiently large power of two
$q$ and every integer $1\le t\le q/2$, the minimum number of
four-cycles at $E+t$ edges is $t(q-1)$, and the minimizers are
precisely the graphs just described. This answers affirmatively a
question of He, Ma and Yang (arXiv:1912.00986v1, Question~10.5).

For every sufficiently large even $q$ the same lower bound and the
same equality criterion hold throughout $1\le t\le q/2$, without
assuming that a projective plane of order $q$ exists.
In the range $1\le t<q^{1/8}/30$, He, Ma and Yang had proved the
formula and the classification for large powers of two. In the same
range they had proved, for large even $q$, the lower bound and the
containment of an $E$-edge polarity graph at equality.
We also show that, for every sufficiently large even $q$ and every
integer $t$ with $0\le2t\le q-4$, a graph on $N$ vertices with $E+t$
edges and fewer than $(t+1)(q-1)-1$ four-cycles contains a unique
polarity graph of order $q$. When $q$ is a power of two this
threshold cannot be raised.

The difficulty lies at the end of the interval. At $t=q/2$ the
construction has $q(q-1)/2$ four-cycles, while the recovery of a
polarity graph by stability allows us to delete at most $t+q/8$
edges. We find $O(q)$ vertices meeting every pair with at least two
common neighbors by counting, at the same time, the pairs with no
common neighbor. A second moment of the numbers of four-cycles
through individual edges then lets us destroy all four-cycles with
at most $t+q/200$ deletions.
\end{abstract}
{\small\noindent\textbf{Keywords.} Four-cycles, supersaturation, extremal graphs,
polarity graphs, projective planes, stability.\par}
\section{How far does the matching construction go?}\label{sec:introduction}

Graphs are finite, simple and undirected. Write $e(H)$ for the
number of edges and $N_4(H)$ for the number of four-cycles of a
graph $H$. A cycle is counted once by its edge set and may have
chords, so $N_4(K_4)=3$. Let $\ex(n,C_4)$ be the maximum number of
edges in a $C_4$-free graph on $n$ vertices. For feasible $n,t$ put
\[
 h(n,t)=\min\{N_4(H): |V(H)|=n,\ e(H)=\ex(n,C_4)+t\}.
\]
The supersaturation problem for the four-cycle asks how $h(n,t)$
grows with the number $t$ of extra edges. We study it at vertex
counts for which the number of four-cycles forced by the first extra
edge is known exactly. For how many further edges does the cost per
edge stay the same?

For a positive even integer $q$ put
\[
             k=q+1,\qquad N=q^2+q+1,\qquad E=\tfrac12 qk^2.
\]
F\"uredi proved $\ex(N,C_4)\le E$ for every even $q$ \cite{f83}
and also for all integers $q\ge14$ \cite{f96}. See
\cite[Theorem~1.1 and the preceding discussion]{hmy4}.
For powers of two the classical polarity construction of
Brown~\cite{brown} and Erd\H{o}s, R\'enyi and S\'os~\cite{ers}
attains $E$. A \emph{polarity graph} of order $q$ is obtained by
clearing the diagonal of a symmetric incidence matrix of a
projective plane of order $q$. The points whose diagonal entries
were one are called \emph{absolute}. They have degree $q$, and all
other points have degree $q+1$. Thus a polarity graph has $E$ edges
exactly when it has $q+1$ absolute points. Such a polarity is called
\emph{orthogonal} in \cite[Section~2.3]{hmy4}.

Join two absolute points of an $E$-edge polarity graph by a new
edge. It closes exactly $q-1$ paths of length three. For each
further edge choose two fresh absolute points. Two matching edges on
a common four-cycle would have to be opposite, and the intervening
old edges would join absolute points, which form an independent set.
Hence the last edge costs exactly as much as the first, and $t$
matching edges create $t(q-1)$ four-cycles. After $q/2$ edges just
one absolute point remains unused. Is this matching optimal all the
way to the last pair? A competing graph need not contain a polarity
graph at all. He, Ma and Yang \cite[Question~10.5, p.~38]{hmy1}
(see also \cite[p.~127]{hmy23}) asked whether, for large powers of
two $q$,
\[
                 h(N,t)=t(q-1)\qquad\text{for every }1\le t\le q/2.
\]
The answer is yes, and there are no other minimizers.

\begin{theorem}[Minimum and minimizers for powers of two]\label{fullinterval}
There is an integer $q_0$ such that, for every power of two
$q\ge q_0$ and every integer $1\le t\le q/2$,
\[
       \min_{\substack{|V(H)|=N\\ e(H)=E+t}} N_4(H)=t(q-1).
\]
Equality holds precisely for the graphs obtained from an $E$-edge
polarity graph of order $q$ by adding a matching of $t$ edges on
its absolute points.
\end{theorem}

Only the existence of $q_0$ is asserted. We do not compute a value,
here or in the other theorems of this paper. None of these thresholds
depends on $t$ or on the graph.

For $1\le t<q^{1/8}/30$ Theorem~\ref{fullinterval} is due to He, Ma
and Yang \cite[Theorem~1.9(A)]{hmy4}. Their argument isolates a small
exceptional set, deletes few edges, recovers a polarity graph from
what is left by a stability theorem, and counts the paths that
survive. An argument of Sun \cite{sun} on $N-1$ vertices follows the
same order and, as we show in Proposition~\ref{sunrange}, yields the
range $t\le q^{1/4}/1024$ here. The exceptional sets are small in
these ranges because the number of four-cycles is a small multiple
of $q$. At $t=q/2$ the construction has $q(q-1)/2$ four-cycles, and
they cover all but $q+1$ of the vertices.

We show that even then every pair of vertices with two or more
common neighbors meets one set of $O(q)$ vertices
(Theorem~\ref{blanket}). For this we count two kinds of pairs
together, those with at least two common neighbors and those with
none. Sun \cite[p.~4 and Lemma~3.2]{sun} relates the same two kinds
when the number of four-cycles is a small multiple of $q$ and almost
every vertex lies on none. At $t=q/2$ neither kind is rare, and the
new step is to bound both at once. The set of $O(q)$ vertices may
contain many more edges than we can afford to delete. A second
estimate, on the numbers of four-cycles through single edges, shows
how to destroy all four-cycles by deleting at most $t+q/200$ edges.
Stability then produces the polarity graph, and a count of surviving
paths gives the exact bound.

None of this uses the existence of a plane.

\begin{theorem}[Lower bound and equality for even orders]\label{evenbound}
There is an integer $q_0$ such that the following holds for every
even integer $q\ge q_0$ and every integer $1\le t\le q/2$. Every
graph $H$ on $N$ vertices with $E+t$ edges satisfies
$N_4(H)\ge t(q-1)$. Equality holds if and only if $H$ is obtained
from an $E$-edge polarity graph of order $q$ by adding a matching
of $t$ edges on its absolute points.
\end{theorem}

For general even $q$ we prescribe $E+t$ edges. The inequality
$\ex(N,C_4)\le E$ makes this a supersaturation problem even if
$\ex(N,C_4)<E$. For each $q$ covered by the theorem, equality is
attainable for one, equivalently every, admissible $t$ if and only
if some plane of order $q$ admits a polarity with $q+1$ absolute
points. Indeed, equality supplies such a graph, and its $q+1$
absolute points admit every matching size in the stated interval.
If no such polarity exists, the inequality is strict.
Theorem~\ref{fullinterval} follows from Theorem~\ref{evenbound} and
the field construction in Proposition~\ref{fieldexample}.

\subsection{Why the last pair is hard}\label{sec:endpoint}

Let $q$ be large and even, and let $H$ have $N$ vertices, $E+t$
edges and at most $t(q-1)$ four-cycles. The stability theorem of He,
Ma and Yang \cite[Theorem~3.1]{hmy4} places every $C_4$-free graph on
$N$ vertices with at least $E-q/8$ edges inside a polarity graph. To
use it we may delete at most $t+q/8$ edges of $H$. At $t=q/2$ this is
$5q/8$ edges, and they have to meet up to $q(q-1)/2$ four-cycles.
In the matching construction $q/2$ edges suffice, but nothing in $H$
points to them.

A second difficulty appears only at the very end of the interval.
For distinct vertices $i,j$ let $m_{ij}$ be the number of their
common neighbors, and put
\[
   \epsilon_i=\sum_{j\ne i}(m_{ij}-1)^+,\qquad
   \Delta=\sum_i(2-\epsilon_i)^+ ,
\]
where $x^+=\max\{x,0\}$. A four-cycle has two pairs of opposite
vertices, so $\sum_i\epsilon_i\le4N_4(H)$. Consequently
\begin{equation}\label{endpointshort}
             \Delta\ge2N-4t(q-1).
\end{equation}
To find the $O(q)$ vertices just mentioned we need a positive
proportion of vertices with $\epsilon_i\le1$, that is, a shortfall
$\Delta$ of order $q^2$. We show in Section~\ref{sec:counts} that a
much smaller shortfall would have to be very small indeed. If
$10^{200}\Delta\le q^2$, then
\[
                     \Delta\le4q+10^{-60}q .
\]
When $2t\le q-2$ the right side of \eqref{endpointshort} is at least
$8q-2$, and the two estimates contradict each other. At $2t=q$ it is
$4q+2$. The main terms now agree, and no count of this precision can
decide between them. In this single remaining case a small shortfall
forces one vertex of $H$ to have degree $q$ and every other vertex to
have degree $q+1$. A loop added at the exceptional vertex makes all
row sums of the adjacency matrix equal. Section~\ref{sec:boundary}
shows that the square of the new matrix cannot have the form which
the small shortfall prescribes. The parity of $q$ enters in that
argument.

\subsection{Just above the minimum}

How long does the polarity graph survive when more four-cycles are
allowed? A \emph{replacement} deletes one edge of a graph and
inserts another.

\begin{theorem}[Persistence of the polarity graph]\label{nearminimum}
There is an integer $q_0$ such that the following holds for every
even integer $q\ge q_0$ and every integer $t$ with $0\le2t\le q-4$.
Let $H$ be a graph on $N$ vertices with $E+t$ edges and
\[
                    N_4(H)<(t+1)(q-1)-1 .
\]
Then $H$ contains exactly one polarity graph $Q$ of order $q$, and
$Q$ has $E$ edges. If $N_4(H)=t(q-1)+s$, then at most $\min\{s,t\}$
replacements, all of them outside $Q$, turn $H$ into a graph with
$E+t$ edges and $t(q-1)$ four-cycles.

Suppose in addition that $q$ is a power of two. Then
$(t+1)(q-1)-1$ is the minimum number of four-cycles among the graphs
on $N$ vertices with $E+t$ edges that contain no polarity graph of
order $q$. For every integer $0\le s\le t$ there is a graph on $N$
vertices with $E+t$ edges and $t(q-1)+s$ four-cycles that fewer than
$s$ replacements cannot turn into a graph with $t(q-1)$ four-cycles.
\end{theorem}

For $t=0$ the theorem says that a graph on $N$ vertices with $E$
edges and fewer than $q-2$ four-cycles is itself a polarity graph.
For $t=1$ the threshold is $2q-3$, the value found by He, Ma and Yang
in their theorem on one extra edge recalled below. They also describe
the graphs above this value. For large even $q$, a graph on $N$
vertices with $E+1$ edges and fewer than $q^{9/8}/30$ four-cycles
arises from an $E$-edge polarity graph by inserting $a$ edges and
deleting $a-1$ others, for some $1\le a\le q^{1/8}/30$
\cite[Theorem~8.1]{hmy4}.

For large even $q$ and $1\le t<q^{1/8}/30$ they proved containment of
an $E$-edge polarity graph below $(t+1)q-(t+1)^2$ four-cycles
\cite[Theorem~9.1]{hmy4}. The threshold in Theorem~\ref{nearminimum}
is larger by $t^2+t-1$. The last count in their proof is
$(t+1)(q-2)$, which is smaller than our threshold by $t$. On $N-1$
vertices the same number is the exact threshold, by a result of Sun
\cite[Corollary~4.1]{sun}. For $t\ge1$ and even $q\ge2^{40}(t+1)^4$, a
graph on $N-1$ vertices with $E-q+t$ edges and no spanning $C_4$-free
subgraph with $E-q$ edges has at least $(t+1)(q-2)$ four-cycles, and
this number is attained for powers of two.

The restriction $2t\le q-4$ in Theorem~\ref{nearminimum} comes from
our proof. We return to it in Section~\ref{sec:questions}.

\subsection{Earlier results}\label{sec:earlier}

\paragraph{One extra edge.}
The general supersaturation problem has a long history
\cite{es83,es84}. For four-cycles, the strongest form of the
conjecture of Erd\H{o}s and Simonovits~\cite{es84} recalled by He,
Ma and Yang \cite[pp.~2--3, Conjecture~1.5]{hmy4} was
\[
                     h(n,1)\ge (1+o(1))\sqrt n
                     \qquad(n\longrightarrow\infty).
\]
For $q=2^j$ with $j\ge40$, He, Ma and Yang~\cite{hmy21} proved
$h(N,1)=q-1$, with equality precisely when one joins two absolute
points of an $E$-edge polarity graph. Their result is recalled in
\cite[Theorem~1.6 and Corollary~1.7]{hmy4}. The underlying theorem
applies to even $q\ge10^{12}$ at $E+1$ edges. It gives at least
$2q-3$ four-cycles unless the graph is obtained from an $E$-edge
polarity graph by adding a single edge. In that case the count is
$q-1$, $q$ or $q+1$.

The choice of $N$ matters even for this first edge. Howe, Huffman,
Kohlmeyer and Kruer \cite[Theorem~1.1]{hhkk} prove that along a
strictly increasing sequence of powers of four $q_j$, with
$N_j=q_j^2+q_j+1$, one has $h(N_j+1,1)=o(q_j)$, whereas
$h(N_j,1)=q_j-1$ for large $j$. Ning and Zhai \cite[pp.~1--2]{nz}
report an announcement by He, Ma and Yang that $h(N+1,1)=1$ for
sufficiently large powers of four. See also \cite[p.~1]{hhkk}.
We use neither statement.

\paragraph{Several extra edges.}
For sufficiently large powers of two, He, Ma and Yang proved
$h(N,t)=t(q-1)$ and the matching classification for
$1\le t<q^{1/8}/30$ \cite[Theorem~1.9(A)]{hmy4}. Their Theorem~9.1
concerns sufficiently large even $q$ in the same range of $t$. At
$E+t$ edges it gives the lower bound $t(q-1)$, and it forces
containment of an $E$-edge polarity graph whenever the count is
below $(t+1)q-(t+1)^2$. At the count $t(q-1)$ the graph is therefore
an $E$-edge polarity graph with $t$ added edges, and the argument in
their proof of Theorem~1.9(A) shows that these edges form a matching
on the absolute points. In their range this already gives both
conclusions of Theorem~\ref{evenbound}.

For large powers of two, Theorem~1.9(B) of \cite{hmy4} also gives
the order of magnitude $h(N,t)=\Theta(tq)$ throughout our interval.
What remained was the exact constant and the structure of the
minimizers. For every positive even $q$ and every $t\ge1$ their
Theorem~9.2 gives
\[
        N_4(H)\ge \tfrac12\bigl(tq-\tfrac52q-t\bigr)
        \qquad\bigl(|V(H)|=N,\ e(H)=E+t\bigr),
\]
which is about half of the bound in Theorem~\ref{evenbound} when $t$
is large.

\paragraph{One fewer vertex.}
Sun \cite[Theorem~1.1]{sun} proves that for $t\ge1$ and even
$q\ge2^{40}t^4$, every graph on $N-1$ vertices with at least
$E-q+t$ edges has at least $t(q-1)$ four-cycles. By deleting a
vertex and recovering its neighborhood at equality, we deduce both
conclusions of Theorem~\ref{evenbound} for $1\le t\le q^{1/4}/1024$
in Proposition~\ref{sunrange}. Corollary~4.1 of the same paper is the
counterpart of Theorem~\ref{nearminimum} described above.

Sun also determines the graphs attaining equality on $N-1$ vertices,
where the added edges need not form a matching
\cite[Theorem~4.2]{sun}. If $t\ge1$ edges are added to the graph left
by deleting an absolute point from an $E$-edge polarity graph, the
least number of four-cycles is $t(q-1)$ as long as $t\le3q/2-2$
\cite[Corollary~4.3]{sun}. When edges are added to the polarity graph
itself, Theorem~\ref{linear} ends this range at $t=q/2$. How far the
exact minimum over all graphs extends at $N-1$ vertices is a question
of Sun \cite[Question~12.2]{sun}, which we do not address.

\paragraph{Which minimizers contain a polarity graph?}
Immediately after the minimum question He, Ma and Yang ask for all
integers $t\ge1$ for which every minimizer contains an $E$-edge
polarity graph of order $q$ (see \cite[p.~38]{hmy1},
\cite[p.~29]{hmy4} and \cite[p.~127]{hmy23}).\footnote{The preprints
and the published version use the word ``maximum'' in the sentence
posing this second problem. We interpret attainment of $h(N,t)$
according to its definition as a minimum.}
Theorem~\ref{fullinterval} shows that every $1\le t\le q/2$ has this
property for sufficiently large powers of two. Beyond $q/2$ we make
no general claim.

The problem does not reduce to the bipartite one \cite{nagy}. The
bipartite double cover of $H$ has $2(E+t)=kN-(k-2t)$ edges. This is
less than $kN$, the number of edges in the point-line incidence graph
of a plane of order $q$, which contains no four-cycle.

\subsection{Recovering a polarity graph that was never given}
\label{sec:strategy}

Let $q$ be sufficiently large and even, let $1\le t\le q/2$, and let
$H$ have $N$ vertices, $E+t$ edges and $M=N_4(H)\le t(q-1)$.
We have no prescribed plane and no indication which edges might have
been added.

\paragraph{Why a fixed linear error suffices.}
Suppose that deleting at most $t+q/200$ edges leaves a spanning
$C_4$-free graph $K\subseteq H$. Then $e(K)\ge E-q/200$, and the
stability theorem of He, Ma and Yang \cite[Theorem~3.1]{hmy4} puts
$K$ in a polarity graph $Q$ on the same vertices. We call $Q$ the
\emph{host}. Stability alone leaves two possible losses. Put
\[
 \ell=E-e(Q),\qquad d=|E(Q)\setminus E(H)|,\qquad
 a=|E(H)\setminus E(Q)|=t+\ell+d.
\]
We have $\ell\ge0$ by Lemma~\ref{nucleus}, and
$\ell+d=E-e(H\cap Q)\le q/200$ because $K\subseteq H\cap Q$.
For each of the $a$ edges outside $Q$, at least $q-1$ edge-disjoint
paths of length three join its ends in $Q$. Each missing host edge
can destroy at most one of these paths for that fixed pair of ends.
Closing the surviving paths gives cycles with a unique edge outside
$Q$, so the families counted for different added edges are disjoint.
Consequently
\begin{equation}\label{recoverypreview}
 \begin{aligned}
 M&\ge a(q-1-d)\\
  &=t(q-1)+\ell(q-1)+d(q-1-a).
 \end{aligned}
\end{equation}
Even at $2t=q$ we have $a\le101q/200$, so $q-1-a>0$.
The assumed bound on $M$ forces $\ell=d=0$ and $M=t(q-1)$.
Thus the host has $E$ edges and all of them belong to $H$.
This is the surviving-path argument of He, Ma and Yang
\cite[proofs of Theorems~8.1 and~9.1]{hmy4}. Sun's Theorem~2.8
\cite{sun} is the corresponding inequality at $N-1$ vertices and
also keeps track of missing host edges. The real task is to obtain
$K$ at the stated cost.

\paragraph{A cover of linear size.}
Call a pair of distinct vertices a \emph{repeated pair} if they
have at least two common neighbors. These are the opposite pairs
of \cite[Section~8]{hmy4}. A \emph{cover} is a vertex set meeting
every repeated pair.

\begin{theorem}[Linear cover of the repeated pairs]\label{blanket}
There are absolute constants $b>0$ and $q_0$ with the following
property. Let $q\ge q_0$ be even and let $t$ be an integer with
$0\le 2t\le q$. Let $H$ be a graph on $N$ vertices with $E+t$ edges
and at most $t(q-1)$ four-cycles. There is a set $S$ of at most $bq$
vertices such that
\[
             v,w\notin S,\quad v\ne w
       \quad\Longrightarrow\quad |N_H(v)\cap N_H(w)|\le1 .
\]
The common neighbors in this assertion are counted in $H$ itself.
\end{theorem}

In particular a common neighbor in $S$ counts. Both opposite pairs
of a four-cycle are repeated, and choosing one vertex of $S$ from
each pair gives an edge of the cycle inside $S$. This use of both
opposite pairs appears in Sun \cite[proof of Proposition~3.3]{sun},
who deletes the edges inside a small cover, recovers a host and
then counts paths. We follow the same order. Two things change when
$M$ is of order $q^2$. The cover has linear size and must be found
by a different argument, and it may contain too many edges to delete
them all. Once the classification is known, the $2t$ endpoints of
the matching supply a cover, so the theorem is an intermediate step.
We prove it before any plane is available.

For an integer $C\ge1$ and even $q\ge2^{40}C^4$, Sun
\cite[Lemma~3.2 and proof of Proposition~3.3]{sun} finds a cover of
size at most $172C$ on $N-1$ vertices when there are more than $E-q$
edges and at most $Cq$ four-cycles. The argument there uses a set of
vertices on no four-cycle which contains more than $3q/4$ neighbors
of every vertex outside the exceptional set. At our endpoint the
matching construction has only $q+1$ vertices on no four-cycle.
Their degree sum is at most $(q+1)^2$, so fewer than
$4(q+1)^2/(3q)$ vertices can have that many neighbors among them.

We use the vertices with $\epsilon_i\le1$ instead. By the estimates
of Section~\ref{sec:endpoint} they form a positive proportion of all
vertices. To exploit them we need one more relation. Let $A$ be the
adjacency matrix of $H$ and let $d_i$ be the degree of $i$. For
$i\ne j$ put
\[
     R_{ij}=(m_{ij}-1)^+,\qquad
     U_{ij}=\begin{cases}1,&m_{ij}=0,\\0,&m_{ij}>0,\end{cases}
\]
and let both matrices vanish on the diagonal. With $J$ the all-ones
matrix,
\begin{equation}\label{introcodegree}
      A^2=qI+J-\diag(k-d_i)+R-U .
\end{equation}
Since $A$ commutes with $A^2$, two vertices $i,j$ of equal degree
satisfy $(AR-RA)_{ij}=(AU-UA)_{ij}$. Both identities are the forms on
$N$ vertices of \cite[Lemma~2.1]{sun}. Repeated weight seen from one
end of a pair and not from the other must be balanced by pairs with
no common neighbor. In the matching construction at $t=q/2$ most
vertices have exactly one partner of each kind, so neither relation
can be treated as an error term for the other. We bound both at once
and use a second moment over the products $N_H(i)\times N_H(j)$ to
control how often the same entry is counted. This yields a cover of
size $O(q)$ even when $M$ is of order $q^2$.

\paragraph{Choosing the edges.}
The cover may contain far more edges than we can afford to delete.
After treating vertices of exceptional degree, we select the edges
inside the cover that carry at least $q/2$ four-cycles whose other
two vertices lie outside it. A second moment of these numbers
controls both the cost of the selection and the number of
four-cycles left over. With the final deletions included, the total
cost is at most $t+q/200$.

\subsection{Organization}

Section~\ref{sec:linear} gives the construction, the facts about
polarity graphs that we need, and the deduction from Sun's theorem.
Section~\ref{sec:recovery} states the deletion lemma and derives
Theorems~\ref{fullinterval}, \ref{evenbound} and~\ref{nearminimum}
from it. Sections~\ref{sec:counts}--\ref{sec:removal} prove the
deletion lemma and Theorem~\ref{blanket}: the shortfall estimate,
the cover, and the choice of the edges. Section~\ref{sec:boundary}
excludes the one case of the shortfall estimate that remains at
$2t=q$. Section~\ref{sec:questions} asks what happens just beyond
the ranges of our theorems.

The proofs of Theorems~\ref{fullinterval}, \ref{evenbound}
and~\ref{nearminimum} use one result from the literature, the
stability theorem of He, Ma and Yang \cite[Theorem~3.1]{hmy4}. The
proof of Theorem~\ref{blanket} uses none. Sun's theorems enter only in
the proof of Proposition~\ref{sunrange}, which is not used elsewhere.

Appendix~\ref{sec:formal} describes the Lean proofs of
Theorems~\ref{fullinterval}, \ref{evenbound} and~\ref{nearminimum}
included with this paper. No step of the text relies on them.

\section{The matching construction}\label{sec:linear}

A path of length three between the ends of a new edge gives a
four-cycle. We need two features of this observation. In the
construction we must know exactly how many paths there are. In the
recovery argument some old edges may be missing, and we must know
how many paths a single deletion can destroy.

\subsection{Incidence and adjacency}

We recall the conventions of \cite[pp.~4--5, Sections~2.2--2.3]{hmy4}.
A projective plane of order $q\ge2$ has $N$ points and $N$ lines,
with $k$ points on each line and $k$ lines through each point.
Two distinct points lie on a unique common line, and two distinct
lines meet in a unique point. A polarity is an incidence-reversing
involution interchanging points and lines. Index the lines by their
corresponding points under the polarity. The incidence matrix $D$
is then symmetric, and
\begin{equation}\label{polarinc}
       D\one=k\one,\qquad D^2=qI+J,
\end{equation}
where $\one$ is the all-ones vector and $J=\one\one^{\mathsf T}$.

Conversely, suppose a symmetric zero-one matrix on $N$ labels has
row sums $k$ and distinct rows meet in at most one column.
Fix a row. Each of its $k$ columns occurs in $k-1=q$ other rows.
These $kq=N-1$ occurrences are in different rows, so every other
row meets the fixed row exactly once. Symmetry gives the analogous
assertion for columns. The row supports are the lines of a plane,
and the correspondence between a label and its row is a polarity.
In particular, the matrix conditions just stated suffice to
recover the geometry.

Put $\alpha_x=D_{xx}$ and $\mathcal A=\{x:\alpha_x=1\}$.
The polarity graph $Q$ has adjacency matrix
$A_Q=D-\diag(\alpha)$. Its degrees are $d_Q(x)=k-\alpha_x$.
For $x\ne y$, expanding the square gives
\begin{equation}\label{polarcodeg}
 |N_Q(x)\cap N_Q(y)|=1-(\alpha_x+\alpha_y)(A_Q)_{xy}.
\end{equation}
Thus $Q$ is $C_4$-free. The absolute points form an independent
set, since adjacent absolute points would have two common
incidences. An edge at an absolute point lies in no triangle.
In particular, a pair of distinct vertices has no common neighbor
in $Q$ precisely when it is an edge with one absolute endpoint.

The nonadjacency and path facts below are recorded in
\cite[Lemmas~2.7--2.8]{hmy4}, where they are attributed to
Baer~\cite{baer} and to the earlier work of He, Ma and
Yang~\cite{hmy21}, respectively. For the exact path formula
see also \cite[Proposition~2.3]{sun}.

\begin{lemma}[Paths of length three]\label{polarpaths}
Let $x,y$ be distinct nonadjacent vertices of a polarity graph $Q$
of order $q$, and let $z$ be their unique common neighbor.
The number $p_Q(x,y)$ of paths of length three from $x$ to $y$ is
\begin{equation}\label{pathnumber}
             p_Q(x,y)=k-\alpha_x-\alpha_z-\alpha_y.
\end{equation}
It is at least $q-1$, with equality if and only if $x$ and $y$
are both absolute. For these fixed endpoints the paths are pairwise
edge-disjoint.
\end{lemma}
\begin{proof}
Existence and uniqueness of $z$ follow from \eqref{polarcodeg}.
Retain the loops of $D$ for a moment. By \eqref{polarinc},
$D^3=qD+kJ$, so there are $k$ walks of length three from $x$ to
$y$. A walk using a loop must be one of
\[
        (x,x,z,y),\qquad (x,z,z,y),\qquad (x,z,y,y).
\]
Indeed, a loop in the first, second or third position leaves a
two-step walk from $x$ to $y$, whose intermediate point has to be
$z$. Each displayed walk exists exactly when the point repeated
in it is absolute. Two loops or an immediate reversal would require
$D_{xy}=1$. Thus every walk left after deleting the loops is a
path, proving \eqref{pathnumber}. If $z$ is absolute, both its
neighbors $x,y$ are nonabsolute. Otherwise the two endpoint
indicators can sum to two precisely when both endpoints are
absolute.

For edge-disjointness, consider two paths $xuvy$ and $xu'v'y$.
If $u=u'$, then $v$ and $v'$ are common neighbors of $u$ and $y$,
so $v=v'$. The same argument from the other end applies if $v=v'$.
If the middle edges agree with opposite orientations, then $u,v$
are two common neighbors of $x,y$. An end edge cannot be a middle
edge of the other path, since neither endpoint occurs internally.
This exhausts the ways the paths could share an edge.
\end{proof}

The edge-disjointness argument uses only that the graph is
$C_4$-free and the endpoints are distinct and nonadjacent.
In particular, deleting $d$ edges of $Q$ destroys at most $d$ of
these paths for any one fixed nonedge $xy$. Paths belonging to
different nonedges need not be edge-disjoint.

\subsection{The absolute points in even order}

He, Ma and Yang \cite[equation~(3) and Proposition~2.6]{hmy4}
recall Baer's formula \cite{baer46} for the number of absolute
points, $q+1+s\sqrt q$ for a nonnegative integer $s$. We give the
elementary count needed here. The parity argument also appears in
\cite[Lemma~2.6]{sun}. The common-neighbor description at equality
is recorded in \cite[Proposition~2.9]{hmy4} and attributed there
to F\"uredi~\cite{f88}.

\begin{lemma}[Absolute points in even order]\label{nucleus}
Let $Q$ be a polarity graph of even order $q$. Then $e(Q)\le E$,
with equality if and only if $|\mathcal A|=k$. In that case there
is a unique vertex $\nu$ with $N_Q(\nu)=\mathcal A$. Every other
nonabsolute vertex has exactly one absolute neighbor.
\end{lemma}
\begin{proof}
For a nonabsolute vertex $v$ put $r_v=|N_Q(v)\cap\mathcal A|$.
Equation~\eqref{polarcodeg} says that the graph induced by
$N_Q(v)$ has degree zero at each absolute neighbor and degree one
at each other neighbor. Its vertices of degree one occur in pairs.
Since $|N_Q(v)|=k$ is odd, $r_v$ is odd and positive.

Write $b=|\mathcal A|$. Counting edges out of the independent set
$\mathcal A$ gives $bq=\sum_{v\notin\mathcal A}r_v\ge N-b$.
Therefore $b\ge\lceil N/k\rceil=q+1$. The degree sum is
\begin{equation}\label{absolutecount}
             2e(Q)=Nk-b=2E+k-b.
\end{equation}
This proves the edge bound and its equality condition.

Suppose $b=k$. There are $N-k=q^2$ nonabsolute vertices. Counting
incidences and then ordered pairs of distinct absolute points gives
\[
 \sum_{v\notin\mathcal A}(r_v-1)=kq-q^2=q,\qquad
 \sum_{v\notin\mathcal A}r_v(r_v-1)=k(k-1)=kq.
\]
In the second sum each ordered pair has a unique common neighbor,
which is nonabsolute. Hence
\[
 \sum_{v\notin\mathcal A}(r_v-1)(k-r_v)=kq-kq=0.
\]
Every summand is nonnegative, so each $r_v$ is $1$ or $k$.
The first sum shows that exactly one $r_v$ is $k$, since
$k-1=q$. This proves both assertions about the neighbors.
\end{proof}

When $e(Q)=E$ we call $\nu$ the \emph{nucleus} of $Q$. Its polar line
consists of the absolute points. In this case put
\[
            W_x=N_Q(x)\setminus\{\nu\}\qquad(x\in\mathcal A).
\]
These sets have size $q-1$ and partition the nonabsolute vertices
other than $\nu$. In particular the sets $\{x\}\cup W_x$, for
$x\in\mathcal A$, partition $V(Q)\setminus\{\nu\}$ into $k$ sets of
size $q$.

\subsection{Adding several edges}

For distinct vertices $x,y$ of a graph $G$ let $p_G(x,y)$ be the
number of paths of length three from $x$ to $y$ in $G$. For a spanning
subgraph $G\subseteq H$, let $M_{\ge2}(H,G)$ count four-cycles in $H$
using at least two edges outside $G$.
Partitioning the cycles according to their number of such edges gives
\begin{equation}\label{singlecount}
 N_4(H)=N_4(G)+
 \sum_{\{x,y\}\in E(H)\setminus E(G)}p_G(x,y)+M_{\ge2}(H,G).
\end{equation}
In the sum, choose either order of the ends of each edge. Removing
the unique edge outside $G$ from a cycle counted there leaves a
path in $G$ in that order. Conversely, the edge closes every such
path, and a chord has no effect on this correspondence.

The matching construction is the one used by He, Ma and Yang
\cite[Theorem~1.9(A) and its proof]{hmy4}. We record its full range
for a graph already containing the polarity graph.

\begin{theorem}[Count for the matching construction]\label{linear}
Let $q$ be even and $Q$ a polarity graph of order $q$ with $E$ edges.
Adding a matching of $t$ edges on its absolute points gives exactly
$t(q-1)$ four-cycles, for every integer $1\le t\le q/2$.
Conversely, if adding $t$ edges to $Q$ gives this count, the added
edges form such a matching.
\end{theorem}
\begin{proof}
Suppose first that the added edges form a matching on $\mathcal A$.
There are $k=q+1$ absolute points, so we can choose $2t$ distinct
ones and pair them even when $2t=q$. A four-cycle using two matching
edges would have them in opposite positions. Both intervening edges
would then be edges of $Q$ between absolute points, an impossibility.
Since $Q$ is $C_4$-free, every four-cycle uses exactly one matching
edge. Each term in the sum in \eqref{singlecount} is $q-1$ by
Lemma~\ref{polarpaths}.

Conversely, suppose that adding $t$ edges gives exactly $t(q-1)$
four-cycles. Every term in the sum in \eqref{singlecount} is at
least $q-1$. Equality requires that all terms attain this lower
bound and that $M_{\ge2}(H,Q)=0$. Lemma~\ref{polarpaths} puts both
ends of every new edge in $\mathcal A$. If two new edges $xy,yw$
shared $y$, the nucleus would give the additional four-cycle
$x,y,w,\nu,x$ of Figure~\ref{fig:chord}. The edge $y\nu$ is an
allowed chord. Thus the new edges are pairwise disjoint.
\end{proof}

\begin{center}
\begin{minipage}{0.96\linewidth}
\centering
\refstepcounter{figure}\label{fig:chord}
\setlength{\unitlength}{1pt}
\begin{picture}(350,104)
\put(20,19){\line(1,2){32}}
\put(52,83){\line(1,0){76}}
\put(128,83){\line(1,-2){32}}
\put(20,19){\line(4,3){32}}
\put(52,43){\line(1,0){76}}
\put(128,43){\line(4,-3){32}}
\put(90,65){\makebox(0,0){$\vdots$}}
\put(219,51){\line(3,-2){48}}
\put(267,19){\line(3,2){48}}
{\color{lake}\multiput(267,20)(0,4){16}{\line(0,1){2}}}
{\color{ink}\linethickness{1.5pt}
\put(20,19){\line(1,0){140}}
\qbezier(219,51)(243,67)(267,83)
\qbezier(267,83)(291,67)(315,51)}
\put(20,19){\circle*{4}}\put(160,19){\circle*{4}}
\put(52,83){\circle*{4}}\put(128,83){\circle*{4}}
\put(52,43){\circle*{4}}\put(128,43){\circle*{4}}
\put(20,8){\makebox(0,0){$x$}}\put(160,8){\makebox(0,0){$y$}}
\put(52,95){\makebox(0,0){$u_1$}}\put(128,95){\makebox(0,0){$v_1$}}
\put(52,32){\makebox(0,0){$u_{q-1}$}}\put(128,32){\makebox(0,0){$v_{q-1}$}}
\put(219,51){\circle*{4}}\put(315,51){\circle*{4}}
\put(267,83){\circle*{4}}\put(267,19){\circle*{4}}
\put(208,51){\makebox(0,0){$x$}}\put(326,51){\makebox(0,0){$w$}}
\put(267,95){\makebox(0,0){$y$}}\put(267,8){\makebox(0,0){$\nu$}}
\end{picture}
\par\smallskip
\small\raggedright
\textbf{\figurename~\thefigure.} The heavy edges are new. On the
left, $xy$ closes $q-1$ old paths, of which the first and last are
shown. On the right, two incident new edges create another four-cycle
through the nucleus. The dashed chord belongs to $Q$.
\end{minipage}
\end{center}

\begin{corollary}[Vertices on a four-cycle]\label{cyclesupport}
In the matching construction exactly $2tq$ vertices lie on a
four-cycle. At $t=q/2$ the remaining $q+1$ vertices consist of
the nucleus, the unmatched absolute point and its $q-1$ neighbors
other than the nucleus.
\end{corollary}
\begin{proof}
Fix a matching edge $xy$. On each old path $xuvy$ the internal
vertices are nonabsolute by independence of $\mathcal A$. Neither
can be $\nu$, since they are adjacent to each other and all
neighbors of $\nu$ are absolute. Thus $u\in W_x$ and $v\in W_y$.
The $q-1$ paths have different first edges and different last edges
by Lemma~\ref{polarpaths}. They use every vertex of $W_x$ and every
vertex of $W_y$ exactly once. Equivalently, the old edges between
$W_x$ and $W_y$ form a perfect matching.

The cycles belonging to $xy$ therefore use exactly the two sets
$\{x\}\cup W_x$ and $\{y\}\cup W_y$. Different matching edges use
disjoint sets of this form, each of size $q$. Theorem~\ref{linear}
accounts for all four-cycles, proving the count and the description
of the complement.
\end{proof}

This example also distinguishes finding a cover from choosing
edges to delete. Every repeated pair occurs as an opposite pair
of some four-cycle. Each such pair in our example contains a
matching endpoint, so the matching endpoints form a cover.
The larger set $S=\mathcal A\cup\{\nu\}$ is also a cover.
There are $t+k$ edges inside $S$. Each of the $t$ matching edges
belongs to $q-1$ four-cycles with their other two vertices outside
$S$, while the $k$ edges at $\nu$ belong to none. Deleting all
$t+k$ edges would leave $E-k$ edges, below the stability threshold
$E-q/8$.

\subsection{A construction over a field of characteristic two}

\begin{proposition}[Construction over a field of characteristic two]\label{fieldexample}
For every power of two $q\ge2$ there is a polarity graph of order
$q$ with $E$ edges. For every integer $0\le t\le q/2$ there is
therefore a graph on $N$ vertices with $E+t$ edges and $t(q-1)$
four-cycles.
\end{proposition}
\begin{proof}
Use the one-dimensional subspaces of $\F_q^3$ as points and take
the symmetric bilinear form
\[
 B\big((X,Y,Z),(X',Y',Z')\big)=XX'-YZ'-ZY'.
\]
Its matrix has determinant $-1$, so taking orthogonal complements
defines a polarity. There are $(q^3-1)/(q-1)=N$ points. Each polar
line contains $(q^2-1)/(q-1)=k$ points, and two distinct polar lines
meet in a single point because their defining linear equations are
independent.

For explicit coordinates write
\[
 o=[0:1:0],\qquad r_a=[1:a:0],\qquad p_{a,b}=[a:b:1]
 \qquad(a,b\in\F_q).
\]
These are all the points, with no repetitions. Substitution into
$B=0$ gives the rows of the incidence matrix as
\begin{equation}\label{affinepolars}
\begin{aligned}
 o^\perp&=\{o\}\cup\{r_s:s\in\F_q\},\\
 r_a^\perp&=\{o\}\cup\{p_{a,s}:s\in\F_q\},\\
 p_{a,b}^\perp&=\{r_a\}\cup\{p_{s,as-b}:s\in\F_q\}.
\end{aligned}
\end{equation}
The absolute point equation is $X^2-2YZ=0$. In characteristic two
this is $X=0$, giving exactly $o$ and the $q$ points $p_{0,b}$.
Their line is the polar of $r_0$. Clearing the diagonal gives
$E$ edges by \eqref{absolutecount}. Apply Theorem~\ref{linear} for
$t\ge1$ and take the polarity graph itself for $t=0$. Relabeling
the points by any prescribed set of $N$ vertices preserves both
counts.
\end{proof}

\subsection{A deduction from Sun's theorem on one fewer vertex}\label{sec:sun}

At $N-1$ vertices Firke, Kosek, Nash and Williford~\cite{fknw}
proved the upper bound $E-q$ for the extremal number when $q$ is
even, with equality for powers of two. Sun's theorem uses this
numerical benchmark for every even $q$ in its range. It is stated at
$N-1$ vertices, and the passage to $N$ is ours. The degree sum
supplies a vertex of degree at most $q$, the case of extra edges
fixes its degree as $q$, and Sun's triangle argument
\cite[Proposition~2.7]{sun} then identifies its neighborhood with
that of the deleted absolute point.

\begin{proposition}[The range obtained from $N-1$ vertices]\label{sunrange}
Let $q$ be even and let $1\le t\le q^{1/4}/1024$ be an integer.
Every graph $H$ on $N$ vertices with $E+t$ edges has at least
$t(q-1)$ four-cycles. Equality holds precisely for the matching
extensions in Theorem~\ref{evenbound}.
\end{proposition}
\begin{proof}
Since $1024=2^{10}$, the condition on $t$ is equivalent to
$t\ge1$ and $2^{40}t^4\le q$. In particular $2t\le q$.
We first spell out the input on $N-1$ vertices. By
\cite[Theorem~1.1, p.~3]{sun}, a graph $G$ on $N-1$ vertices with
at least $E-q+t$ edges has at least $t(q-1)$ four-cycles.
If $G$ has more than $E-q+t$ edges, the inequality is strict, as in the
proof of \cite[Theorem~1.1, p.~16]{sun}. Indeed the bound is positive,
so $G$ has a four-cycle. We can first delete an edge of that cycle and
then reduce to exactly $E-q+t$ edges.

At equality $G$ has $E-q+t$ edges. Theorem~1.2 of \cite{sun} says
that, for every integer $C\ge1$ and even $q\ge2^{40}C^4$, a graph on
$N-1$ vertices with $E-q+r$ edges, $r\ge1$, and at most $Cq$
four-cycles has a unique smallest set of edges meeting every
four-cycle, and that the size of this set lies between $r$ and $C$.
We take $C=r=t$, which is allowed since $t(q-1)\le tq$, and obtain a
set of exactly $t$ edges meeting every four-cycle of $G$. Removing it
leaves a $C_4$-free graph with $E-q$ edges. By \cite[Theorem~1.4]{sun}
this graph is $P-p$ for an $E$-edge polarity graph $P$ and an absolute
point $p$. In particular $P-p\subseteq G$. We shall recover the
missing point before applying the matching criterion.

Now return to $H$. Its degree sum gives
\[
             \sum_{x\in V(H)}(k-d_H(x))=k-2t>0.
\]
Choose $v$ with $d_H(v)\le q$. Then $e(H-v)\ge E-q+t$, so
\[
             N_4(H)\ge N_4(H-v)\ge t(q-1).
\]
At equality $d_H(v)=q$ by strictness for more edges, and no
four-cycle of $H$ contains $v$. Take $P,p$ as above for $G=H-v$
and write $G_0=P-p$. We have to prove that
$T=N_H(v)$ is exactly $N_P(p)$.

Use the auxiliary graph from the proof of
\cite[Proposition~2.7, pp.~10--11]{sun}. Its vertices are those of
$G_0$, and two distinct vertices are adjacent in it when they have
no common neighbor in $G_0$. Write $Y_p=N_P(p)$. Any two vertices
of $Y_p$ had $p$ as their unique common neighbor in $P$, so $Y_p$
is an auxiliary clique. An auxiliary edge outside $\binom{Y_p}{2}$
was already a pair with no common neighbor in $P$, since deleting
$p$ could remove a common neighbor only for a pair in $Y_p$.
By \eqref{polarcodeg}, such an edge belongs to $G_0$ and joins an
absolute point to a nonabsolute point.

These latter edges form a bipartite graph. Every auxiliary
triangle consequently has an edge with both ends in $Y_p$.
If the third vertex were outside $Y_p$, its two incident edges
in the triangle would belong to $G_0$. It would be a common
neighbor in $G_0$ of the ends of the first edge, a contradiction.
Thus every auxiliary triangle lies in $Y_p$.

No pair of vertices of $T$ has a common neighbor in $G_0$, since
such a neighbor would complete a four-cycle through $v$ in $H$.
Hence $T$ is an auxiliary clique of size $q\ge3$. Each of its
vertices belongs to an auxiliary triangle, giving $T\subseteq Y_p$.
Both sets have size $q$, so $T=Y_p$. Identifying $v$ with $p$ now
gives $P\subseteq H$. Theorem~\ref{linear} proves the necessity
of the matching condition and its converse.
\end{proof}

\newcommand{\PrintPaperBibliography}{%
\begin{thebibliography}{99}

\bibitem{baer}
R. Baer, \emph{Null systems in projective space},
Bull. Amer. Math. Soc. \textbf{51} (1945), 903--906.

\bibitem{baer46}
R. Baer, \emph{Polarities in finite projective planes},
Bull. Amer. Math. Soc. \textbf{52} (1946), 77--93.

\bibitem{brown}
W. G. Brown, \emph{On graphs that do not contain a Thomsen graph},
Canad. Math. Bull. \textbf{9} (1966), 281--285.

\bibitem{ers}
P. Erd\H{o}s, A. R\'enyi and V. T. S\'os,
\emph{On a problem of graph theory},
Studia Sci. Math. Hungar. \textbf{1} (1966), 215--235.

\bibitem{es83}
P. Erd\H{o}s and M. Simonovits,
\emph{Supersaturated graphs and hypergraphs},
Combinatorica \textbf{3} (1983), 181--192.

\bibitem{es84}
P. Erd\H{o}s and M. Simonovits,
\emph{Cube-supersaturated graphs and related problems},
in \emph{Progress in Graph Theory} (Waterloo, Ont., 1982),
Academic Press, Toronto, 1984, 203--218.

\bibitem{fknw}
F. A. Firke, P. M. Kosek, E. D. Nash and J. Williford,
\emph{Extremal graphs without $4$-cycles},
J. Combin. Theory Ser. B \textbf{103} (2013), 327--336.

\bibitem{f83}
Z. F\"uredi, \emph{Graphs without quadrilaterals},
\href{https://doi.org/10.1016/0095-8956(83)90018-7}{J. Combin. Theory Ser. B \textbf{34} (1983), 187--190}.

\bibitem{f88}
Z. F\"uredi, \emph{Quadrilateral-free graphs with maximum number
of edges}, preprint (1988), as cited in \cite{hmy4}.

\bibitem{f96}
Z. F\"uredi, \emph{On the number of edges of quadrilateral-free graphs},
\href{https://doi.org/10.1006/jctb.1996.0052}{J. Combin. Theory Ser. B \textbf{68} (1996), 1--6}.

\bibitem{hmy1}
J. He, J. Ma and T. Yang,
\emph{Stability and supersaturation of $4$-cycles},
\href{https://arxiv.org/pdf/1912.00986v1}{arXiv:1912.00986v1}
(2019). Question~10.5 appears on p.~38.

\bibitem{hmy21}
J. He, J. Ma and T. Yang,
\emph{Some extremal results on $4$-cycles},
\href{https://doi.org/10.1016/j.jctb.2021.01.007}{J. Combin. Theory Ser. B
\textbf{149} (2021), 92--108}.

\bibitem{hmy4}
J. He, J. Ma and T. Yang,
\emph{Some exact results on $4$-cycles: stability and supersaturation},
\href{https://arxiv.org/pdf/1912.00986v4}{arXiv:1912.00986v4}
(2021). Numbers of theorems and pages under this entry refer to
version~4. Published as \cite{hmy23}.

\bibitem{hmy23}
J. He, J. Ma and T. Yang,
\emph{Some exact results on $4$-cycles: stability and supersaturation},
\href{https://doi.org/10.4208/csiam-am.SO-2021-0006}{CSIAM Trans.
Appl. Math. \textbf{4} (2023), no.~1, 74--128}.

\bibitem{hhkk}
W. Howe, G. Huffman, J. Kohlmeyer and L. Kruer,
\emph{Four-cycles one edge above the extremal threshold},
preprint, \href{https://hexagonmath.org/pdf/2611.00751v1}{Hexagon 2611.00751v1}
(2026).

\bibitem{lean}
Y. Kim, \emph{Sharp four-cycle supersaturation on $q^2+q+1$ vertices},
Lean~4 source, revision
\texttt{11e2062c7421c4f3a1647ee47ee0472bce407daf}.
\url{https://github.com/yeongjun-math/grid-hmy-2b-v1-lean/tree/11e2062c7421c4f3a1647ee47ee0472bce407daf}.

\bibitem{nagy}
Z. Nagy, \emph{Supersaturation of $C_4$: From Zarankiewicz towards
Erd\H{o}s--Simonovits--Sidorenko},
European J. Combin. \textbf{75} (2019), 19--31.

\bibitem{nz}
B. Ning and M. Zhai,
\emph{Counting substructures and eigenvalues II: quadrilaterals},
\href{https://doi.org/10.37236/12725}{Electron. J. Combin.
\textbf{32}(4) (2025), \#P4.1}. Pages under this entry refer to the
preprint version
\href{https://arxiv.org/pdf/2112.15279v1}{arXiv:2112.15279v1} (2021).

\bibitem{sun}
Z. Sun, \emph{Four-cycle supersaturation and polarity stability
at $q^2+q$ vertices},
preprint, \href{https://hexagonmath.org/pdf/2611.00176v2}{Hexagon 2611.00176v2}
(2026).

\end{thebibliography}%
}

\section{Recovering the host at and just above the minimum}\label{sec:recovery}

We now deduce the main theorems from a single statement about
deletions, Lemma~\ref{rem}, whose proof occupies
Sections~\ref{sec:counts}--\ref{sec:boundary}. The allowance of
$q/200$ edges in that lemma is the same for every $t$, including
$2t=q$.

\begin{lemma}[Deletion lemma]\label{rem}
There is an integer $q_0$ such that the following holds for every
even $q\ge q_0$. Let $t$ be an integer and let $H$ be a graph on $N$
vertices with $E+t$ edges. Suppose that one of the following
conditions holds.
\begin{enumerate}
\item $0\le2t\le q$ and $N_4(H)\le t(q-1)$.
\item $0\le2t\le q-4$ and $N_4(H)\le(t+1)(q-1)$.
\end{enumerate}
Then $H$ has a spanning $C_4$-free subgraph $K$ with
\begin{equation}\label{removalaccuracy}
                         e(K)\ge E-q/200.
\end{equation}
\end{lemma}

The first condition serves Theorems~\ref{fullinterval}
and~\ref{evenbound}, and the second serves
Theorem~\ref{nearminimum}. Both are covered by
Definition~\ref{candidate}. The edges to delete are chosen in
Section~\ref{sec:removal}, using the cover of Section~\ref{sec:cover}.
The last input to the proof is Lemma~\ref{fewimpossible}, which is
proved in Section~\ref{sec:boundary}.

\begin{lemma}[Stability]\label{stab}
There is an integer $q_0$ such that, for every even $q\ge q_0$,
every $C_4$-free graph on $N$ vertices with at least $E-q/8$ edges
lies in a unique polarity graph of order $q$ on the same vertices.
\end{lemma}

This is the stability theorem of He, Ma and Yang
\cite[Theorem~3.1]{hmy4} with $c=1/4$ in their threshold
$E-cq/2$. Only containment will be needed. The graph $K$ of
Lemma~\ref{rem} has at least $E-q/200$ edges, so it lies in a
polarity graph of order $q$.

\subsection{Eliminating both losses}

Suppose we have a host $Q$ containing $K$. We must still account
for the possible difference $E-e(Q)$ and for any edges of $Q$ missing
in $H$. A single inequality, announced in \eqref{recoverypreview},
will eliminate both losses. It is the surviving-path argument of He,
Ma and Yang \cite[proofs of Theorems~8.1 and~9.1]{hmy4}. Compare also
\cite[Theorem~2.8]{sun}.

\begin{lemma}[Surviving paths]\label{recoverprice}
Let $q\ge100$ be even, let $t$ be an integer with $0\le2t\le q$, let
$H$ have $N$ vertices and $E+t$ edges, and let $Q$ be a polarity graph
of order $q$ on the same vertices. Put
\[
 \ell=E-e(Q),\qquad d=|E(Q)\setminus E(H)|,\qquad
 a=|E(H)\setminus E(Q)|.
\]
Suppose $e(H\cap Q)\ge E-q/200$. Then $\ell\ge0$,
$a=t+\ell+d\le101q/200$ and
\begin{equation}\label{survivingbound}
 N_4(H)\ge t(q-1)+\ell(q-1)+d(q-1-a).
\end{equation}
If in addition $N_4(H)\le t(q-1)$, then $\ell=d=0$ and
$N_4(H)=t(q-1)$. In this case each edge outside $Q$ closes exactly
$q-1$ paths of length three in $Q$, and no four-cycle of $H$ uses
two or more edges outside $Q$.
\end{lemma}
\begin{proof}
Lemma~\ref{nucleus} gives $\ell\ge0$. Since $e(H\cap Q)=e(Q)-d$,
we have
\begin{equation}\label{hostloss}
 \ell+d=E-e(H\cap Q)\le q/200,\qquad
 a=t+\ell+d\le101q/200.
\end{equation}
In particular $2a\le101q/100\le2q-3$.

Put $G=H\cap Q$. For each $xy\in E(H)\setminus E(Q)$, the ends
$x,y$ are distinct and nonadjacent in $Q$. Lemma~\ref{polarpaths}
supplies at least $q-1$ pairwise edge-disjoint paths between them
in $Q$. Each of the $d$ edges deleted from $Q$ to get $G$ can
destroy at most one of these paths. Hence
\[
                    p_G(x,y)\ge q-1-d.
\]
This estimate is for a fixed pair of ends. Two different new edges
may use some of the same old edges in their paths. The cycles
counted for them are nevertheless distinct, since each has a
unique edge outside $Q$.

As $G$ is $C_4$-free, \eqref{singlecount} gives, with $M=N_4(H)$,
\begin{equation}\label{survivingprice}
\begin{aligned}
 M&=\sum_{\{x,y\}\in E(H)\setminus E(Q)}p_G(x,y)
                                        +M_{\ge2}(H,G)\\
  &\ge a(q-1-d)\\
  &=t(q-1)+\ell(q-1)+d(q-1-a).
\end{aligned}
\end{equation}
This is \eqref{survivingbound}. So far the upper bound on $M$ has not
been used.

Suppose now that $M\le t(q-1)$. By \eqref{hostloss} we have
$2(q-1-a)\ge1$, so both coefficients of the nonnegative losses in the
last line of \eqref{survivingprice} are positive. The upper bound on
$M$ forces $\ell=d=0$ and $M=t(q-1)$. Now $G=Q$ and $a=t$. Each of the
$t$ terms of the path sum is at least $q-1$. Equality in the first two
lines forces every term to be $q-1$ and $M_{\ge2}(H,Q)=0$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{evenbound} and~\ref{fullinterval}
assuming Lemma~\ref{rem}]
Take $q$ even and large enough for both Lemmas~\ref{rem}
and~\ref{stab}, and at least $100$. These choices are independent
of $t$ and $H$. Suppose $1\le t\le q/2$ and $e(H)=E+t$, and put
$M=N_4(H)$. If $M>t(q-1)$ the lower bound is strict. Otherwise
Lemma~\ref{rem} gives $K$, and Lemma~\ref{stab} gives a polarity
graph $Q$ containing $K$. In particular,
\[
              e(H\cap Q)\ge e(K)\ge E-q/200.
\]
Lemma~\ref{recoverprice} now gives $M=t(q-1)$, $e(Q)=E$ and
$Q\subseteq H$. This rules out a smaller number of four-cycles.

At equality, every new edge has both ends absolute by
Lemma~\ref{polarpaths}. Two such edges with a common endpoint
would give a further four-cycle through the nucleus, as in
Figure~\ref{fig:chord}. Thus the new edges form a matching.
Conversely, Theorem~\ref{linear} gives exactly $t(q-1)$ four-cycles
for every matching of this kind. This proves
Theorem~\ref{evenbound} without an existence assumption on a plane.

When $q$ is a power of two, Proposition~\ref{fieldexample} supplies
an $E$-edge polarity graph and a matching of every required size.
Hence the lower bound is attained and the preceding classification
applies to every minimizer. This proves Theorem~\ref{fullinterval}.
\end{proof}

For $t=0$ the same deduction starting with $M\le0$ gives $H=Q$,
with the empty matching.

\subsection{Graphs just above the minimum}\label{sec:nearminimum}

We prove Theorem~\ref{nearminimum}. Under its hypotheses
Lemma~\ref{rem} and stability again produce a host $Q$, but the
number of four-cycles may now exceed $t(q-1)$ by as much as $q-3$. We
have to show that no edge of the host is missing from $H$. Once the
host lies in $H$, the rest is a question about edges added to a
polarity graph. Recall the nucleus $\nu$, the set $\mathcal A$ of
absolute points and the sets $W_x=N_Q(x)\setminus\{\nu\}$ from
Section~\ref{sec:linear}.

For $d=1$ and $a=2$ the next lemma is the last step in the proof of He,
Ma and Yang for one extra edge \cite[end of Section~4]{hmy21}. The
cases are written out in \cite[pp.~30--31]{hmy1}.

\begin{lemma}[Missing host edges]\label{manycut}
Let $Q$ be an $E$-edge polarity graph of even order $q$. Delete
$d\ge1$ edges of $Q$ and insert $a\ge0$ edges outside $Q$. The
resulting graph has at least $a(q-d)-1$ four-cycles.
\end{lemma}
\begin{proof}
We may assume $d<q$. Let $xy$ be an inserted edge. By
Lemma~\ref{polarpaths} at least $q-1-d$ of the paths of length three
between $x$ and $y$ in $Q$ survive the deletions. Call $xy$
\emph{light} if fewer than $q-d$ of them survive. In that case
$Q$ contains exactly $q-1$ such paths, so $x,y\in\mathcal A$, and
every deleted edge lies on one of them. No internal vertex of these
paths is $\nu$, since the next vertex would then be an absolute point
adjacent to an absolute point. In particular no deleted edge
contains $\nu$.

Fix a deleted edge $uu'$. If $xy$ is light, then $u$ lies on a path
of length three from $x$ to $y$, so $u$ belongs to
$\{x\}\cup W_x$ or to $\{y\}\cup W_y$. The sets $\{z\}\cup W_z$ with
$z\in\mathcal A$ are disjoint. Thus $u$ alone determines one end of
$xy$, and all light edges have a common end $z$.

Let $b$ be the number of light edges. Two of them, $zx$ and $zx'$,
lie on the four-cycle $z,x,\nu,x',z$, whose edges at $\nu$ have not
been deleted. These $\binom b2$ four-cycles are distinct and use two
inserted edges. The surviving paths close four-cycles with a unique
inserted edge. Altogether there are at least
\[
      a(q-d)-b+\binom b2\ge a(q-d)-1
\]
four-cycles, because $b(b-3)\ge-2$ for every integer $b$.
\end{proof}

\begin{lemma}[Separation of extremal graphs]\label{separation}
Let $q\ge4$ be even and let $Q$ be an $E$-edge polarity graph of
order $q$.
\begin{enumerate}
\item If $K$ is a polarity graph of order $q$ on the same vertices
with $|E(K)\setminus E(Q)|<q-1$, then $K=Q$.
\item If $K\ne Q$ is a $C_4$-free graph with $E$ edges on the same
vertices, then $|E(Q)\setminus E(K)|\ge q$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first part suppose $xy\in E(Q)\setminus E(K)$. There are at
least $q-1$ edge-disjoint paths of length three between $x$ and $y$
in $K$. Fewer than $q-1$ edges of $K$ lie outside $Q$, and each of
them lies on at most one of these paths. Hence one of the paths lies
in $Q$, and with $xy$ it forms a four-cycle in $Q$. This is
impossible, so $Q\subseteq K$, and $e(K)\le E$ gives equality.

For the second part put
$m=|E(Q)\setminus E(K)|=|E(K)\setminus E(Q)|\ge1$. The ends of each
edge of $K$ outside $Q$ are joined in $Q$ by at least $q-1$
edge-disjoint paths of length three, and none of these paths lies in
$K$. Hence $m\ge q-1$. Suppose $m=q-1$. Then every edge $xy$ of $K$
outside $Q$ has exactly $q-1$ such paths, and every edge of $Q$
missing from $K$ lies on one of them. The proof of
Lemma~\ref{manycut} shows that no edge at $\nu$ is missing and that
all edges of $K$ outside $Q$ have a common end. There are
$q-1\ge2$ of them. Two of them and two edges at $\nu$ form a
four-cycle in $K$, a contradiction.
\end{proof}

\begin{lemma}[Replacements outside the host]\label{repair}
Let $q$ be even, let $0\le2t\le q$, and let $H$ be obtained by
adding $t$ edges to an $E$-edge polarity graph $Q$ of order $q$.
Put $s=N_4(H)-t(q-1)$. Then $s\ge0$, and at most $\min\{s,t\}$
replacements outside $Q$ turn $H$ into the union of $Q$ and a
matching of $t$ edges on its absolute points.
\end{lemma}
\begin{proof}
For a graph $H'$ containing $Q$ with $t'$ further edges put
$s(H')=N_4(H')-t'(q-1)$. This is nonnegative by \eqref{singlecount}
and Lemma~\ref{polarpaths}. Suppose the edges of $H'$ outside $Q$ do
not form a matching on $\mathcal A$. We claim that one of them lies
on at least $q$ four-cycles. If one has a nonabsolute end, this is
Lemma~\ref{polarpaths}. Otherwise two of them, $xy$ and $xw$, have a
common end. The edge $xy$ closes $q-1$ paths of $Q$ and also lies on
the four-cycle $x,y,\nu,w,x$. Deleting the edge found in this way
lowers $s(H')$ by at least one.

Starting from $H$ we reach a matching on $\mathcal A$ after
$j\le\min\{s,t\}$ deletions. It has $t-j$ edges. Since
$|\mathcal A|=q+1>2t$, it extends to a matching of $t$ edges on
$\mathcal A$. Pair the $j$ inserted edges with the $j$ deleted ones,
leaving alone any edge that occurs in both lists.
\end{proof}

\begin{lemma}[A graph at the threshold]\label{thresholdexample}
Let $q\ge6$ be even, let $0\le2t\le q$, and let $Q$ be an $E$-edge
polarity graph of order $q$. There is a graph on $V(Q)$ with $E+t$
edges and exactly $(t+1)(q-1)-1$ four-cycles that contains no
polarity graph of order $q$.
\end{lemma}
\begin{proof}
Choose a matching $\mathcal M$ of $t$ edges on $\mathcal A$, a point
$x\in\mathcal A$ which it misses, another point $y\in\mathcal A$ and
a vertex $u\in W_y$. Let $H$ be obtained from $Q$ by adding
$\mathcal M$ and $xy$ and deleting $yu$. Put $\delta=1$ if
$\mathcal M$ contains an edge $yy'$, and $\delta=0$ otherwise.

Before $yu$ is deleted there are $(t+1)(q-1)+\delta$ four-cycles.
Theorem~\ref{linear} accounts for $t(q-1)$ of them. The others come
from paths of length three from $y$ to $x$ in $Q\cup\mathcal M$. Of
these, $q-1$ lie in $Q$. A path that uses an edge of $\mathcal M$
must start with it, since $x$ is not covered by $\mathcal M$ and no
edge of $Q$ joins two absolute points. The only such path is
$y,y',\nu,x$, and it exists when $\delta=1$.

Deleting $yu$ destroys at least $1+\delta$ of these four-cycles.
Indeed, let $i$ be $x$ or, if it exists, $y'$. By
Lemma~\ref{nucleus} the only absolute neighbor of $u$ in $Q$ is $y$,
so $i$ and $u$ are nonadjacent in $Q$. Their common neighbor $v$ in
$Q$ differs from $y$, and $y,i,v,u,y$ is a four-cycle through $yu$.
Consequently $N_4(H)\le(t+1)(q-1)-1$. Lemma~\ref{manycut} with $d=1$
and $a=t+1$ gives equality.

A polarity graph $K\subseteq H$ would have at most $t+1<q-1$ edges
outside $Q$. The first part of Lemma~\ref{separation} would give
$K=Q$, but $yu\notin E(H)$.
\end{proof}

\begin{lemma}[Graphs far from every minimizer]\label{farexample}
Let $q\ge\max\{4,q_0\}$ be even, with $q_0$ as in
Theorem~\ref{evenbound}, let $0\le s\le t\le q/2$ be integers with
$t\ge1$, and let $Q$ be an $E$-edge polarity graph of order $q$. There
is a graph $H\supseteq Q$ on $V(Q)$ with $E+t$ edges and $t(q-1)+s$
four-cycles such that $|E(H)\setminus E(L)|\ge s$ for every graph $L$
on $V(Q)$ with $E+t$ edges and $t(q-1)$ four-cycles.
\end{lemma}
\begin{proof}
Fix $r\in\mathcal A$ and put $S=\mathcal A\setminus\{r\}$ and
$T=W_r$. These sets have sizes $q$ and $q-1$. Their union is
independent in $Q$. Indeed $S\subseteq\mathcal A$ is independent, an
absolute point lies in no triangle, and an edge from $S$ to $T$
would give two absolute points a common neighbor other than $\nu$.
Add to $Q$ a matching with $t-s$ edges inside $S$ and $s$ edges
between $S$ and $T$. This is possible because $2t-s\le q$ and
$s\le q-1$.

Two edges of the matching on a common four-cycle would be opposite
and would be joined by edges of $Q$ inside $S\cup T$. Hence every
four-cycle uses exactly one of them. By Lemma~\ref{polarpaths} an
edge inside $S$ closes $q-1$ paths. For an edge between $S$ and $T$
exactly one end is absolute, and the common neighbor of its ends is
nonabsolute, being adjacent to an absolute point. Such an edge closes
$q$ paths. The total is $t(q-1)+s$.

Let $L$ be as in the statement and suppose
$|E(H)\setminus E(L)|<s$. By Theorem~\ref{evenbound} the graph $L$
consists of an $E$-edge polarity graph $K$ and a matching on its
absolute points. Since $H$ and $L$ have the same number of edges,
\[
 |E(K)\setminus E(Q)|\le|E(L)\setminus E(H)|+|E(H)\setminus E(Q)|
                      <s+t\le q .
\]
Both $K$ and $Q$ have $E$ edges, so the second part of
Lemma~\ref{separation} gives $K=Q$. Then $L$ contains none of the
$s$ added edges with an end in $T$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nearminimum} assuming
Lemma~\ref{rem}]
Take $q$ even and large enough for Lemmas~\ref{rem}
and~\ref{stab} and Theorem~\ref{evenbound}, and at least $100$. Put
$M=N_4(H)$ and suppose $M<(t+1)(q-1)-1$. Lemma~\ref{rem} gives $K$
and Lemma~\ref{stab} gives a polarity graph $Q$ containing $K$, so
$e(H\cap Q)\ge E-q/200$. With $\ell,d,a$ as in
Lemma~\ref{recoverprice}, \eqref{survivingbound} shows that
$\ell\ge1$ would imply $M\ge(t+1)(q-1)$. Hence $\ell=0$, the graph
$Q$ has $E$ edges and $a=t+d$. If $d\ge1$, then Lemma~\ref{manycut}
gives
\[
 M\ge(t+d)(q-d)-1
   =(t+1)(q-1)-1+(d-1)(q-1-a)\ge(t+1)(q-1)-1,
\]
since $a\le101q/200$. This is a contradiction. Thus $d=0$ and
$Q\subseteq H$. Any other polarity graph of order $q$ contained in
$H$ would have at most $t<q-1$ edges outside $Q$, contrary to the
first part of Lemma~\ref{separation}. The statement on replacements is
Lemma~\ref{repair}, together with Theorem~\ref{linear}.

Now let $q$ be a power of two. Proposition~\ref{fieldexample}
supplies an $E$-edge polarity graph. By what we have proved, a graph
on $N$ vertices with $E+t$ edges and no polarity graph of order $q$
has at least $(t+1)(q-1)-1$ four-cycles, and
Lemma~\ref{thresholdexample} attains this number. The last assertion
is Lemma~\ref{farexample} for $t\ge1$. For $t=0$ the polarity graph
itself has the stated property.
\end{proof}

Among the lemmas of this section only Lemma~\ref{rem} has a condition
of the form $2t\le q-4$. This restriction enters the proof of
Theorem~\ref{nearminimum} only through the second case of that lemma.

\section{Why there must be many small rows}\label{sec:counts}

We begin the proof of Lemma~\ref{rem}. The argument has three steps.
A count of the rows of two matrices shows that many of them have sum
at most one. These rows lead to a cover of the repeated pairs of size
$O(q)$. A second moment then selects the edges to delete. One case
of the first step is deferred to Section~\ref{sec:boundary}.
We first fix the notation and describe each step in more detail.

\subsection{Notation and plan}\label{sec:proofmap}

Let $H$ have $N$ vertices and $E+t$ edges, where $0\le2t\le q$, and
put $M=N_4(H)$. In this overview we assume $M\le t(q-1)$. The larger
number of four-cycles needed for Theorem~\ref{nearminimum} enters
only through Definition~\ref{candidate}.

\paragraph{Notation.}
Vertices index the rows and columns of graph matrices. We use
\emph{point} for a vertex in the geometry of a polarity.
The following notation will recur throughout the proof.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{0.23\linewidth}p{0.71\linewidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
$k,N,E$ & $q+1$, $q^2+q+1$, $qk^2/2$\\
$H,M$ & The input graph and its number $N_4(H)$ of four-cycles\\
$K,Q$ & A spanning $C_4$-free subgraph of $H$ and a polarity graph containing $K$\\
$D,\mathcal A,\nu$ & The incidence matrix, absolute points and, when $e(Q)=E$, nucleus of $Q$\\
$A,d_i,m_{ij}$ & Adjacency matrix, degree of $i$ and codegree of distinct $i,j$ in the graph under consideration\\
$f_i,F,c$ & Signed degree deficit $k-d_i$, total deficit $\sum_i f_i$ and vector $Af$\\
$R_{ij},U_{ij}$ & $(m_{ij}-1)^+$ and $\one_{\{m_{ij}=0\}}$ for $i\ne j$, both zero on the diagonal\\
$\epsilon_i,u_i$ & Row sums of $R$ and $U$, respectively\\
$Y,\Delta$ & $qI+J-A^2$ and the shortfall $\sum_i(2-\epsilon_i)^+$\\
$S,L$ & The specified set of vertices and its complement at the current step\\
\bottomrule
\end{tabular}
\end{center}
Here $x^+=\max\{x,0\}$. Sums over matrix entries count ordered
pairs. Restricting a matrix to a set of indices keeps its entries
unchanged. When the graph changes, we recompute its degrees and
codegrees. In particular, restricting the indices of $R$ to $L$
leaves common neighbors in $S$ in the count.

The neighborhoods $N(i)$, the block sums $B(X,Z)$ and the quantities
$\rho$, $\mathcal T$, $f_i^\pm$, $g_\pm$, $\mathcal P$ and $I_-$, which
are defined later in this section, are also used in
Sections~\ref{sec:cover} and~\ref{sec:removal}. Any other letter
introduced in a section keeps its meaning only in that section, unless
we refer back to it.

\paragraph{The shortfall from two.}
At $2t=q$ the bound \eqref{endpointshort} gives only
$\Delta\ge4q+2$. This leaves room for all but a linear number of
vertices to have row sum two, whereas we need a positive fraction of
rows of sum at most one. This section proves the shortfall estimate
$10^{200}\Delta>q^2$. If it failed, a comparison of two matrix
products would give $\Delta\le4q+10^{-60}q$. Together with the bound
on the number of four-cycles, this is possible only if $2t=q$, one
vertex has degree $q$ and all other vertices have degree $q+1$. That
case is excluded in Section~\ref{sec:boundary}. The estimate is used
in the search for a cover, before any polarity graph has been
recovered.

Each summand of $\Delta$ is at most two. We therefore obtain more
than $q^2/(2\cdot10^{200})$ rows of $R$ of sum at most one. A vertex
in such a row belongs to at most one four-cycle, since its count is
$\sum_{j\ne i}\binom{m_{ij}}2$. A separate estimate on the degree
deficits and their neighbor sums gives at least $10^{-430}q^2$
rows of sum at most one in each of $R$ and $U$ for $q\ge10^{450}$.
The two sets of rows may differ.

\paragraph{Why count the missing pairs too?}
The off-diagonal part of $Y$ is $U-R$. The two relations are linked
both by parity and by the identities obtained from powers of $A$.
For example, if $d_i=k$ then
\[
        \sum_{j\in N_H(i)}m_{ij}=2e(H[N_H(i)])
\]
is even, while $k$ is odd. Some neighbor must give a codegree
different from one. Either relation can account for this departure.

For a second indication of the link, use $A\one=k\one-f$ to get
$Y\one=kf+c$. Expand $(A^2)^2=A(A^2)A$ with $A^2=qI+J-Y$.
The two expansions are
\begin{align*}
 q^2 I+(2q+N)J-2qY-JY-YJ+Y^2,\\
 q^2 I+qJ-qY+(k\one-f)(k\one-f)^{\mathsf T}-AYA.
\end{align*}
Using $k^2=N+q$ and the row sums of $Y$, we obtain
\begin{equation}\label{rectanglepreview}
 \sum_{x\in N_H(i)}\sum_{y\in N_H(j)}Y_{xy}
 =qY_{ij}+f_if_j+c_i+c_j-(Y^2)_{ij}.
\end{equation}
A unit of either sign at $i,j$ therefore affects an entire
neighborhood rectangle. The point of a second moment over
rectangles is to control how often the same entry can contribute.
Sun \cite[Lemma~2.1]{sun} gives the corresponding signed codegree
and commutator identities on $N-1$ vertices.

\paragraph{Finding the cover.}
Section~\ref{sec:cover} combines the small rows with estimates for
neighborhood rectangles. Two units at one vertex would require
too many of its neighbors to carry two units as well. After
marking $O(q)$ vertices, each of the two matrices restricted to
the unmarked indices has row sums at most one. A further argument
gives a linear cover of at least one relation.

The distinction between the relations now matters. A cover of $R$
gives Theorem~\ref{blanket} immediately. If a cover of $U$ is found
first, add it to the marked set. Among the remaining vertices $U$
vanishes and $R$ is a matching. The task is to cover that matching
at linear cost. If the direct bound fails, the surviving pairs
impose two competing estimates on adjacency counts inside the
exceptional sets. Comparing them on the scale $q^{3/2}$ rules out
the remaining case. The constants in the resulting cover are
chosen independently of $t$ and $H$.

\paragraph{Choosing the edges.}
Section~\ref{sec:removal} first treats exceptional degrees and
keeps track of the four-cycles lost in doing so. Consider the graph
$G$ and cover $S$ at the subsequent selection step. For an edge
$vw$ of $G[S]$ let $a_{vw}$ count four-cycles through it whose
other two vertices lie in $L$. At this step $0\le a_{vw}\le k$.
Let $M_2(G)$ count the four-cycles with exactly two vertices in $S$.
They each have exactly one edge in $G[S]$, by the cover property.
Thus the sum of the $a_{vw}$ over unordered internal edges is
$M_2(G)$.

We want both a low deletion cost and few surviving four-cycles. Put
\[
 \mathcal D=\{vw\in E(G[S]):2a_{vw}\ge q\},\qquad
 B_2=\sum_{vw\in E(G[S])}a_{vw}(k-a_{vw}),
\]
where each edge is counted once. Then
\begin{equation}\label{selectionguide}
 q|\mathcal D|-M_2(G)\le\frac{2B_2}{q},\qquad
 M_2(G-\mathcal D)\le\frac{2B_2}{q}.
\end{equation}
Indeed, on a selected edge of load $a$ we have
$q-a\le k-a\le 2a(k-a)/q$. On an unselected edge,
$k-a>q/2$, giving $a\le 2a(k-a)/q$. Summing the first estimate
bounds the cost, and summing the second bounds what survives.
This explains the purpose of the second moment $\sum a_{vw}^2$.
A lower bound close to $k\sum a_{vw}$ makes both errors small.
The estimates for exceptional degrees, the four-cycles with three or
four vertices in $S$, and the final deletions are needed in
addition to \eqref{selectionguide}.

\paragraph{The aim of this section.}
We estimate each of the two relations $R$ and $U$. Write
\[
 B_R=\{i:\epsilon_i\le1\},\qquad B_U=\{i:u_i\le1\}.
\]
We will show that each set has size at least $10^{-430}q^2$ when
$q\ge10^{450}$. The sets can be different. The argument for $R$
uses the shortfall from two. The argument for $U$ shows that too
few small rows of $U$ would make that shortfall small as well.

At $2t=q$ the number of four-cycles alone permits an average $R$-row
sum very close to two. We will exploit a constraint on the
distribution of the entries. A row of sum at most one can account for
very few repetitions when we interchange the two opposite pairs of a
cycle. This observation will control the error in a comparison of two
matrix products.

\subsection{Signed counts and the two opposite pairs}

Start with any graph $H$ on $N$ vertices. Write $A$ for its adjacency
matrix, $N(i)=N_H(i)$ and $M=N_4(H)$. For a matrix $B$ and sets of
indices $X,Z$ put
\[
             B(X,Z)=\sum_{i\in X}\sum_{j\in Z}B_{ij}.
\]
Thus $A(X,X)=2e(H[X])$. Unless an edge sum is explicitly unordered,
we count ordered pairs of indices. Restricting $R$ or $U$ to a block
retains the codegrees in $H$. When edges are deleted, the matrices
for the new graph are computed afresh.

Recall that $d_i=|N(i)|$, $f_i=k-d_i$, $F=\sum_i f_i$ and $c=Af$.
For distinct $i,j$ put
\[
 m_{ij}=|N(i)\cap N(j)|,\qquad
 R_{ij}=(m_{ij}-1)^+,\qquad U_{ij}=\one_{\{m_{ij}=0\}},
\]
and put $R_{ii}=U_{ii}=0$. A positive entry of $R$ specifies a
repeated pair, and a positive entry of $U$ specifies a pair with
no common neighbor. We call their ends $R$-partners and $U$-partners,
respectively. Either kind of pair may be an edge or a nonedge.
Write
\[
 \epsilon_i=\sum_j R_{ij},\qquad u_i=\sum_j U_{ij},\qquad
 \rho=\sum_i\epsilon_i,\qquad
 \mathcal T=\sum_{i,j}R_{ij}(R_{ij}-1).
\]
The last quantity measures the cost of entries of weight greater
than one. It is nonnegative because the entries are integers.

The signed matrix and its row sums satisfy
\begin{align}
 Y&=qI+J-A^2=\diag f+U-R, &
 F&=Nk-2e(H), \label{ysplit}\\
 u_i&=qf_i+c_i+\epsilon_i, &
 (YA-AY)_{ij}&=f_i-f_j. \label{comm}
\end{align}
Indeed, $(A^2)_{ii}=d_i$ and $(A^2)_{ij}=m_{ij}$ for $i\ne j$, which
also proves \eqref{introcodegree}. Since $A\one=k\one-f$ and
$k^2=N+q$,
\[
 A^2\one=k^2\one-kf-c,\qquad Y\one=kf+c.
\]
Equating entries of the last vector with $f_i+u_i-\epsilon_i$
gives the row identity. Also $YA-AY=JA-AJ$, with entries
$d_j-d_i=f_i-f_j$. The signed deficits, the matrices $R,U$ and the
identities \eqref{ysplit}--\eqref{comm} are those of Sun
\cite[equation~(4) and Lemma~2.1]{sun}, with the constants for $N$
instead of $N-1$ vertices.

For a fixed ordered pair $i,j$ of distinct opposite vertices there
are $m_{ij}(m_{ij}-1)$ ordered choices of the other two vertices.
This number is $R_{ij}(R_{ij}+1)$, including when $m_{ij}=0$.
Every four-cycle has four starting vertices and two directions.
Thus
\begin{equation}\label{cyclebudget}
 8M=\sum_{i,j}R_{ij}(R_{ij}+1)=2\rho+\mathcal T.
\end{equation}
Fixing just the first vertex gives a useful local version,
\begin{equation}\label{opposite}
 2\bigl(M-N_4(H-i)\bigr)
 =\sum_j R_{ij}(R_{ij}+1)
 =\sum_{x,z\in N(i)}R_{xz}.
\end{equation}
For the last equality, distinct $x,z\in N(i)$ already have $i$ as
a common neighbor. Each of their $R_{xz}$ other common neighbors
$j$ gives a cycle $i,x,j,z,i$. The two orders of $x,z$ account for
the factor two. In particular,
\[
 \epsilon_i\le1\quad\Longrightarrow\quad
 \sum_{x,z\in N(i)}R_{xz}\le2.
\]
We shall use this implication before we know the structure of $H$.

Summing the row identity in \eqref{comm} and using symmetry gives
\[
 \sum_i c_i=\sum_i d_i f_i=kF-\sum_i f_i^2,\qquad
 \sum_i u_i+\sum_i f_i^2=(2q+1)F+\rho.
\]
Eliminating $\rho$ by \eqref{cyclebudget} yields the budget
\begin{equation}\label{holes}
       \sum_i u_i+\sum_i f_i^2+\tfrac12\mathcal T
                      =(2q+1)F+4M.
\end{equation}
This identity will control both the number of missing pairs and
the variation of the degrees. Since $R$ and $U$ have disjoint
supports and $U$ is binary, it also gives
\begin{equation}\label{gramidentity}
 \|Y\|_F^2=\sum_i f_i^2+\sum_i u_i+\sum_{i,j}R_{ij}^2
                    =(2q+1)F+8M.
\end{equation}
Here $\|B\|_F^2=\sum_{i,j}B_{ij}^2$ is the squared Frobenius norm.
Compare \cite[equation~(23)]{sun}.
We will also use the matrix form of \eqref{rectanglepreview},
\begin{equation}\label{sqtrans}
 Y^2+AYA=qY+ff^{\mathsf T}+c\one^{\mathsf T}+\one c^{\mathsf T}.
\end{equation}
The two expansions of $A^4$ in Section~\ref{sec:proofmap} prove
this identity for every graph on these $N$ vertices.

The next parity observation is also in \cite[Lemma~2.2]{sun}.

\begin{lemma}[A partner among the neighbors]\label{oddneighbor}
If $d_i$ is odd, some neighbor of $i$ is an $R$-partner or a
$U$-partner of $i$.
\end{lemma}
\begin{proof}
The sum $\sum_{j\in N(i)}m_{ij}=2e(H[N(i)])$ is even. If every
summand were one, this sum would be $d_i$.
\end{proof}

When $q$ is even the lemma applies at every vertex with $f_i=0$.
For example, suppose $i$ lies outside a set $S$ and each of its two
row sums restricted to $V(H)\setminus S$ is at most one. If each
of these restricted rows already has a positive entry at a nonneighbor,
then an adjacent partner supplied by the lemma must lie in $S$.
This is one use of the two relations together in the cover proof.

\subsection{The row sums in the matching construction}

\begin{example}\label{matchingrows}
Take an $E$-edge polarity graph of even order and add a matching of
size $t$ on the absolute points. Write $F=k-2t$ for the number of
unmatched absolute points. Use $W_x$ and $\nu$ from
Section~\ref{sec:linear}. All entries in the table refer to the
graph after adding the matching.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Vertex $i$ & Number & $f_i$ & $c_i$ & $\epsilon_i$ & $u_i$\\
\midrule
Matched absolute point     & $2t$       & $0$ & $0$ & $q-1$ & $q-1$\\
Unmatched absolute point   & $F$        & $1$ & $0$ & $0$   & $q$\\
Member of $W_x$, $x$ matched   & $2t(q-1)$ & $0$ & $0$ & $1$ & $1$\\
Member of $W_x$, $x$ unmatched & $F(q-1)$  & $0$ & $1$ & $0$ & $1$\\
Nucleus $\nu$              & $1$        & $0$ & $F$ & $0$   & $F$\\
\bottomrule
\end{tabular}
\end{center}
Only the unmatched absolute points have positive deficit. This
gives the first two numerical columns after the multiplicities.
For a matching edge $xy$ the cycles have the form $x,u,v,y,x$,
where $u\in W_x$ and $v\in W_y$. By Corollary~\ref{cyclesupport}
every $u$ and every $v$ occurs exactly once for this edge. The
opposite pairs are $\{x,v\}$ and $\{y,u\}$, each of weight one.
There are no further repeated pairs, since every repeated pair
lies on some four-cycle. This gives the $\epsilon_i$ column, and
\eqref{comm} gives the last column.

In this example $\rho=4t(q-1)$ and $\mathcal T=0$. For $q\ge4$ the
shortfall is
\[
 \Delta=\sum_i(2-\epsilon_i)^+
       =2N-4t(q-1)+2t(q-3)=2N-2t(q+1).
\]
At $2t=q$ this is $N+1$. Thus the example has a large shortfall
even though only $q+1$ vertices lie on no four-cycle. Most of its
vertices have exactly one unit in each relation.
\end{example}

\subsection{A common set of hypotheses for the estimates}

Lemma~\ref{rem} concerns two bounds on the number of four-cycles.
The estimates below apply to both at once.

\begin{definition}[Candidate]\label{candidate}
Let $q\ge10^{210}$ be even. A graph $H$ on $N$ vertices, with
$M=N_4(H)$ four-cycles and total deficit $F=Nk-2e(H)$, is a
\emph{candidate} if $1\le F\le k$,
\begin{equation}\label{candidatecycles}
                  8M\le4(k-F)(q-1)+8(q-1),
\end{equation}
and at least one of the inequalities
\begin{equation}\label{candidatereserve}
 F\ge5\qquad\text{or}\qquad 8M\le4(k-F)(q-1)
\end{equation}
holds.
\end{definition}

The number $F$ is odd, since $N$ and $k$ are odd. In both
cases of \eqref{candidatereserve} we have
\begin{equation}\label{candidatetop}
                         8M\le4q(q-1).
\end{equation}
Indeed, if $F\ge5$ then the right side of \eqref{candidatecycles} is
$4(q+3-F)(q-1)\le4(q-2)(q-1)$. Otherwise $F\ge1$ gives the bound.

If $e(H)=E+t$, then $Nk=2E+k$ gives $F=k-2t$. For $0\le2t\le q$ and
$M\le t(q-1)$ we get $1\le F\le k$ and $8M\le4(k-F)(q-1)$, so $H$ is
a candidate, including at $2t=q$. For $0\le2t\le q-4$ and
$M\le(t+1)(q-1)$ we have $F\ge5$ and \eqref{candidatecycles}, so $H$
is again a candidate. These are the two cases of Lemma~\ref{rem}.
For $2t\ge q-2$ the larger number of four-cycles is not allowed.

For the rest of this section let $H$ be a candidate. Combining
\eqref{cyclebudget}, \eqref{holes} and \eqref{candidatecycles} gives
\begin{align}
 \rho+\tfrac12\mathcal T
   &\le 2(k+2-F)(q-1)\le 2q^2+2q-4, \label{repeatbudget}\\
 \sum_i u_i+\sum_i f_i^2+\tfrac12\mathcal T
   &\le 2(q+3)(q-1)+3F\le 2q^2+8q. \label{simplebudget}
\end{align}
The coefficient $3$ of $F$ in the second line is
$(2q+1)-2(q-1)$. In particular, the two relations have a joint
bound that retains a cost for the total deficit,
\begin{equation}\label{joint}
        \rho+\sum_i u_i+\sum_i f_i^2+qF\le4q^2+13q.
\end{equation}
Indeed, adding $2(k+2-F)(q-1)$ and $qF$ to $2q^2+8q$ gives
$4q^2+12q-6-(q-2)F$.

Put
\[
 \sigma_i=(\epsilon_i-2)^+,\qquad \sigma=\sum_i\sigma_i.
\]
The shortfall $\Delta$ counts unfilled places if we allow two
units per row. The sum $\sigma$ counts units beyond those places.
Consequently
\begin{equation}\label{slotidentity}
 \rho=2N-\Delta+\sigma,\qquad
 \Delta=2N-4M+\sigma+\tfrac12\mathcal T.
\end{equation}
In particular \eqref{repeatbudget} yields
\begin{equation}\label{shortmass}
 \Delta\ge 2(q-1)(F-1)+6+\sigma+\tfrac12\mathcal T.
\end{equation}
We will use three consequences,
\begin{equation}\label{deltamin}
             3q\le\Delta,\qquad qF\le\Delta,\qquad
             \sigma\le\Delta.
\end{equation}
For the first, \eqref{candidatetop} and \eqref{slotidentity} give
$\Delta\ge2N-2q(q-1)=4q+2$. For $F\ge2$ the difference between
$2(q-1)(F-1)+6$ and $qF$ is $(q-2)(F-2)+4\ge0$.
For $F=1$ use the first inequality in \eqref{deltamin}.
The last follows directly from \eqref{shortmass}.

\subsection{A norm bound and the total variation of the degrees}

The estimates below have two purposes. They first put all vertices
of degree different from $k$ in a set of size at most $202q$.
They then show that if the shortfall were small, the number of
such vertices would be much smaller still.

From \eqref{gramidentity} and \eqref{repeatbudget} we get
\[
 \|Y\|_F^2\le(2q+1)(q+1)+4q^2+4q-8\le9q^2.
\]
For any real vector $v$, expand $A^2=qI+J-Y$ and bound the inner
product of $Y$ with $vv^{\mathsf T}$ by Cauchy--Schwarz. Since
$\|vv^{\mathsf T}\|_F=\|v\|_2^2$, this gives
\begin{equation}\label{spectrum}
 \|Av\|_2^2\le(\one^{\mathsf T}v)^2+4q\|v\|_2^2.
\end{equation}
For example, applying this to $\one_Z$ and then using
Cauchy--Schwarz on $X$ gives
\begin{equation}\label{between}
             A(X,Z)^2\le |X|\bigl(|Z|^2+4q|Z|\bigr).
\end{equation}
The sets in this estimate may overlap.

Let
\[
 f_i^+=\max(f_i,0),\qquad f_i^-=\max(-f_i,0),\qquad
 g_+=\sum_i f_i^+,\qquad g_-=\sum_i f_i^-,\qquad g=g_++g_-.
\]
Thus $F=g_+-g_-$ and $g=\sum_i|f_i|$. Write
$\mathcal P=\{i:f_i\ne0\}$ and $I_-=\{i:f_i<0\}$.

\begin{lemma}[Bounds on the degree deficits]\label{massbound}
Every candidate satisfies
\begin{equation}\label{massl}
 g_-\le100q,\qquad g_+\le102q,\qquad |\mathcal P|\le g\le202q.
\end{equation}
In particular $d_i\le102q$, $|c_i|\le202q$ and
$\sum_i|c_i|\le102qg$.
\end{lemma}
\begin{proof}
By \eqref{simplebudget}, $\sum_i f_i^2\le3q^2$. Equation~\eqref{spectrum}
with $v=f$ therefore gives
\[
             \sum_i c_i^2\le F^2+4q\sum_i f_i^2\le20q^3.
\]
Summing $u_i\ge0$ in \eqref{comm} over $I_-$ yields
\begin{equation}\label{negativesum}
        qg_-\le\sum_{i\in I_-}c_i+\sum_{i\in I_-}\epsilon_i.
\end{equation}
If $g_->100q$, the second sum is at most $\rho\le3q^2<qg_-/2$.
Since $|I_-|\le g_-$ by integrality, we would have
\[
   (qg_-/2)^2\le\Bigl(\sum_{i\in I_-}c_i\Bigr)^2
                 \le g_-\sum_i c_i^2\le20g_-q^3.
\]
This implies $g_-\le80q$, a contradiction. Now $g_+=F+g_-$ and
$F\le q+1$ give the remaining bounds in \eqref{massl}.

Finally $d_i=k-f_i\le k+g_-$ and $|c_i|\le g$. Interchanging the
two ends of an edge gives
\[
       \sum_i|c_i|\le\sum_i\sum_{j\in N(i)}|f_j|
                        =\sum_j d_j|f_j|\le102qg.
\]
\end{proof}

\begin{lemma}[Degree deficits in terms of the shortfall]\label{refinedmass}
For every candidate,
\begin{equation}\label{refinedgaps}
         qg_-\le10^5\Delta,\qquad qg\le3\cdot10^5\Delta.
\end{equation}
\end{lemma}
\begin{proof}
Let $c^{(+)}=Af^+$, so that $c^{(+)}_i$ is the sum of the positive
deficits among the neighbors of $i$. Its total has a useful saving,
\begin{equation}\label{positiveweight}
 \sum_i c^{(+)}_i=\sum_j d_j f_j^+=kg_+-\sum_j(f_j^+)^2.
\end{equation}
A large positive deficit reduces the degree of the vertex carrying
it, and hence reduces the number of times it can be counted.

The last sum in \eqref{negativesum} is at most $2g_-+\sigma$.
Using $c_i\le c^{(+)}_i$ and then \eqref{positiveweight}, we get
\[
 qg_-\le kg_+-\sum_i(f_i^+)^2+2g_-+\sigma.
\]
Since $g_+=F+g_-$, this gives
\[
 \sum_i(f_i^+)^2\le kF+3g_-+\sigma\le103\Delta.
\]
Here $kF\le2\Delta$, $3g_-\le300q\le100\Delta$ and
$\sigma\le\Delta$. It follows from \eqref{spectrum} that
\[
 \|c^{(+)}\|_2^2\le g_+^2+4q\sum_i(f_i^+)^2
       \le(102q)^2+412q\Delta\le4000q\Delta,
\]
using $3q\le\Delta$ in the last step.

Return to \eqref{negativesum}, this time applying Cauchy--Schwarz
on $I_-$ before extending the sum of squares to all vertices. We
obtain
\[
             qg_-\le\sqrt{4000g_-q\Delta}+2g_-+\Delta.
\]
If $qg_->10^5\Delta$, the three terms on the right are together
at most $(1/5+2/q+10^{-5})qg_-<qg_-$. This proves the first
bound. The second follows from $g=2g_-+F$ and $qF\le\Delta$.
\end{proof}

\subsection{A small shortfall would have to be close to four times the order}

Here is the shortfall estimate, the main result of this section.

\begin{proposition}[Shortfall estimate]\label{short}
For every candidate,
\[
                         q^2<10^{200}\Delta.
\]
\end{proposition}

The argument has two parts. First we prove that the contrary
inequality would imply $10^{60}(\Delta-4q)\le q$. The coefficient
four comes from a mixed count of $R$ and $U$ in the next lemma.
Together with the bound on the number of four-cycles, this upper
bound on $\Delta$ leaves only the case $F=1$ with no negative
deficits. Section~\ref{sec:boundary} excludes that case.

To see the comparison behind the first part, take a vertex $i$ of
degree $k$ with $\epsilon_i\le1$. If most neighbors of $i$ have two
units of $R$-weight, summing their rows gives nearly $2k$ units.
Summing in the reverse direction from row $i$ gives only about
$k\epsilon_i$. By the commutator in \eqref{comm} the difference must
be explained by missing pairs. We will charge it to a product of the
two counts. The crucial issue is how many times the same product can
be used.

We give explicit choices of the rows and columns in this comparison.
Put
\[
 \mathcal I=\{i:f_i=0,\ \epsilon_i\le1\},\qquad
 \mathcal Y=\{y:f_y=0,\ c_y=0,\ \epsilon_y\le2\}.
\]
For $y\in\mathcal Y$ we have $u_y=\epsilon_y\le2$.
We keep a symmetric part of $R$ with row sums at most two,
\begin{equation}\label{trimmedrows}
 \widehat R_{xy}=
 \begin{cases}
 R_{xy},&\epsilon_x\le2\text{ and }\epsilon_y\le2,\\
 0,&\text{otherwise},
 \end{cases}
 \qquad
 \eta_x=2-\sum_{y\in\mathcal Y}\widehat R_{xy}.
\end{equation}
Thus $0\le\eta_x\le2$. These are restrictions of the original
weights. In particular no common-neighbor count has changed.

\begin{lemma}[A mixed count of repeated and missing pairs]\label{mixedbound}
The mixed sum satisfies
\begin{equation}\label{mixedcost}
 \Lambda:=\sum_{i\in\mathcal I}\sum_{y\in\mathcal Y}
                (A\widehat R)_{iy}(AU)_{iy}\le4N+4\Delta.
\end{equation}
\end{lemma}
\begin{proof}
On expanding the two products and summing first over $i$, we get
\[
 \Lambda=\sum_{y\in\mathcal Y}\sum_{x,z}
             \widehat R_{xy}U_{zy}\,|N(x)\cap N(z)\cap\mathcal I|.
\]
The term with $x=z$ vanishes because $R_{xy}U_{xy}=0$.
For each $x\ne z$ allow one common neighbor at first. This costs
at most
\[
 \sum_{y\in\mathcal Y}
       \Bigl(\sum_x\widehat R_{xy}\Bigr)\Bigl(\sum_zU_{zy}\Bigr)
             \le\sum_{y\in\mathcal Y}2\cdot2\le4N.
\]
Any further contribution requires $R_{xz}>0$. If
$r=|N(x)\cap N(z)\cap\mathcal I|$, then
$(r-1)^+\le rR_{xz}$. The excess above the first allowance is
therefore at most
\[
 \sum_{i\in\mathcal I}\sum_{x,z\in N(i)}
             R_{xz}\sum_{y\in\mathcal Y}\widehat R_{xy}U_{zy}
 \le 2\sum_{i\in\mathcal I}\sum_{x,z\in N(i)}R_{xz}.
\]
We used $U_{zy}\le1$ and the row bound for $\widehat R$.
By \eqref{opposite} the inner sum is at most two for each
$i\in\mathcal I$. Every such $i$ contributes at least one to
$\Delta$, so the excess is at most $4|\mathcal I|\le4\Delta$.
\end{proof}

\begin{lemma}[The weight left out]\label{droppedlemma}
We have $\sum_x\eta_x\le10^7\Delta$. If $10^{200}\Delta\le q^2$,
then
\begin{equation}\label{droppedweight}
                  \sum_{i\in\mathcal I}(A\eta)_i
                       \le10^{-90}q\Delta.
\end{equation}
\end{lemma}
\begin{proof}
The number of vertices with $\epsilon_y>2$ is at most $\sigma$.
If $c_y\ne0$, some neighbor of $y$ lies in $\mathcal P$. Thus
\begin{align*}
 |V(H)\setminus\mathcal Y|
 &\le \sigma+|\mathcal P|+\sum_{x\in\mathcal P}d_x\\
 &\le \Delta+(k+2)g\le10^6\Delta.
\end{align*}
For the middle inequality use $\sum_{x\in\mathcal P}d_x\le
k|\mathcal P|+g_-$, and for the last use \eqref{refinedgaps}.

A row with $\epsilon_x\le2$ contributes its original shortfall
plus the weight lost at columns outside $\mathcal Y$. A row with
$\epsilon_x>2$ contributes two. Writing $D_\eta=\sum_x\eta_x$,
we consequently have
\begin{align*}
 D_\eta&\le\Delta+2\sigma+\sum_{y\notin\mathcal Y}\epsilon_y\\
       &\le\Delta+3\sigma+2|V(H)\setminus\mathcal Y|
          \le10^7\Delta.
\end{align*}
Also $\sum_x\eta_x^2\le2D_\eta$. By Cauchy--Schwarz and
\eqref{spectrum},
\begin{align*}
 \sum_{i\in\mathcal I}(A\eta)_i
 &\le \sqrt{|\mathcal I|\bigl(D_\eta^2+8qD_\eta\bigr)}\\
 &\le 2\cdot10^7\Delta^{3/2}.
\end{align*}
Here we used $|\mathcal I|\le\Delta$ and $q\le\Delta/3$.
Under the additional hypothesis $\sqrt\Delta\le10^{-100}q$,
which proves \eqref{droppedweight}.
\end{proof}

\begin{lemma}[A small shortfall is almost at most $4q$]\label{shortupper}
If a candidate satisfies $10^{200}\Delta\le q^2$, then
\[
                       10^{60}(\Delta-4q)\le q.
\]
\end{lemma}
\begin{proof}
For $i\in\mathcal I$ and $y\in\mathcal Y$ the two diagonal
deficits $f_i,f_y$ vanish. The commutator in \eqref{comm} gives
\[
       (AR)_{iy}-(AR)_{yi}=(AU)_{iy}-(AU)_{yi}.
\]
If $(AU)_{iy}=0$, then $(A\widehat R)_{iy}\le(AR)_{iy}\le(AR)_{yi}$.
Otherwise $(AU)_{iy}\ge1$ by integrality. In both cases
\begin{equation}\label{forwardreverse}
 (A\widehat R)_{iy}-(AR)_{yi}
                  \le(A\widehat R)_{iy}(AU)_{iy}.
\end{equation}
The forward sum over $y\in\mathcal Y$ is $2k-(A\eta)_i$, since
$d_i=k$. For the reverse sum use symmetry and $\epsilon_i\le1$,
\[
 \sum_{y\in\mathcal Y}(AR)_{yi}
      \le\sum_x R_{ix}d_x\le k\epsilon_i+g_-.
\]
In fact each $R_{ix}$ in this row is zero or one, so replacing
$d_x$ by $k$ costs at most $\sum_x f_x^-$.

Sum \eqref{forwardreverse} first over $y$ and then over $i$.
The rows outside $\mathcal I$ that contribute to $\Delta$ lie in
$\mathcal P$, and each contributes at most two. Lemma~\ref{mixedbound}
now gives
\begin{equation}\label{shortcomparison}
 k(\Delta-2|\mathcal P|)
 \le 4N+4\Delta+\sum_{i\in\mathcal I}(A\eta)_i+g_-\Delta.
\end{equation}
This is the comparison for which the coefficient $4N$ in
\eqref{mixedcost} was needed.

We collect all errors in \eqref{shortcomparison}. By
\eqref{refinedgaps} and the hypothesis,
\[
 2k|\mathcal P|\le 1.2\cdot10^6\Delta,\qquad
             g_-\le10^5\Delta/q\le10^{-195}q.
\]
Also $4(q+1)+4\Delta\le7\Delta$ by \eqref{deltamin}.
Using $N=q^2+q+1$, $k\ge q$ and Lemma~\ref{droppedlemma} yields
\begin{align*}
 q\Delta-4q^2
 &\le 2k|\mathcal P|+4(q+1)+4\Delta
                       +10^{-90}q\Delta+g_-\Delta\\
 &\le \left(\frac{2\cdot10^6}{q}+10^{-90}+10^{-195}\right)q\Delta
 \le 10^{-61}q\Delta.
\end{align*}
The last comparison uses $q\ge10^{210}$. Dividing by $q$ gives
$10^{60}(\Delta-4q)\le\Delta/10$. In particular $\Delta\le5q$,
and substituting this upper bound on the right proves the lemma.
\end{proof}

\subsection{One vertex of degree $q$}

The counts of this section leave one case open.

\begin{lemma}[A small shortfall at the endpoint]\label{fewimpossible}
Let $q$ be an even integer and let $s$ be a positive integer with
$10^{50}s\le q\le s^2$. There is no graph $H$ on $N$ vertices with one
vertex of degree $q$ and all other vertices of degree $k$ such that
\[
      8M\le4q(q-1)\qquad\text{and}\qquad \Delta\le4q+s .
\]
Here $M=N_4(H)$ and $\Delta=\sum_i(2-\epsilon_i)^+$ are computed in $H$.
\end{lemma}

We prove Lemma~\ref{fewimpossible} in Section~\ref{sec:boundary}.

\begin{proof}[Proof of Proposition~\ref{short} assuming
Lemma~\ref{fewimpossible}]
Suppose $10^{200}\Delta\le q^2$. Lemma~\ref{shortupper} gives
\begin{equation}\label{shortlinear}
       \Delta\le4q+q/10^{60}\le5q.
\end{equation}
If $F\ge5$, then \eqref{shortmass} gives
$\Delta\ge8(q-1)+6=8q-2$, a contradiction. Otherwise $F\in\{1,3\}$,
since $F$ is odd, and the second inequality in
\eqref{candidatereserve} holds. By \eqref{slotidentity},
\[
  \Delta\ge2N-2(k-F)(q-1)+\sigma=2q+4+2F(q-1)+\sigma .
\]
For $F=3$ this is again at least $8q-2$. Thus $F=1$ and
$8M\le4q(q-1)$, and the same inequality gives
$\sigma\le\Delta-4q-2\le q/10^{60}$.

We next exclude negative deficits. By \eqref{refinedgaps} and
$\Delta\le5q$ we have $g_-\le5\cdot10^5$, so
$c_i\le g_+=1+g_-\le10^6$ for every $i$. If $f_i<0$, then
$f_i\le-1$, and \eqref{comm} would give
\[
  0\le u_i=qf_i+c_i+\epsilon_i\le-q+10^6+2+q/10^{60}<0 .
\]
Hence $f_i\ge0$ everywhere. Since $\sum_if_i=1$, one vertex has degree
$q$ and all others have degree $k$.

Finally put $s=\lfloor q/10^{55}\rfloor$. Since $q\ge10^{210}$ we have
$s\ge10^{155}$ and
\[
 10^{50}s\le q<10^{55}(s+1)\le10^{56}s\le s^2 .
\]
Moreover $q/10^{60}\le s$, so $\Delta\le4q+s$ by \eqref{shortlinear}.
This contradicts Lemma~\ref{fewimpossible}.
\end{proof}

\subsection{Transferring the estimate to missing pairs}

We finish with the form of the estimate used in the cover proof.
The point of retaining the squared deficits in \eqref{holes} is
that they control the neighbor sums $c_i$ on the relatively few
vertices where $f_i\ne0$.

\begin{corollary}[Many rows of small sum]\label{smallrows}
Every candidate has more than $q^2/(2\cdot10^{200})$ vertices in
$B_R$, each belonging to at most one four-cycle. If $q\ge10^{450}$,
then
\begin{equation}\label{scarce}
                 \min\{|B_R|,|B_U|\}\ge10^{-430}q^2.
\end{equation}
\end{corollary}
\begin{proof}
Only vertices in $B_R$ contribute to $\Delta$, with contributions
at most two. Proposition~\ref{short} therefore gives the first
assertion about the size of $B_R$. Its assertion about cycles
follows from \eqref{opposite}.

Write $z=|B_U|$ and $C_{\mathcal P}=\sum_{i\in\mathcal P}|c_i|$.
At each vertex,
\[
 2+(u_i-2)^+\le u_i+2\one_{\{i\in B_U\}}.
\]
Summing and using \eqref{simplebudget} and $2N=2q^2+2q+2$ gives
\begin{equation}\label{smallubudget}
        \sum_i f_i^2+\sum_i(u_i-2)^+\le2z+6q.
\end{equation}
Apply \eqref{spectrum} to $f$ once more. This time we obtain
\[
       \sum_i c_i^2\le k^2+4q(2z+6q)\le32q(z+q).
\]
Cauchy--Schwarz on $\mathcal P$ and \eqref{massl} give
\begin{equation}\label{defectc}
 C_{\mathcal P}^2\le|\mathcal P|\sum_i c_i^2
                      \le8000q^2(z+q).
\end{equation}

At a vertex of positive deficit, $qf_i\le u_i+|c_i|$ by
\eqref{comm}. Summing over these vertices, and bounding the sum
of $u_i$ on $\mathcal P$ with \eqref{smallubudget}, gives
\begin{align*}
 qg_+&\le 2|\mathcal P|+\sum_i(u_i-2)^++C_{\mathcal P}\\
     &\le500q+2z+C_{\mathcal P}.
\end{align*}
Because $F\ge1$, we have $g\le2g_+$. To return to $R$ use the
pointwise bound
\[
 (2-\epsilon_i)^+\le
       2\one_{\{i\in B_U\}}+q|f_i|+|c_i|.
\]
For $u_i\ge2$ this follows by subtracting $u_i$ in \eqref{comm},
and for $u_i\le1$ the first term alone suffices. Consequently
\begin{align}
 \Delta&\le 2z+qg+\sum_i|c_i|\notag\\
       &\le 2z+103qg\le2z+206qg_+\notag\\
       &\le10^6(q+z+C_{\mathcal P}). \label{shortfromu}
\end{align}

Suppose $q\ge10^{450}$ and $z<10^{-430}q^2$. Then
$q+z<2\cdot10^{-430}q^2$. By \eqref{shortfromu} and
Proposition~\ref{short},
\[
 C_{\mathcal P}>
   (10^{-206}-2\cdot10^{-430})q^2>10^{-207}q^2.
\]
But \eqref{defectc} gives
\[
 C_{\mathcal P}^2<16000\cdot10^{-430}q^4<10^{-414}q^4,
\]
a contradiction. This proves \eqref{scarce}.
\end{proof}

In Section~\ref{sec:cover} we shall use \eqref{scarce} separately
for the two matrices. A row sum of at most one prevents a vertex
from receiving two units of the corresponding weight. To exploit
this fact we must still show how two units at one vertex affect
the rows of many of its neighbors, allowing for the reuse of the
same entries in different neighborhood rectangles.

\section{Finding a cover of the repeated pairs}\label{sec:cover}

We prove the following form of Theorem~\ref{blanket}. It will also
supply the cover used in Section~\ref{sec:removal}.

\begin{proposition}[Uniform cover]\label{cvuniform}
There are integers $b\ge10^6$ and $q_0\ge10^{1500}$ such that
every candidate with $q\ge q_0$ has a set $S$ with
\[
             |S|\le bq,\qquad R(V\setminus S,V\setminus S)=0,
             \qquad V=V(H).
\]
\end{proposition}

Throughout this section $H$ is a candidate in the sense of
Definition~\ref{candidate}, and all matrices refer to $H$ unless we
say otherwise. No edge is deleted. In particular, a common neighbor in
a marked set still counts in every entry of $R$ and $U$.

The first step is to reduce each relation, outside a set of linear
size, to a matching with possible isolated vertices. Suppose that a
vertex has two units of one of the relations. The commutator in
\eqref{comm} passes the two units to its neighbors. A neighbor with
row sum at most one must lose a unit in the comparison, or count
the same unit twice. There are many such neighbors by
Corollary~\ref{smallrows} and the norm estimate. We shall bound
both ways of losing a unit.

The second step uses the odd degrees to obtain a cover of at least
one relation. A cover of $U$ still leaves a matching of repeated
pairs. If this matching cannot be covered at linear cost, it must
occupy nearly the entire complement of the marked set. This is the
case in which the counts of order $q^2$ leave room for equality.
We will compare two estimates on the finer scale $q^{3/2}$.
Lemma~\ref{cvimpossible} states the precise exclusion. We first
show how it completes the proof and then give its proof in detail.

For a set $X\subseteq V$ use the notation
\[
 X^c=V\setminus X,\qquad h_X(i)=|N(i)\cap X|,\qquad
 B(i,X)=\sum_{j\in X}B_{ij}
\]
for a matrix $B$. Write $B^{\rm a}_{ij}=A_{ij}B_{ij}$ and
$B^{\rm n}=B-B^{\rm a}$ for its parts on adjacent and nonadjacent
pairs. Put
\[
 \Omega=R+U,\qquad \Xi_{ij}=R_{ij}(R_{ij}-1),\qquad
 \pi_i=\sum_j\Omega_{ij}^2=\epsilon_i+u_i+\Xi(i,V).
\]
Thus $\Xi(V,V)=\mathcal T$. The number $\pi_i$ bounds both row
sums at $i$. We have $\sum_i\pi_i\le10q^2$ by
\eqref{gramidentity} and the bound on $\|Y\|_F^2$ preceding
\eqref{spectrum}. As before, $\mathcal P=\{i:f_i\ne0\}$.

\subsection{How often can the same entry be used?}

Consider the rectangle $N(i)\times N(j)$. We will need to discard
the part of this rectangle with second coordinate in an exceptional
set $S$. Its total weight is
\begin{equation}\label{cvshadow}
             D_S(i,j)=\sum_{x\in N(i)}\sum_{y\in N(j)\cap S}
                                    \Omega_{xy}.
\end{equation}
The set $S$ itself may be much larger than the set we can afford
to mark. The following estimates allow us to mark the ends of
pairs for which this discarded weight is large.

First, for any $X\subseteq V$, we have
\begin{equation}\label{cvvariance}
         \sum_i(qh_X(i)-|X|)^2\le410q^3|X|.
\end{equation}
Indeed, $\sum_i h_X(i)=k|X|-\sum_{i\in X}f_i\ge k|X|-202q$
by \eqref{massl}, and $\sum_i h_X(i)^2\le |X|^2+4q|X|$ by
\eqref{spectrum}. Expanding the square gives an upper bound
\[
 (q^2-2qk+N)|X|^2+(4q^3+404q^2)|X|.
\]
The first coefficient is $1-q$. In particular,
\begin{equation}\label{cvrestricted}
 q^2\sum_{y\in S}h_X(y)^2\le820q^3|X|+2|S||X|^2
\end{equation}
by writing $qh_X(y)=(qh_X(y)-|X|)+|X|$.
Also, if $w\ge1$ and $w|X|\ge q^2$, then
\begin{equation}\label{cvneighbors}
 \big|\{i:2w h_X(i)<q\}\big|\le2000wq.
\end{equation}
Each vertex counted on the left contributes at least $|X|^2/4$
to \eqref{cvvariance}, giving at most $1640q^3/|X|$ such vertices.

\begin{lemma}[Second moment over neighborhood rectangles]\label{cvrectangles}
Let $S\subseteq V$, let $w\ge1$ be an integer and suppose
$10^6w^2|S|\le q^2$. There is a set of at most $2\cdot10^6w^2q$
vertices outside which all ordered pairs $i,j$ satisfy
$wD_S(i,j)\le q$, with $D_S$ as in \eqref{cvshadow}.
\end{lemma}
\begin{proof}
Take a collection of $m$ ordered pairs $(i_\kappa,j_\kappa)$ in which
all first coordinates are distinct and all second coordinates are
distinct. Write $X=\{j_\kappa:1\le\kappa\le m\}$ and let $v_{xy}$
count the rectangles $N(i_\kappa)\times N(j_\kappa)$ containing
$(x,y)$. Counting two distinct rectangles in order gives
\begin{align*}
 \sum_{x\in V,\,y\in S}v_{xy}(v_{xy}-1)
 &=\sum_{\kappa\ne\lambda}m_{i_\kappa i_\lambda}
              |N(j_\kappa)\cap N(j_\lambda)\cap S|\\
 &\le \sum_{y\in S}h_X(y)^2+3\sum_{i,j}R_{ij}^2.
\end{align*}
To see the inequality, put $r_1=R_{i_\kappa i_\lambda}$,
$r_2=R_{j_\kappa j_\lambda}$ and
$l=|N(j_\kappa)\cap N(j_\lambda)\cap S|$. The summand is at most
\[
       l+r_1(1+r_2)\le l+2r_1^2+r_2^2.
\]
We used integrality and $2r_1r_2\le r_1^2+r_2^2$. The sum of
$l$ is bounded by the first sum of squares, and each list of
coordinates counts any ordered pair at most once. By
\eqref{cvrestricted} and \eqref{cyclebudget} we obtain
\begin{equation}\label{cvvisit}
 \sum_{x\in V,\,y\in S}v_{xy}(v_{xy}-1)
 \le820qm+\frac{2|S|m^2}{q^2}+16q^2.
\end{equation}
Here $3\sum R_{ij}^2\le24M\le16q^2$.

A first visit to an entry can be counted using the total squared
weight. To bound further visits, for nonnegative integers $a,v$
use
\begin{equation}\label{cvscalar}
 100mwq\,av\le(m^2+100mwq)a^2+2500w^2q^2v(v-1).
\end{equation}
For $v\ge1$ this follows from
$(ma-50wq(v-1))^2\ge0$, $a\le a^2$ and
$(v-1)^2\le v(v-1)$. For $v=0$ it is immediate.
Apply this with $a=\Omega_{xy}$ and $v=v_{xy}$, and sum on
$V\times S$. The sum of $av$ is $\sum_\kappa D_S(i_\kappa,j_\kappa)$.

Suppose now that $wD_S(i_\kappa,j_\kappa)>q$ throughout the collection
and $m=10^6w^2q$. By the size hypothesis on $S$, the right side of
\eqref{cvvisit} is at most
\[
        (820\cdot10^6+2\cdot10^6+16)w^2q^2<10^9w^2q^2.
\]
After division by $m^2q^2$, the summed left side of
\eqref{cvscalar} exceeds $100$. The right side is at most
\[
       10\left(1+\frac{100wq}{m}\right)
                 +\frac{2500w^2\cdot10^9w^2q^2}{m^2}<13.
\]
This is impossible. A larger collection would have a subcollection
of the forbidden size.

Choose an inclusion-maximal collection of such pairs with the two
coordinate lists injective. Mark all vertices occurring in either
list. Every pair with $wD_S(i,j)>q$ has at least one marked end,
by maximality. The number of marked vertices is at most $2m$ for
the value of $m$ just excluded.
\end{proof}

Two simpler estimates will be used together with this lemma.
For every $w\ge1$,
\begin{equation}\label{cvscreens}
 \big|\{i:w\pi_i>q\}\big|\le10wq,\qquad
 \big|\{i:wh_{\mathcal P}(i)>q\}\big|\le10^5wq.
\end{equation}
The first uses $\sum_i\pi_i\le10q^2$. For the second use
$\sum_i h_{\mathcal P}(i)=\sum_{j\in\mathcal P}d_j
\le202q\cdot102q$ by Lemma~\ref{massbound}.

\subsection{Passing two units to the same neighbor}

In this subsection $\Theta$ is either $R$ or $U$, and
$\overline\Theta=\Omega-\Theta$ is the other relation. Let
$B_\Theta=\{x:\Theta(x,V)\le1\}$. We use the two bounds in
\eqref{scarce} separately.

If $f_x=f_j=0$, the commutator identity \eqref{comm} says
\[
 (A\Theta-\Theta A)_{xj}
      =(A\overline\Theta-\overline\Theta A)_{xj}.
\]
For $x\in N(i)$ the term indexed by $i$ in $(A\Theta)_{xj}$
therefore gives
\begin{equation}\label{cvtransmit}
       \Theta_{ij}\le(\Theta A)_{xj}+(A\overline\Theta)_{xj}.
\end{equation}
The first term on the right counts $\Theta$-partners of $x$ in
$N(j)$. The second allows a contribution of the opposite sign in
the comparison. When $\Theta_{ij}>0$ this second term has a useful
bound over the whole neighborhood,
\begin{align}
 \sum_{x\in N(i)}(A\overline\Theta)_{xj}
  &=\sum_{y\ne i}m_{iy}\overline\Theta_{yj}\notag\\
  &\le\sum_{y\ne i}(1+R_{iy})\overline\Theta_{yj}
       \le\pi_i+2\pi_j. \label{cvcancel}
\end{align}
The index $i$ drops out because $\overline\Theta_{ij}=0$.
The last inequality follows by bounding each linear term by its
square and using $2ab\le a^2+b^2$ for the products.

Suppose $\Theta_{ij},\Theta_{il}>0$, with $f_j=f_l=0$.
Allow $j=l$ if $\Theta_{ij}\ge2$. For any set $S$ such that
$\pi_y\le K_0$ for $y\notin S$, we claim that
\begin{equation}\label{cvdouble}
\begin{aligned}
 h_{B_\Theta}(i)\le {}&h_{\mathcal P}(i)+2\pi_i+2\pi_j+2\pi_l\\
                     &+D_S(i,j)+K_0(\pi_j+1).
\end{aligned}
\end{equation}
Indeed, take $x\in N(i)\cap B_\Theta$ outside $\mathcal P$.
If $j=l$, the first term on the right of \eqref{cvtransmit} is at
most one, so the second term must be positive. If $j\ne l$, then
\[
 (\Theta A)_{xj}+(\Theta A)_{xl}
 \le1+\sum_{y\in N(j)\cap N(l)}\Theta_{xy}.
\]
Thus either the two comparisons incur a total contribution of at
least one from $A\overline\Theta$, or the intersection sum supplies
at least one unit. Summing the contributions of the opposite sign
costs at most $2\pi_i+2\pi_j+2\pi_l$ by \eqref{cvcancel}.
For the intersection sum, the terms with $y\in S$ cost at most
$D_S(i,j)$. For $y\notin S$ the column sum is at most $K_0$,
and there are at most $1+R_{jl}\le1+\pi_j$ columns when $j\ne l$.
This proves \eqref{cvdouble}.

\begin{proposition}[Row sums at most one outside a linear set]\label{cvsparse}
For every candidate $H$ with $q\ge10^{1400}$ there is a set $S_0$
containing $\mathcal P$, with $|S_0|\le10^{1361}q$, such that, on
$L=V\setminus S_0$,
\begin{equation}\label{cvslim}
            R(i,L)\le1,\qquad U(i,L)\le1\qquad(i\in L).
\end{equation}
Consequently each restricted matrix is the adjacency matrix of a
matching, allowing isolated vertices.
\end{proposition}
\begin{proof}
Fix $\Theta$. Mark the exceptional vertices in \eqref{cvneighbors}
for $X=B_\Theta$, $w=10^{430}$, using \eqref{scarce}. Mark also
the two exceptional sets in \eqref{cvscreens}, using $10^{1350}$
for the first and $10^{435}$ for the second.

For the possible common column in \eqref{cvdouble} use
$S=\{y:\pi_y>10^{900}\}$. We have $|S|\le10^{-899}q^2$, so
$10^6(10^{435})^2|S|\le10^{-23}q^2$. Mark the set supplied by
Lemma~\ref{cvrectangles} for this $S$ and $w=10^{435}$.
Finally mark $\mathcal P$. The total cost is at most
\[
 (2000\cdot10^{430}+10\cdot10^{1350}+10^5\cdot10^{435}
                   +2\cdot10^6\cdot10^{870}+202)q<10^{1360}q.
\]

If an unmarked row had two units on unmarked columns, choose
$j,l$ as in \eqref{cvdouble}, including the possibility of a
single column of weight at least two. That inequality would give
\[
 \frac{q}{2\cdot10^{430}}
 \le\frac{2q}{10^{435}}+\frac{6q}{10^{1350}}
                 +10^{900}\left(\frac{q}{10^{1350}}+1\right)
 <\frac{3q}{10^{435}},
\]
where the last step uses $q\ge10^{1400}$. This is a contradiction.
Take the union of the marked sets for $R$ and $U$. Further
restriction can only decrease either row sum. The union has the
required size and the two matrices are symmetric with zero diagonal
and nonnegative integral entries.
\end{proof}

\subsection{A cover or many nonadjacent partners}

We now want to distinguish a matching of linear size from one
which occupies nearly the entire unmarked set. For $L\subseteq V$
put
\begin{align*}
 \mathcal F_\Theta(L)&=\{i\in L:\text{some }j\in L\setminus N(i)
                                      \text{ has }\Theta_{ij}>0\},\\
 \mathcal L_\Theta(L)&=\{i\in L:\text{some }j\in L\cap N(i)
                                      \text{ has }\Theta_{ij}>0\}.
\end{align*}
Adjacency in these definitions is always in $H$. We say that a
set covers $\Theta$ if the restriction of $\Theta$ to its
complement is zero.

\begin{lemma}\label{cvavoid}
Let $w\ge1$ be an integer, $100w\le q$,
$10^{10}w^2|S|\le q^2$ and $w|X|\ge q^2$. There is a set $B$
of at most $10^{11}w^2q$ vertices with the following property.
If $i,j\notin B$ and $\Theta_{ij}>0$, there are
\begin{equation}\label{cvwitness}
 x\in X\cap N(i),\qquad y\in N(j)\setminus S,\qquad
 \Theta_{xy}>0,\qquad x\ne j,\qquad R_{jx}=0.
\end{equation}
\end{lemma}
\begin{proof}
Mark the exceptional set in \eqref{cvneighbors} for $X,w$.
In both estimates of \eqref{cvscreens} and in
Lemma~\ref{cvrectangles} use $100w$. Include $\mathcal P$.
The size condition for the rectangle lemma is exactly the one
in the hypothesis. The total number marked is at most
\[
 (2000w+1000w+10^7w+2\cdot10^{10}w^2+202)q
                         \le10^{11}w^2q.
\]
Suppose that an unmarked pair has no witnesses as in
\eqref{cvwitness}. In counting $x\in X\cap N(i)$, first allow
$h_{\mathcal P}(i)$ exceptions, then $x=j$ and the vertices with
$R_{jx}>0$. These last two allowances cost at most $1+\pi_j$.
For every other $x$ the contribution to $(\Theta A)_{xj}$ must
come from columns in $S$. By \eqref{cvtransmit} and
\eqref{cvcancel} we obtain
\[
 \frac{q}{2w}\le h_X(i)\le h_{\mathcal P}(i)+D_S(i,j)
                         +\pi_i+3\pi_j+1\le\frac{7q}{100w}.
\]
This proves the lemma.
\end{proof}

\begin{lemma}[Dichotomy]\label{cvdichotomy}
Suppose $\Theta(i,L)\le1$ for $i\in L=V\setminus S$.
If $w\ge1$ is an integer with
\[
             10^{10}w^2|S|\le q^2,\qquad 10^{12}w^3\le q,
\]
then either $\Theta$ has a cover of size at most
$|S|+10^{11}w^2q$, or
\begin{equation}\label{cvfar}
                    w|L\setminus\mathcal F_\Theta(L)|\le2q^2.
\end{equation}
\end{lemma}
\begin{proof}
We first prove $w|\mathcal L_\Theta(L)|\le q^2$.
Otherwise apply Lemma~\ref{cvavoid} with $X=\mathcal L_\Theta(L)$.
Every adjacent matched pair $i,j$ in $L$ must meet the resulting
set $B$. Indeed if both ends avoid $B$, take $x,y$ from
\eqref{cvwitness}. The partner of $x$ in $L$ is unique, so it is
$y$ and $xy$ is an edge of $H$. Also $y\ne i$, since $i$ already
has partner $j$ and $x\ne j$. Now $i,y$ are two common neighbors
of $j,x$, contradicting $R_{jx}=0$. The adjacent matched pairs
are disjoint, whence
\[
       |\mathcal L_\Theta(L)|\le2|B|\le2\cdot10^{11}w^2q
                                             <q^2/w.
\]
This proves the claim.

Next let $X=\{i\in L:\Theta(i,L)=0\}$. If $w|X|\ge q^2$,
Lemma~\ref{cvavoid} gives a possibly different $B$. The witnesses
in \eqref{cvwitness} cannot exist since $x\in X$ and $y\in L$.
Thus $S\cup B$ covers $\Theta$. Otherwise the union of $X$ and
$\mathcal L_\Theta(L)$ contains $L\setminus\mathcal F_\Theta(L)$,
which gives \eqref{cvfar}.
\end{proof}

\subsection{Why one of the two relations has a small cover}

If the second conclusion of Lemma~\ref{cvdichotomy} holds for both
relations, many vertices have a nonadjacent partner of each kind.
Each such vertex needs a further, adjacent partner by parity.
The cost of these additional partners leaves little room in the
joint budget \eqref{joint}. We will use the neighborhoods of the
vertices of negative deficit to turn this observation into a
strict inequality.

\begin{lemma}\label{cvadjacent}
Suppose $R(i,L)\le1$ on $L$. For every vertex $j$,
\[
       4R^{\rm a}(j,L)\le3d_j+2\Xi(j,V).
\]
Consequently
\begin{equation}\label{cvhigh}
       4R^{\rm a}(I_-,L)\le3(q+2)g_-+2\mathcal T.
\end{equation}
\end{lemma}
\begin{proof}
Consider $\Gamma_j=H[N(j)]$ and $D_j=N(j)\cap L$.
Every vertex of $\Gamma_j$ has at most two neighbors in $D_j$.
Indeed, any two of these neighbors have both that vertex and $j$
as common neighbors. Three would give two partners in $L$ to
each of them. Moreover, the two-element sets of neighbors in
$D_j$ arising in this way are pairwise disjoint. If two such sets
shared just one vertex, it would have two partners in $L$. If the
sets agreed, their two vertices would have three common neighbors,
so the entry of $R$ between them would be at least two.

There are therefore at most $|D_j|/2$ vertices of $\Gamma_j$ with
two neighbors in $D_j$. Summing degrees into $D_j$ gives
\[
   \sum_{x\in D_j}m_{jx}=\sum_{x\in D_j}d_{\Gamma_j}(x)
                              \le d_j+|D_j|/2.
\]
If $z$ vertices $x\in D_j$ have $R_{jx}>0$, the sum is at least
$2z$. Thus $4z\le3d_j$. For any nonnegative integer $a$ we have
$a\le\one_{\{a>0\}}+a(a-1)/2$. Applying this to $R_{jx}$ proves
the first assertion. For $j\in I_-$, integrality gives
$d_j=k+f_j^-\le(q+2)f_j^-$. Sum over those vertices to get
\eqref{cvhigh}.
\end{proof}

\begin{lemma}\label{cvspread}
Suppose $\mathcal P\subseteq S$ and \eqref{cvslim} holds on
$L=V\setminus S$. For any
$X\subseteq\mathcal F_R(L)\cap\mathcal F_U(L)$, put
$\delta=2q^2+10q-2|X|$. Then
\[
                              q^2\le10^{20}\delta.
\]
\end{lemma}
\begin{proof}
We have $\delta\ge q$ since $|X|\le N$. At each vertex in $X$
the two restricted rows each have one unit, both at nonneighbors.
The degree is $k$, so Lemma~\ref{oddneighbor} forces an adjacent
partner in $S$. Counting the two orders across the cut gives
\begin{equation}\label{cvdoublebase}
       4|X|+2\Omega^{\rm n}(S,L)+\Omega(S,S)
                   \le \rho+U(V,V).
\end{equation}
Here the two restricted matrices contribute at least $2|X|$ in
$L\times L$, and the adjacent crossing entries cost at least
$2|X|$ more. Write $\Phi=\sum_i f_i^2$. By \eqref{joint},
\begin{equation}\label{cvlittle}
         R^{\rm n}(S,L)+R(S,S)+\Phi+qF\le2\delta.
\end{equation}
We also have $\mathcal T\le4\delta$. Indeed,
$U(V,V)\ge4|X|-\rho$ by \eqref{cvdoublebase}, so
\eqref{simplebudget} and \eqref{repeatbudget} give
\[
 \mathcal T\le4q^2+16q-8|X|+2\rho
            \le8q^2+20q-8|X|\le4\delta.
\]

Put $C_-=\sum_{i\in I_-}c_i$. We have $I_-\subseteq S$.
The part of $R(I_-,V)$ outside the adjacent crossing entries
is at most $2\delta$ by \eqref{cvlittle}. Lemma~\ref{cvadjacent}
therefore gives
\[
 4\sum_{i\in I_-}\epsilon_i\le3(q+2)g_-+16\delta.
\]
Use \eqref{negativesum}, $g_-\le100q$ and $q\le\delta$ to get
\begin{equation}\label{cvnegative}
                      qg_-\le4C_-+700\delta.
\end{equation}
On the other hand, \eqref{spectrum} and \eqref{cvlittle} give
$\sum_i c_i^2\le F^2+4q\Phi\le12q\delta$. Since
$|I_-|\le100q$, Cauchy--Schwarz gives
\begin{equation}\label{cvhighsquare}
                       C_-^2\le1200q^2\delta.
\end{equation}

We need a lower bound on the mass $g=\sum_i|f_i|$ of the deficits.
For $i\in X$ we have $u_i-\epsilon_i=c_i$, and both restricted rows
have sum one. Thus $U(i,S)-R(i,S)=c_i$. Their sum is at least one by
the adjacent partner condition. For two nonnegative integers
with positive sum, the sum plus the absolute difference is at
least two. Together with Lemma~\ref{massbound} this gives
\[
  2|X|\le\Omega(L,S)+\sum_i|c_i|\le\Omega(L,S)+102qg.
\]
The joint budget gives $2\Omega(L,S)\le4q^2+13q-2|X|$.
Combining these estimates yields
$6|X|\le4q^2+13q+204qg$, and in particular
\[
                        q^2\le1000qg+5\delta.
\]
Since $g=2g_-+F$, substitution of \eqref{cvnegative} and
$qF\le2\delta$ now gives
\[
                   q^2\le8000C_-+1402005\delta.
\]
If $q^2>10^{20}\delta$, then $q^2\le10000C_-$. Squaring and
using \eqref{cvhighsquare} would give
$q^2\le1.2\cdot10^{11}\delta$, a contradiction.
\end{proof}

\begin{proposition}[A linear cover of one of the two relations]\label{cveither}
For every candidate $H$ with $q\ge10^{1500}$, at least one of $R,U$
has a cover of size at most $10^{1362}q$.
\end{proposition}
\begin{proof}
Use $S_0$ from Proposition~\ref{cvsparse} and put $L=V\setminus S_0$.
Apply Lemma~\ref{cvdichotomy} to each relation with $w=10^{40}$.
Indeed $10^{10}w^2|S_0|\le10^{1451}q\le q^2$ and
$10^{12}w^3=10^{132}\le q$. Either cover supplied by the lemma
has size at most $10^{1361}q+10^{91}q\le10^{1362}q$.
If neither is supplied, take
$X=\mathcal F_R(L)\cap\mathcal F_U(L)$. Then
\[
     |X|\ge N-10^{1361}q-4\cdot10^{-40}q^2.
\]
It follows that
\[
  2q^2+10q-2|X|\le8q+2\cdot10^{1361}q+8\cdot10^{-40}q^2
                                    <10^{-38}q^2,
\]
contrary to Lemma~\ref{cvspread}.
\end{proof}

If the cover obtained is for $U$, take its union with a set
$S_0$ from Proposition~\ref{cvsparse}. For every $r\ge10^{1364}$
this gives a set $S$ of size at most $rq$ such that
\begin{equation}\label{cvholes}
 \mathcal P\subseteq S,\qquad R(i,L)\le1\ (i\in L),\qquad
 U(L,L)=0,\qquad L=V\setminus S.
\end{equation}
The first two conditions survive enlargement of $S_0$ and the
third holds because the union contains the $U$-cover. We will
have occasion to change this partition again. The matching in
\eqref{cvholes} belongs to $R$.

\subsection{The integer tolerances and the remaining exclusion}

In \eqref{cvholes} we can apply Lemma~\ref{cvdichotomy} once more
to $R$. To choose its parameter, we first describe how the error
in the number of unmatched or adjacently matched vertices will
be used. Two applications of Cauchy--Schwarz will enlarge this
error. We leave space for each enlargement by choosing three
integer tolerances $d,e,b_0$.

For integers $q,r,s$ write $\mathsf{Window}(q,r,s)$ for the
conditions
\begin{equation}\label{cvwindow}
 r\ge10^6,\qquad q>0,\qquad s>0,\qquad
                   r^{20}s\le q,\qquad r^{20}q\le s^2.
\end{equation}
Write $\mathsf{Jump}(q,r,s,t_0)$ if both $s,t_0$ satisfy
\eqref{cvwindow} for $q,r$ and
\begin{equation}\label{cvjump}
                         r^{20}s q\le t_0^2.
\end{equation}
For later use, if $0\le h<20$ is an integer then
$10^6r^h\le r^{20}$. In a window we consequently have
\[
  10^6r^h s\le q,\qquad 10^6r^h q\le s^2,
                    \qquad 10^6r^h\le s.
\]
For the last inequality use $s^2\le sq$. In a jump we have
$10^6r^hsq\le t_0^2$ and $10^6r^hs\le t_0$, using $t_0\le q$.

We will compare integer counts on the scale $nq$, where $n$
satisfies
\begin{equation}\label{cvroot}
        \mathsf{Root}(q,n):\qquad n\ge1,\quad q\le n^2,
                                    \quad10000n^2\le10001q.
\end{equation}
For $q\ge10^{12}$ take $m=\lfloor\sqrt q\rfloor$ and $n=m+1$.
Then $m\ge10^6$, $m^2\le q<(m+1)^2$ and
$10000(2m+1)\le m^2$. These prove \eqref{cvroot}, including when
$q$ is a square.

\begin{lemma}\label{cvscales}
For every integer $r\ge10^6$ there are integers $u\ge1$ and
$m_*$ such that for every $q\ge m_*$ there are integers $d,e,b_0$
with
\[
 \mathsf{Jump}(q,r,d,e),\qquad \mathsf{Jump}(q,r,e,b_0),
                                    \qquad q\le ud.
\]
\end{lemma}
\begin{proof}
Given a positive integer $w_0$, put $z=2r^{20}w_0^2$ and
$m(z)=\max\{z,r^{20}z^2\}$. For $q\ge m(z)$ set
$s_z=\lfloor q/z\rfloor+1$. Then
\[
 q<zs_z\le q+z\le2q,\qquad r^{20}w_0^2s_z\le q,
       \qquad s_z^2\ge q^2/z^2\ge r^{20}q.
\]
In particular $s_z$ lies in the required window.
Choose successively
\[
   v=2r^{20},\qquad w=2r^{20}v^2,\qquad u=2r^{20}w^2,
   \qquad m_*=\max\{m(v),m(w),m(u)\}.
\]
Use $b_0=s_v$, $e=s_w$, $d=s_u$. We have $q\le ud$.
Also $r^{20}w^2d\le q$ and $q\le we$, so
$r^{20}dq\le q^2/w^2\le e^2$. Similarly
$r^{20}v^2 e\le q$ and $q\le vb_0$ give $r^{20}eq\le b_0^2$.
\end{proof}

\begin{lemma}[Exclusion of the remaining matching]\label{cvimpossible}
Let $H$ be a candidate. There are no integers $r,d,e,b_0,n$ and
set $S$ for which \eqref{cvholes}, \eqref{cvroot} and all the
following conditions hold:
\begin{equation}\label{cvrefined}
\begin{aligned}
 |S|&\le rq, & |L\setminus\mathcal F_R(L)|&\le dq,\\
 &\mathsf{Jump}(q,r,d,e), & &\mathsf{Jump}(q,r,e,b_0).
\end{aligned}
\end{equation}
\end{lemma}

Notice that $d$ need only be a sufficiently small fixed fraction
of $q$ for our application. Its lower bounds ensure that the
estimates below also absorb errors coming from the original set of
size $rq$.

\begin{proof}[Proof of Proposition~\ref{cvuniform} assuming
Lemma~\ref{cvimpossible}]
Fix an integer $r\ge10^{1364}$, and take $u,m_*$ from
Lemma~\ref{cvscales}. Set
\begin{equation}\label{cvconstants}
\begin{aligned}
 b&=r+10^{11}(2u)^2,\\
 q_0&=\max\{m_*,10^{1500},10^{10}(2u)^2r,10^{12}(2u)^3\}.
\end{aligned}
\end{equation}
These choices precede the choice of $q$ and the graph.
For $q\ge q_0$ take the three tolerances from the lemma and
choose $n$ as in \eqref{cvroot}.

By Proposition~\ref{cveither} and the union giving \eqref{cvholes},
either $R$ already has a cover of size at most $rq$, or we have
\eqref{cvholes} with $|S|\le rq$. In the latter case use
Lemma~\ref{cvdichotomy} with $\Theta=R$ and $2u$ in place of $w$.
Indeed,
\[
   10^{10}(2u)^2|S|\le10^{10}(2u)^2rq\le q^2,
   \qquad 10^{12}(2u)^3\le q.
\]
The cover alternative has cost at most $bq$. The other alternative
would give
\[
        |L\setminus\mathcal F_R(L)|\le q^2/u\le dq,
\]
contradicting Lemma~\ref{cvimpossible}. This proves the
proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{blanket}]
Use the constants of Proposition~\ref{cvuniform}. For the graph in
Theorem~\ref{blanket} we have $F=k-2t$ and $8M\le4(k-F)(q-1)$. Thus
it is a candidate by the second case of \eqref{candidatereserve},
including at $2t=q$ and at $t=0$. If $v,w$ are distinct vertices
outside the resulting cover, then $R_{vw}=0$ and hence
$m_{vw}\le1$. All common neighbors in $H$ enter this last count.
\end{proof}

\subsection{Two competing counts on the scale of the square root}

We turn to the proof of Lemma~\ref{cvimpossible}. Assume its
hypotheses from now on. In particular, the matching of repeated
pairs in $L$ leaves at most $dq$ vertices without a nonadjacent
partner there. Our first task is to locate the remaining weight of
the two relations. The outcome will be two sets $C,Z'\subseteq S$,
each of size close to $q$. The set $C$ will account for the large
rows of $U$, and $Z'\times Z'$ will contain nearly $q^2$ units
of $R$.

Here is the comparison we will make once we have constructed the
sets. Write $P=C\cap Z'$ and $p=|P|$. For the single quantity
\begin{equation}\label{cvtarget}
          np+A(Z'\setminus P,Z')+\tfrac12 A(P,P)
\end{equation}
we will obtain a lower bound $1.10nq$ and an upper bound less than
$1.002nq$. The lower bound comes from two common neighbors for
nearly every pair in $Z'$, with nearly all these incidences inside
$Z'$. This suggests an internal degree of about $\sqrt{2q}$.
The competing estimate comes from sets of vertices with an
adjacent matching partner and very few other adjacencies to the
set of partners. Their size will be bounded by $q(n+2)$, with
leading coefficient one. The term $A(P,P)/2$ retains information
when $C$ and $Z'$ overlap substantially. It allows us to use one
comparison for all possible sizes of the overlap.

We record the size relations used below. Equations
\eqref{cvwindow}--\eqref{cvrefined} imply
\begin{equation}\label{cvroom}
 10^6r\le d,\qquad 10^6d\le e,\qquad 10^6e\le b_0,
             \qquad 10^{60}b_0\le q,\qquad n\ge10^{20}.
\end{equation}
For the fourth inequality use $r^{20}b_0\le q$ and $r\ge10^6$.
The last follows from $q\le n^2$. We will also use the stronger
bounds on squares supplied by the jumps.

\subsection{The first estimates for the partition}

For any set $X$ put
\begin{equation}\label{cvreserve}
 v_i(X)=k-h_{X^c}(i)=f_i+h_X(i),\qquad
 \Psi_X(B)=\sum_{i\in B}f_i v_i(X).
\end{equation}
We call $v_i(X)$ the reserve at $i$ for this partition. It counts
how far the number of neighbors outside $X$ falls short of $k$.
The reserve will be nonnegative even where $f_i$ is negative.
Write $\mu_X=U(X^c,X)$ and $\xi_X=R(X^c,X)$.

\begin{lemma}\label{cvcutfacts}
Suppose $\mathcal P\subseteq X$ and $R(i,X^c)\le1$ for $i\in X^c$.
Any two distinct vertices have at most two common neighbors in
$X^c$, and $0\le v_i(X)\le k$ for all $i$. If also
$U(X^c,X^c)=0$, then
\begin{equation}\label{cvbalance}
 \mu_X=R(X^c,X^c)+\xi_X+kF-\Psi_X(X),\qquad
 U(V,V)=2\mu_X+U(X,X).
\end{equation}
For any set $X$ of size at most $rq$ with $r\ge10^6$ we have
\begin{equation}\label{cvresnorm}
                    \sum_i v_i(X)^2\le10r^2q^2.
\end{equation}
\end{lemma}
\begin{proof}
Three common neighbors in $X^c$ would give three pairwise repeated
vertices there. This contradicts the matching property.
Fix $i$ and put $l=h_{X^c}(i)$. For each $x\in N(i)\cap X^c$,
the set $N(x)\setminus\{i\}$ has size $q$. The intersection of
two of these sets has size $R_{xy}$, since $x,y$ already have $i$
in common. The sum of intersection sizes over unordered pairs is
at most $l/2$. The union has size at most $N-1$, so
\[
                  l(q-1/2)\le N-1=qk.
\]
If $l\ge q+2$, the left side is at least $q^2+3q/2-1>qk$.
Thus $l\le k$ by integrality, proving the reserve bounds.

All deficits are supported on $X$. Hence
\[
 \sum_{i\in X^c}c_i=\sum_{j\in X}f_j h_{X^c}(j)=kF-\Psi_X(X).
\]
Summing \eqref{comm} on $X^c$ proves the first identity in
\eqref{cvbalance}, and symmetry proves the second. Finally,
\eqref{spectrum} and $\Phi=\sum_i f_i^2\le3q^2$ give
\[
 \sum_i v_i(X)^2\le2\Phi+2\sum_i h_X(i)^2
                 \le6q^2+2|X|^2+8q|X|\le10r^2q^2.
\]
\end{proof}

\begin{lemma}\label{cvbudgets}
For the partition $S,L$ in \eqref{cvrefined},
\begin{align}
 U(S,S)+\Phi+qF+\mathcal T&\le20dq,\label{cvfirst}\\
 q^2-3dq\le\mu_S&\le q^2+4q,\notag\\
 \xi_S\le2eq,\qquad U^{\rm n}(L,S)&\le3eq,
               \qquad R(S,S)\ge q^2-5eq.\label{cvcrossing}
\end{align}
Moreover $\sum_{i\in S}|c_i|\le eq$ and $|\Psi_S(S)|\le eq$.
\end{lemma}
\begin{proof}
Write $\mathcal F=\mathcal F_R(L)$ and $B_\times=U^{\rm n}(L,S)$.
By \eqref{cvrefined} and \eqref{cvroom},
\begin{equation}\label{cvbusy}
      q^2-2dq\le |\mathcal F|\le R(L,L)\le |L|.
\end{equation}
Also $2\mu_S\le U(V,V)\le2q^2+8q$. At a vertex of $\mathcal F$,
the unique repeated partner in $L$ is a nonneighbor, and there
are no $U$-partners in $L$. Lemma~\ref{oddneighbor} gives
an adjacent partner in $S$. Consequently
\begin{equation}\label{cvcharge}
                 |\mathcal F|+B_\times\le\mu_S+\xi_S.
\end{equation}

The signed sum $\Psi_S(S)$ in \eqref{cvbalance} could reduce the
lower bound on $\mu_S$. We bound it first in terms of the same
$B_\times$ as in \eqref{cvcharge}. By \eqref{cvresnorm},
\[
 \left(r\sum_{i\in S}v_i(S)\right)^2
       \le10r^5q^3\le d^2q^2.
\]
Here the last inequality uses $r^{20}q\le d^2$. For each $i$,
\[
 kf_i\le U^{\rm n}(i,L)+2rk.
\]
Indeed, $qf_i\le u_i+|c_i|$ by \eqref{comm}, and
$u_i\le U^{\rm n}(i,L)+|S|+d_i$. Use $f_i\le k$,
$d_i\le102q$, $|c_i|\le202q$ and $r\ge10^6$.
Multiply by $v_i(S)/k\in[0,1]$ and sum on $S$. We obtain
\[
                   \Psi_S(S)\le B_\times+2dq.
\]
Using \eqref{cvcharge} to eliminate $B_\times$ in
\eqref{cvbalance} gives the lower bound
\begin{equation}\label{cvmid}
  2\mu_S\ge R(L,L)+|\mathcal F|+kF-2dq
                                \ge2q^2+qF-6dq.
\end{equation}
This proves the required lower bound on $\mu_S$.

Since $U(V,V)=2\mu_S+U(S,S)$, \eqref{simplebudget} now yields
\[
       U(S,S)+\Phi+qF+\mathcal T/2\le6dq+8q.
\]
Doubling and using nonnegativity proves \eqref{cvfirst}.
In particular $F\le20d$. The summed row identity gives
\[
 \rho=U(V,V)+\Phi-(2q+1)F\ge2q^2-100dq.
\]

We can now improve the bound on the signed sum without reference
to $B_\times$. By \eqref{spectrum} and \eqref{cvfirst},
\[
       \sum_i c_i^2\le F^2+4q\Phi\le100dq^2.
\]
Apply Cauchy--Schwarz to this sum and to \eqref{cvresnorm} to get
\[
 \left(\sum_{i\in S}|c_i|\right)^2\le100rdq^3,\qquad
             \Psi_S(S)^2\le200r^2dq^3.
\]
Both are at most $e^2q^2$ by the first jump. Thus
\eqref{cvbalance} and \eqref{cvbusy} give
$\xi_S\le2dq+4q+eq\le2eq$. Equation~\eqref{cvcharge} gives
$B_\times\le2dq+4q+2eq\le3eq$.
Finally,
\[
 R(S,S)=\rho-R(L,L)-2\xi_S
       \ge2q^2-100dq-N-4eq\ge q^2-5eq.
\]
\end{proof}

The following table summarizes the situation. Each entry gives
$(R,U)$ on the indicated block, with an error of at most $5eq$
in each coordinate. For the upper bound on $R(S,S)$ use
$\rho\le2q^2+2q-4$ and \eqref{cvbusy}. The zero for $U(L,L)$
is exact.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
 & $L$ & $S$\\
\midrule
$L$ & $(q^2,0)$ & $(0,q^2)$\\
$S$ & $(0,q^2)$ & $(q^2,0)$\\
\bottomrule
\end{tabular}
\end{center}
The crossing pairs of $U$ will identify a set of large rows in
$S$. The row identity will then tell us where to look for the
repeated pairs inside $S$.

\subsection{Grouping vertices by their missing partner}

Call $x$ \emph{tidy} if $x\in\mathcal F_R(L)$ and its full row
sums satisfy $\epsilon_x=u_x=1$. Write $x'$ for its unique
$R$-partner and $s(x)$ for its unique $U$-partner, which we call
its \emph{hub}. Call $x$ \emph{clean} if it is tidy and $x'$ is
tidy as well. Denote the clean set by $\mathcal G$.

\begin{lemma}\label{cvclean}
The map $x\mapsto x'$ is a fixed-point-free involution of
$\mathcal G$. For $x\in\mathcal G$ we have $x'\in L\setminus N(x)$,
$s(x)\in S\cap N(x)$ and $c_x=0$. Moreover,
\begin{equation}\label{cvcleansize}
 |V\setminus\mathcal G|\le20eq,\qquad
 \big||\mathcal G|-q^2\big|\le21eq,\qquad
 A(S,V\setminus\mathcal G)\le b_0q.
\end{equation}
For any $j\in V$ and $x\in\mathcal G$,
\begin{equation}\label{cvcompare}
 A_{jx'}-A_{js(x)}
 =f_j(1-A_{jx})+R(j,N(x))-U(j,N(x)).
\end{equation}
\end{lemma}
\begin{proof}
For $i\in\mathcal F_R(L)$, write $r_i=R(i,S)$ and $u_i=U(i,S)$,
where the latter equality uses \eqref{cvholes}. We have
$\epsilon_i=1+r_i$ and $r_i+u_i\ge1$ by parity. Thus
\[
      1+\one_{\{i\text{ is not tidy}\}}\le u_i+2r_i.
\]
Indeed if $r_i=0$ the only tidy possibility is $u_i=1$, and if
$r_i\ge1$ the right side is already at least two.
By Lemma~\ref{cvbudgets} and \eqref{cvbusy}, the number of
nontidy vertices in $\mathcal F_R(L)$ is at most
$4q+2dq+4eq\le5eq$. Including the complement of
$\mathcal F_R(L)$ costs at most $q+1+2dq$ more vertices.
A tidy vertex lost in passing to $\mathcal G$ has a nontidy
partner in the matching on $L$. Distinct lost vertices have
distinct such partners. In particular, even allowing three times
the number of nontidy vertices gives the first bound in
\eqref{cvcleansize}. The second follows from $|V|=N$.

The second jump and \eqref{between} give
\[
 A(S,V\setminus\mathcal G)^2
 \le20eq\bigl(|S|^2+4q|S|\bigr)\le40r^2eq^3\le b_0^2q^2.
\]
By symmetry and the unit row sums, $(x')'=x$, so the clean set
is preserved by the matching. Its pairs are nonadjacent by
definition. The hub belongs to $S$ by \eqref{cvholes} and is
adjacent to $x$ by Lemma~\ref{oddneighbor}. Since $f_x=0$,
$u_x=\epsilon_x=1$ implies $c_x=0$. Finally expand the $(j,x)$
entry of \eqref{comm}. The two unit rows give
$(AR)_{jx}=A_{jx'}$ and $(AU)_{jx}=A_{js(x)}$, which yields
\eqref{cvcompare}.
\end{proof}

For $i\in S$ let
\[
 G_i=\{x\in\mathcal G:s(x)=i\},\qquad g_i=|G_i|,\qquad
 \mathcal J=\{i\in S:g_i\ge7\}.
\]
The vertices of $\mathcal J$ will be called \emph{major}.
The threshold seven has a local explanation. A group of this size
allows at most one clean neighbor of its hub to belong to a
different group.

\begin{lemma}\label{cvmajor}
For $i\in\mathcal J$,
\begin{equation}\label{cvgrouptight}
                    g_i\le h_{\mathcal G}(i)\le g_i+1.
\end{equation}
Furthermore,
\begin{align}
 \sum_{i\in S}|g_i-q\one_{\mathcal J}(i)|&\le2b_0q,
       &\big||\mathcal J|-q\big|&\le3b_0,\label{cvmajorerror}\\
 \sum_{i\in S}|u_i-q\one_{\mathcal J}(i)|&\le3b_0q.
                                                     \label{cvmajoru}
\end{align}
\end{lemma}
\begin{proof}
We have $G_i\subseteq N(i)\cap\mathcal G$. For $j\ne i$,
\begin{equation}\label{cvgroupcommon}
                         |G_i\cap N(j)|\le2
\end{equation}
since these are common neighbors of $i,j$ in $L$.
Let $y$ be a clean neighbor of $i$ with $s(y)\ne i$. For $x\in G_i$,
\eqref{cvcompare} at $x,y$ gives
\[
                       A_{yx'}-1=A_{xy'}-A_{xs(y)}.
\]
Unless $x\in N(s(y))$, this forces $A_{yx'}=1$.
If $y,z$ were two different such neighbors, at most two members
of $G_i$ would be exceptional for each of $y,z$ by
\eqref{cvgroupcommon}. The mates of every remaining member would
be common neighbors of $y,z$ in $L$. They are distinct and there
are at most two of them. Thus $g_i\le2+2+2=6$, proving
\eqref{cvgrouptight}.

For a major vertex use $d_i=k-f_i$ in \eqref{cvgrouptight}.
For any other vertex of $S$ use $g_i\le6$. Both cases give
\[
 |g_i-q\one_{\mathcal J}(i)|
       \le6+|f_i|+h_{V\setminus\mathcal G}(i).
\]
Summing gives at most $6|S|+202q+b_0q\le2b_0q$.
Since $\sum_{i\in S}g_i=|\mathcal G|$, the second bound of
\eqref{cvmajorerror} follows from \eqref{cvcleansize} and
$21e\le b_0$. Finally $g_i\le u_i$ and
\[
 \sum_{i\in S}|u_i-g_i|=\mu_S+U(S,S)-|\mathcal G|
                   \le4q+20dq+21eq\le b_0q.
\]
This proves \eqref{cvmajoru}.
\end{proof}

\subsection{Where the repeated weight lies inside the exceptional set}

The estimate for $u_i$ suggests taking the integer
\begin{equation}\label{cvindex}
 z_i=\one_{\mathcal J}(i)-f_i,\qquad
             Z'=\{i\in S:z_i>0\}.
\end{equation}
Indeed, the signed row identity predicts $R(i,S)$ close to
$qz_i$. We retain every positive value of $z_i$ in $Z'$ and
estimate the cost of values different from one.

\begin{lemma}\label{cvcore}
We have
\begin{align}
 \sum_{i\in S}|R(i,S)-qz_i|&\le4b_0q,
       &R(S\setminus Z',S)&\le4b_0q,\label{cvrowz}\\
 R(Z',Z')&\ge q^2-10b_0q,
       &\big||Z'|-q\big|&\le11b_0,\label{cvsizez}\\
 \sum_{i\in S}|z_i-\one_{Z'}(i)|&\le22b_0,
       &\sum_{i,j\in Z'}(R_{ij}-1)^2&\le40b_0q.\label{cverrorz}
\end{align}
\end{lemma}
\begin{proof}
From \eqref{comm},
\[
 R(i,S)-qz_i=u_i-q\one_{\mathcal J}(i)-c_i-R(i,L).
\]
The sum of the absolute values is at most $3b_0q+eq+2eq$
by \eqref{cvmajoru} and Lemma~\ref{cvbudgets}. On $S\setminus Z'$
the index $z_i$ is nonpositive, so this also bounds the repeated
weight in those rows on $S$. Losing at most twice that weight in
restricting $R(S,S)$ to $Z'\times Z'$ gives
\[
 R(Z',Z')\ge q^2-5eq-8b_0q\ge q^2-10b_0q.
\]

Since $z_i$ is integral, $|z_i-\one_{Z'}(i)|+\one_{Z'}(i)=|z_i|$
on $S$. The negative part of $z_i$ is bounded by
$|R(i,S)-qz_i|/q$, and $\sum_{i\in S}z_i=|\mathcal J|-F$.
Thus
\begin{equation}\label{cvzsum}
   \sum_{i\in S}|z_i-\one_{Z'}(i)|+|Z'|
                       \le |\mathcal J|-F+8b_0\le q+11b_0.
\end{equation}
For the reverse size bound use $R_{ij}\le1+\Xi_{ij}$. We obtain
$|Z'|^2\ge q^2-10b_0q-20dq$. If $|Z'|<q$, then
$q(q-|Z'|)\le q^2-|Z'|^2\le11b_0q$. This proves
\eqref{cvsizez}, and \eqref{cvzsum} gives the first inequality of
\eqref{cverrorz}. For the last one use the exact identity
\[
 \sum_{i,j\in Z'}(R_{ij}-1)^2
       =|Z'|^2+\Xi(Z',Z')-R(Z',Z').
\]
The right side is at most
$32b_0q+121b_0^2+20dq\le40b_0q$ by \eqref{cvroom}.
\end{proof}

We also need a subset of the major vertices with pointwise bounds.
Let $\beta_i=U^{\rm n}(i,V)$ and put
\begin{equation}\label{cvclub}
 C=\left\{i\in\mathcal J:
      100\bigl(|g_i-q|+\beta_i+q|z_i-\one_{Z'}(i)|\bigr)\le q
                                             \right\}.
\end{equation}
These three conditions will give a large group, few missing pairs
at nonneighbors, and an exact deficit on each retained vertex.
Indeed, integrality of $z_i$ gives
\begin{equation}\label{cvclubterms}
       g_i\ge0.99q,\qquad \beta_i\le q/100,\qquad
                     f_i=1-\one_{Z'}(i)\qquad(i\in C).
\end{equation}
From \eqref{cvfirst} and \eqref{cvcrossing},
$\sum_{i\in S}\beta_i\le3eq+20dq\le4eq$. Thus the sum on
$\mathcal J$ of the quantities in parentheses in \eqref{cvclub}
is at most $2b_0q+4eq+22b_0q\le30b_0q$. Consequently
\begin{equation}\label{cvclubsize}
         |\mathcal J\setminus C|\le3000b_0,\qquad |C|\le q+3b_0.
\end{equation}
The estimates for the rows outside the two sets are
\begin{equation}\label{cvoutside}
     U(S\setminus C,V)\le4000b_0q,\qquad
     R(S\setminus Z',V)\le5b_0q.
\end{equation}
The first follows from \eqref{cvmajoru} by allowing $q$ for each
vertex of $\mathcal J\setminus C$. For the second add $\xi_S$ to
the last bound of \eqref{cvrowz}.

\subsection{Common neighbors of pairs in the core}

The set $Z'$ in \eqref{cvindex} is called the core. We know from
\eqref{cverrorz} that most ordered pairs there have exactly two
common neighbors. We need to know where those neighbors lie.
The important count is the sum of squares of the internal degrees.

\begin{lemma}\label{cvroof}
Put $t_i=h_{Z'}(i)$ and $D_2=\sum_{i\in Z'}t_i^2$. Then
\begin{equation}\label{cvroofdata}
\begin{aligned}
 1000|Z'|&\le1001q, & 10^5t_i&\le q\quad(i\in V),\\
 10^{12}\mathcal T&\le q^2, & 1999q^2&\le1000D_2.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
First we bound the number of vertices with at least two neighbors
in $Z'$. For $x\in\mathcal G$,
\[
 |h_{\mathcal J}(x)-1|
 \le h_{\mathcal J}(x)+1-2\one_{\mathcal J}(s(x)).
\]
If the hub is major then $h_{\mathcal J}(x)\ge1$, which justifies
the subtraction. On summing, \eqref{cvgrouptight} gives
\begin{align*}
 \sum_{x\in\mathcal G}|h_{\mathcal J}(x)-1|
 &\le\sum_{i\in\mathcal J}(g_i+1)+|\mathcal G|
                                  -2\sum_{i\in\mathcal J}g_i\\
 &\le |\mathcal J|+\sum_{i\in S\setminus\mathcal J}g_i
 \le7|S|.
\end{align*}
For these $x$ we have $c_x=0$. Therefore
\[
 h_{\mathcal J}(x)-t_x
       =\sum_{i\in N(x)}(z_i-\one_{Z'}(i)).
\]
The summand vanishes off $S$. Using $\max d_i\le102q$ and
\eqref{cverrorz} gives
\[
        \sum_{x\in\mathcal G}|t_x-1|
                 \le7|S|+102q\cdot22b_0.
\]
Together with \eqref{cvcleansize} this bounds
$|\{i:t_i\ge2\}|$ by $3000b_0q$.

To count repeated pairs through a vertex $i$, set
\[
 \omega_i=R(N(i)\cap Z',N(i)\cap Z'),\qquad
 \mathcal E=\sum_{a,b\in Z'}(R_{ab}-1)^2.
\]
For every $X\subseteq V$ we have
\begin{align}
 \sum_{i\in X}\omega_i&\le2R(X,V)+\mathcal T,\label{cvtraffic}\\
 \sum_{i\in X}t_i(t_i-1)&\le\sum_{i\in X}\omega_i+
                                      \mathcal E.\label{cvtrafficpairs}
\end{align}
The first follows from \eqref{opposite} by allowing all neighbors
of $i$. For the second, fix distinct $a,b\in Z'$ and count their
common neighbors in $X$. If $R_{ab}\ge1$ the factor $R_{ab}$ in
$\omega_i$ already counts all of them. If $R_{ab}=0$ there is at
most one, paid for by $(R_{ab}-1)^2$.

For the external count take $X=\{i\notin Z':t_i\ge2\}$.
The rows in $X\cap L$ carry at most $|X|+\xi_S$ repeated weight,
and the rows in $X\cap S$ carry at most $5b_0q$ by
\eqref{cvoutside}. Since $\omega_i=0$ for $t_i\le1$,
\begin{align*}
 \sum_{i\notin Z'}\omega_i
 &\le2(3000b_0q+2eq+5b_0q)+20dq\le7100b_0q,\\
 \sum_{i\notin Z'}t_i(t_i-1)&\le7200b_0q.
\end{align*}
On the other hand,
\[
               2|Z'|^2\le\sum_{i\in V}t_i(t_i-1)+2\mathcal E.
\]
For distinct $a,b\in Z'$ with $R_{ab}>0$ there are at least two
common neighbors. Every pair with $R_{ab}=0$, including each
diagonal position, is covered by the error $2(R_{ab}-1)^2$.
Using $t_i(t_i-1)\le t_i^2$ inside $Z'$ gives
\[
 D_2\ge2|Z'|^2-7200b_0q-80b_0q\ge2q^2-7400b_0q.
\]

We also need a bound valid at every single vertex. For all $i$,
\[
 R(i,L)\le1+\xi_S,\qquad R(i,S)\le|S|+\mathcal T,
                    \qquad \epsilon_i\le4eq.
\]
For the first bound use the matching if $i\in L$ and symmetry if
$i\in S$. The second follows from $R_{ij}\le1+\Xi_{ij}$.
Equations \eqref{cvtraffic}--\eqref{cvtrafficpairs} for $X=\{i\}$
now give $t_i(t_i-1)\le8eq+20dq+40b_0q\le41b_0q$.
Since $t_i\le102q$ and $b_0\ge1$, this gives $t_i^2\le143b_0q$.
All four bounds in \eqref{cvroofdata} now follow from
\eqref{cvroom}, \eqref{cvsizez}, \eqref{cvfirst} and the lower
bound for $D_2$.
\end{proof}

\subsection{The lower bound from a fourth moment}

We give the estimate for every subset of the core. The freedom
to choose that subset is important, since the set of large
$U$-rows and the core may intersect in many different ways.

\begin{lemma}[Lower bound from a fourth moment]\label{cvseparate}
Let a graph with adjacency matrix $A$ and a set $Z'$ satisfy
\eqref{cvroofdata}, with $q\ge10^{12}$ and $n$ as in
\eqref{cvroot}. Then for every $P\subseteq Z'$,
\begin{equation}\label{cvseparation}
 110nq\le100n|P|+100A(Z'\setminus P,Z')+50A(P,P).
\end{equation}
\end{lemma}
\begin{proof}
For a nonnegative vector $v$ we first prove
\begin{equation}\label{cvgram}
      \sum_{x\in Z'}(Av)_x^2
             \le2\left(\sum_i v_i\right)^2+\frac{q}{1000}\sum_i v_i^2.
\end{equation}
Expanding the left side gives
$\sum_{i,j}|N(i)\cap N(j)\cap Z'|v_iv_j$.
For $i\ne j$ the intersection size is at most
$2+(R_{ij}-1)^+$. On the diagonal it is $t_i\le q/10^5$.
The matrix with entries $(R_{ij}-1)^+$ has squared Frobenius norm
at most $\mathcal T$, since $((a-1)^+)^2\le a(a-1)$ for every
nonnegative integer $a$. Its inner product with $vv^{\mathsf T}$
is at most $10^{-6}q\sum_i v_i^2$ by \eqref{cvroofdata}.
Together with the diagonal contribution this proves \eqref{cvgram}.

For $v=\one_X$, Cauchy--Schwarz on $Z'$ gives
\[
 A(X,Z')^2\le|Z'|\bigl(2|X|^2+q|X|/1000\bigr)
                   \le n^2(1.50|X|+0.01q)^2.
\]
For the second inequality use $|Z'|\le1.001q$, $q\le n^2$,
$2\cdot1.001<1.50^2$ and $1.001/1000<2\cdot1.50\cdot0.01$.
In particular,
\begin{equation}\label{cvupperinc}
                      A(X,Z')\le1.50n|X|+0.01nq.
\end{equation}
Taking $X=Z'$ in \eqref{cvgram} also gives $D_2\le3q^2$.

Now use $v_i=\one_{Z'}(i)t_i$ in the same estimate. Write
$D_1=A(Z',Z')$. Then $\sum_i v_i=D_1$, $\sum_i v_i^2=D_2$ and,
by symmetry, $\sum_{x\in Z'}(Av)_x=D_2$.
A second application of Cauchy--Schwarz gives the fourth moment
inequality
\begin{equation}\label{cvquartic}
              D_2^2\le|Z'|\bigl(2D_1^2+qD_2/1000\bigr).
\end{equation}
It follows that $D_1\ge1.35nq$. Otherwise, after dividing
\eqref{cvquartic} by $q^4$, the bounds on $D_2$, $|Z'|$ and
$n^2$ would give
\[
      1.999^2\le1.001\bigl(2\cdot1.35^2\cdot1.0001+0.003\bigr),
\]
which is false.

Put $\zeta=A(Z'\setminus P,Z')$. Since $D_1=\zeta+A(P,Z')$,
\eqref{cvupperinc} gives $\zeta\ge1.34nq-1.50n|P|$.
Also $D_1\le2\zeta+A(P,P)$ by symmetry, whence
$\zeta+A(P,P)/2\ge0.675nq$. Take two thirds of the first lower bound
and one third of the second. We obtain
\[
 n|P|+\zeta+\tfrac16 A(P,P)\ge\frac{671}{600}nq.
\]
Increasing the coefficient of $A(P,P)$ to $1/2$ and weakening
$671/600$ to $1.10$ proves \eqref{cvseparation}.
\end{proof}

\subsection{Adjacency inside the set of large groups}

We next connect the last term of \eqref{cvseparation} to the
missing pairs. We will also need a bound on the internal
adjacencies starting at the vertices of $C$ with deficit one.
Both follow from a single restriction on the neighbors of a hub.

\begin{lemma}\label{cvtraces}
For every $i\in C$ there is at most one $j\in C$ satisfying
\[
                A_{ij}=1\quad\text{and}\quad(f_j=1\text{ or }U_{ij}=0).
\]
Consequently
\begin{equation}\label{cvtraceineq}
 A(C\setminus Z',C)\le|C|,\qquad
          A(P,P)\le U(P,P)+|P|\quad(P\subseteq C).
\end{equation}
\end{lemma}
\begin{proof}
Fix $i\in C$ and an adjacent $j\in C$. For $x\in G_i$ we have
$U_{xi}=1$, so $j\notin N(x)$ since $j\in N(i)$. The vertices
$x,j$ are distinct and have $i$ as a common neighbor. They have
no other common neighbor, because the unique repeated partner of
$x$ lies in $L$ and $j\in S$. Thus every $y\in N(x)\setminus\{i\}$
is a nonneighbor of $j$. Equation~\eqref{cvcompare} gives
\[
       1+f_j-U_{ij}\le A_{jx'}+
                            U^{\rm n}(j,N(x)\setminus\{i\}).
\]
For each $y\ne i$, at most two $x\in G_i$ have $y\in N(x)$ by
\eqref{cvgroupcommon}. The last term therefore costs at most
$2\beta_j$ on summing over $G_i$.

By \eqref{cvclubterms}, $f_j\in\{0,1\}$. If $j$ satisfies the
condition of the lemma then $1+f_j-U_{ij}\ge1$, so
\[
                   \sum_{x\in G_i}A_{jx'}\ge g_i-2\beta_j.
\]
If two distinct vertices $j,l$ satisfied it, their two sums would
be at least $2g_i-0.04q$ in total. The mates $x'$ are distinct
vertices of $L$, so at most two are counted in both sums by
Lemma~\ref{cvcutfacts}. Hence $2g_i-0.04q\le g_i+2$, contrary to
$g_i\ge0.99q$.

Every vertex of $C\setminus Z'$ has deficit one. Summing the
restriction towards this set and using symmetry gives the first
inequality of \eqref{cvtraceineq}. In a row indexed by $P$, every
adjacency to $P$ with $U_{ij}=0$ is among the at most one allowed
exception. This gives the second inequality.
\end{proof}

\subsection{Changing the exceptional set}

The original set $S$ may have $rq$ vertices. We need a new set
consisting essentially of $C\cup Z'$ to exploit the cancellation
of the deficits. We shall keep the matching property and the
vanishing of $U$ outside the new set. The clean set $\mathcal G$,
its mates $x'$ and its hubs $s(x)$ continue to refer to the
original partition $S,L$.

Let $W$ consist of the vertices $i\notin C\cup Z'$ satisfying at
least one of
\[
           q<2q|f_i|+1001\pi_i,\qquad
           q<1000h_{V\setminus\mathcal G}(i).
\]
These are the additional vertices we must keep exceptional. Put
\begin{equation}\label{cvtrim}
                 T=C\cup Z'\cup W,\qquad L'=V\setminus T.
\end{equation}
The change of partition may transfer vertices in either direction.

\begin{lemma}\label{cvnewcut}
We have
\begin{align}
 |W|&\le10^8b_0, & |T|&\le3q,\label{cvnewsize}\\
 \mathcal P&\subseteq T, & U(L',L')&=0,\qquad R(i,L')\le1
                                             \quad(i\in L'),\label{cvnewholes}\\
 R(L',T)&\le6b_0q, & \sum_{i\in L',\,j\in T}R_{ij}^2&\le7b_0q.
                                                     \label{cvmoved}
\end{align}
Every $i\in L'$ satisfies
\begin{equation}\label{cvstrong}
   f_i=0,\qquad \pi_i\le q/1000,\qquad
   h_{\mathcal G}(i)\ge0.999q,\qquad h_S(i)\le q/1000.
\end{equation}
\end{lemma}
\begin{proof}
For $X\subseteq L$ the matching gives $R(X,V)\le|X|+2eq$.
Since each clean row has $u_i=1$ and the other rows have
nonnegative sum,
\[
 U(X,V)\le |X|+\mu_S-|\mathcal G|\le |X|+22eq.
\]
For an arbitrary $X\subseteq V\setminus(C\cup Z')$ split $X$
into its parts in $L$ and $S$. Using \eqref{cvoutside} and adding
$\mathcal T$ for the squared weights gives
\begin{equation}\label{cvweak}
 \sum_{i\in X}\pi_i\le2|X|+5000b_0q,\qquad
                         \sum_{i\in X}|f_i|\le4000b_0.
\end{equation}
For the second inequality, $f_i=0$ off $S$ and on this $X$ we
have $|f_i|\le |z_i-\one_{Z'}(i)|+\one_{\mathcal J\setminus C}(i)$.
Use \eqref{cverrorz} and \eqref{cvclubsize}.

Take $X$ to be the vertices of $W$ satisfying the first test in
its definition. Equation~\eqref{cvweak} gives
\[
       (q-2002)|X|\le(8000+1001\cdot5000)b_0q,
\]
so $|X|\le10^7b_0$. For the second test put
$B=V\setminus\mathcal G$. We have $|B|\le20eq\le q^2/50000$.
If $1000h_B(i)>q$, then $qh_B(i)-|B|\ge q^2/2000$.
By \eqref{cvvariance} the number of such vertices is at most
\[
           4\cdot10^6\cdot410q^3|B|/q^4\le10^{11}e.
\]
This proves $|W|\le10^8b_0$ by \eqref{cvroom}. In particular,
$|T|\le2q+(14+10^8)b_0\le3q$ by \eqref{cvsizez} and
\eqref{cvclubsize}.

Outside $T$ the failure of the first test gives $f_i=0$ by
integrality, and $\pi_i\le q/1001$. The failure of the second
gives the remaining bounds of \eqref{cvstrong}, since
$S\subseteq V\setminus\mathcal G$ and $d_i=k$.

We prove the two relation bounds anew. For $i,j\in L'$ and
$\Theta_{ij}>0$, apply \eqref{cvtransmit} on $N(i)\cap\mathcal G$.
If $y_\Theta(x)$ denotes $x'$ for $R$ and $s(x)$ for $U$, then
\eqref{cvcancel} gives
\begin{equation}\label{cvthrough}
 h_{\mathcal G}(i)\Theta_{ij}
  \le\sum_{x\in N(i)\cap\mathcal G}A_{j,y_\Theta(x)}
                                         +\pi_i+2\pi_j.
\end{equation}
For $\Theta=U$, group the sum by $s(x)\in N(j)\cap S$.
Each hub different from $i$ occurs at most twice by
\eqref{cvgroupcommon}, while the hub $i$ itself occurs at most
$u_i\le\pi_i$ times. The right side is therefore at most
$2h_S(j)+2\pi_i+2\pi_j\le0.006q$, an impossibility.

For $\Theta=R$ put
\[
              \chi_{ij}=\sum_{x\in N(i)\cap\mathcal G}A_{jx'}.
\]
This sum is at most $h_{\mathcal G}(i)$, so \eqref{cvthrough}
excludes $R_{ij}\ge2$. For distinct $j,l$, injectivity of the
mates and the bound on common neighbors in the original $L$ give
\begin{equation}\label{cvmateoverlap}
                \chi_{ij}+\chi_{il}\le h_{\mathcal G}(i)+2.
\end{equation}
Two different positive entries $R_{ij}$ and $R_{il}$ on $L'$
would consequently imply
$2h_{\mathcal G}(i)\le h_{\mathcal G}(i)+2+0.006q$,
contrary to \eqref{cvstrong}. This proves \eqref{cvnewholes}.

Finally, split the crossing block according to the old partition.
The rows of $T\setminus S$ have total repeated weight at most
$|T|+2eq$. The rows in $L'\cap S$ lie in $S\setminus Z'$. For
rows in $L'\setminus S$ and columns in $T\cap S$ we may use the
original crossing bound. By symmetry this gives
\[
            R(L',T)\le3q+2eq+5b_0q+2eq\le6b_0q.
\]
Adding at most $\mathcal T\le20dq$ gives the square sum in
\eqref{cvmoved}.
\end{proof}

\subsection{The isolated vertices of the new matching}

Put $L_0=\{i\in L':R(i,L')=0\}$. The next estimate brings the
number of isolated vertices below the scale at which we will
compare the two internal adjacency counts. The earlier bound
$dq$ on exceptions to the original nonadjacent matching would be
too large here.

\begin{lemma}\label{cvisolated}
We have $10^8|L_0|\le nq$.
\end{lemma}
\begin{proof}
For $i\in L_0$ and $x\in N(i)\cap\mathcal G$, apply
\eqref{cvcompare} to the clean vertex $x'$ and the vertex $i$.
Since $(x')'=x$, $f_i=0$ and all repeated partners of $i$ lie in
$T$, it gives
\[
                1\le A_{i,s(x')}+\sum_{j\in T}R_{ij}A_{jx'}.
\]
Summing over $x$ gives
\begin{equation}\label{cvsolo}
    h_{\mathcal G}(i)\le
        \sum_{x\in N(i)\cap\mathcal G}A_{i,s(x')}
                                +\sum_{j\in T}R_{ij}\chi_{ij}.
\end{equation}
For a fixed $x\in\mathcal G$ the vertices $x,s(x')$ are distinct,
since $x\in L$ and $s(x')\in S$. They have at most two common
neighbors in $L'$ by \eqref{cvnewholes} and
Lemma~\ref{cvcutfacts}. Thus the first sum in \eqref{cvsolo},
summed over $i\in L_0$, is at most $2|\mathcal G|\le4q^2$.

For fixed $j$, the set $X_j=\{x\in\mathcal G:x'\in N(j)\}$ has
size at most $102q$ by injectivity, and $\chi_{ij}=h_{X_j}(i)$.
By \eqref{spectrum},
\[
               \sum_i\chi_{ij}^2\le |X_j|^2+4q|X_j|\le12000q^2.
\]
Using $|T|\le3q$, \eqref{cvmoved} and Cauchy--Schwarz gives
\begin{align*}
 \left(\sum_{i\in L_0,\,j\in T}R_{ij}\chi_{ij}\right)^2
    &\le7b_0q\cdot36000q^3\\
    &\le10^{-20}n^2q^4.
\end{align*}
For the last step use $10^{60}b_0\le q\le n^2$.
Summing \eqref{cvsolo} and using \eqref{cvstrong} now gives
\[
        0.999q|L_0|\le4q^2+10^{-10}nq^2\le0.999\cdot10^{-8}nq^2,
\]
since $n\ge10^{20}$. This proves the assertion.
\end{proof}

\subsection{The overlap and the signed contribution of the two sets}

For the rest of the proof fix
\begin{equation}\label{cvintersection}
 P=C\cap Z',\qquad p=|P|,\qquad
 C_+=C\setminus Z',\qquad Z_-=Z'\setminus C=Z'\setminus P.
\end{equation}
The reserve now refers to $T$ in \eqref{cvtrim}. Write
\[
 v_i=v_i(T),\qquad V_W=\sum_{i\in W}v_i,\qquad
 \psi=\Psi_T(T\setminus W),\qquad \zeta=A(Z_-,Z').
\]
The contribution $\psi$ will cancel the term $\zeta$ in the desired
upper bound for \eqref{cvtarget}. We also need a bound on the reserve
of each remaining exceptional vertex which improves as $p$ grows.

For any set $X$ with $|X|\le10^8b_0$, \eqref{between} gives
\[
          A(X,T)^2\le |X|\bigl(|T|^2+4q|T|\bigr)
                                 \le21\cdot10^8b_0q^2.
\]
By \eqref{cvresnorm} applied to $T$ with $r=10^6$ and
Cauchy--Schwarz,
\[
                 V_W^2\le10^8b_0\cdot10^{13}q^2.
\]
Both square bounds are at most $10^{21}b_0q^2$. Thus
\begin{equation}\label{cvsparsecost}
 10^{10}A(X,T)\le nq\quad(|X|\le10^8b_0),\qquad
                           10^{10}V_W\le nq,
\end{equation}
since $10^{41}b_0\le q\le n^2$.

To get the pointwise estimate, \eqref{cvfirst} and
\eqref{cvroom} give $|f_i|\le\sqrt{20dq}\le10^{-5}q$.
Also $h_{Z'}(i)\le10^{-5}q$ by \eqref{cvroofdata}. Since
$T=Z'\cup C_+\cup W$, we have
\begin{align*}
 v_i+p&\le |f_i|+h_{Z'}(i)+|C_+|+|W|+p\\
      &\le2\cdot10^{-5}q+q+3b_0+10^8b_0\le1.001q.
\end{align*}
Now choose the integer
\begin{equation}\label{cvcap}
          a=\min\left\{q+1,\left\lfloor\frac{1001q}{1000}
                                              \right\rfloor-p\right\}.
\end{equation}
We have $p\le|C|\le q+3b_0\le1001q/1000$. Since $p$ is integral,
the second entry in the minimum is nonnegative. The reserve is
integral and at most $k$ by Lemma~\ref{cvcutfacts} applied to
\eqref{cvnewholes}. The pointwise estimate therefore yields
\begin{equation}\label{cvreservepoint}
 0\le a\le k,\qquad v_i\le a\quad(i\in W),\qquad
                                      1000(a+p)\le1001q.
\end{equation}

\begin{lemma}\label{cvcrosscost}
The signed contribution of the two sets satisfies
\[
                              10000(\psi+\zeta)\le nq.
\]
\end{lemma}
\begin{proof}
On $C_+$ we have $f_i=1$ by \eqref{cvclubterms}, giving
\begin{equation}\label{cvpositiveterm}
          \Psi_T(C_+)=A(C_+,T)+|C_+|\le A(C_+,T)+2q.
\end{equation}
On $Z'$ the positivity of $z_i=\one_{\mathcal J}(i)-f_i$ implies
$f_i\le0$. Since $v_i\ge0$, each $f_iv_i$ there is nonpositive.
If additionally $i\notin\mathcal J$, then $f_i\le-1$ and
\[
                   f_iv_i\le-v_i=|f_i|-h_T(i).
\]
Thus the negative contribution $-h_T(i)$ can be retained on
$Z_-$ except possibly at vertices of $\mathcal J\setminus C$.
Using \eqref{massl} gives
\begin{equation}\label{cvnegativeterm}
       \Psi_T(Z')+A(Z_-,T)\le202q+A(\mathcal J\setminus C,T).
\end{equation}

The sets $C_+,Z'$ partition $T\setminus W$. In the difference of
the two adjacency counts in \eqref{cvpositiveterm} and
\eqref{cvnegativeterm}, expand
\begin{align*}
 A(C_+,T)&=A(C_+,C)+A(C_+,Z_-)+A(C_+,W),\\
 A(Z_-,T)&=\zeta+A(Z_-,C_+)+A(Z_-,W).
\end{align*}
The middle terms agree by symmetry. By \eqref{cvtraceineq},
$A(C_+,C)\le|C|\le2q$. Dropping the nonpositive term
$-A(Z_-,W)$ now gives
\[
          \psi+\zeta\le206q+A(\mathcal J\setminus C,T)+A(W,T).
\]
Both adjacency counts are at most $10^{-10}nq$ by
\eqref{cvsparsecost}, using \eqref{cvclubsize} and
\eqref{cvnewsize}. Since $n\ge10^{20}$, the right side is at most
$10^{-4}nq$.
\end{proof}

\subsection{The bound of leading coefficient one}

To exploit the preceding cancellation, we must bound the
contribution of $W$ to the signed sum $\Psi_T(T)$. We shall sum
an inequality for the missing pairs at each integer level of the
reserve. The only difficult vertices at a given level are those
whose missing partners all lie in that level set, but which have
no neighbor there. Parity forces them to be adjacent to their
repeated partners.

\begin{lemma}\label{cvlevel}
For every $X\subseteq T$,
\begin{equation}\label{cvlevelineq}
 U(L',X)\le \mu_T-|L'|+\xi_T+|L_0|+q(n+2)+k|X|.
\end{equation}
\end{lemma}
\begin{proof}
Let $Y_X$ consist of vertices $i\in L'$ with the following four
properties. The full row of $R$ has sum one, its unique partner
$i^*$ belongs to $L'$, every $U$-partner of $i$ belongs to $X$,
and $h_X(i)=0$. Let $Y_X^*=\{i^*:i\in Y_X\}$.
The matching on $L'$ makes the partner map injective on $Y_X$.
Since $f_i=0$ there, Lemma~\ref{oddneighbor} forces $A_{i i^*}=1$.

For $i,j\in Y_X$, both $(AU)_{ij}$ and $(AU)_{ji}$ vanish.
The commutator gives $A_{i j^*}=A_{j i^*}$. For $i\ne j$ the
common value must be zero. Otherwise $i,j$ would have the two
distinct common neighbors $i^*,j^*$ and hence $R_{ij}>0$.
This forces $j=i^*$, contradicting $A_{j i^*}=1$ in a loopless
graph. It follows that
\begin{equation}\label{cvblocked}
             A(Y_X,Y_X^*)=|Y_X|=|Y_X^*|.
\end{equation}

Here we need the coefficient in a bound for the common size, so
we give the calculation. Write $x=|Y_X|$. The sum of
$h_{Y_X}(i)$ over all vertices is $kx$, since all vertices in
$Y_X$ have degree $k$. The sum on $Y_X^*$ is $x$ by
\eqref{cvblocked}. The sum of squares over all vertices satisfies
\begin{align*}
 \sum_i h_{Y_X}(i)^2
  &=kx+\sum_{j,l\in Y_X,\,j\ne l}m_{jl}\\
  &\le kx+x(x-1)+R(Y_X,Y_X)\le x^2+kx.
\end{align*}
The last step uses the matching on $L'$. Cauchy--Schwarz on
$V\setminus Y_X^*$ now gives
\[
                      q^2x^2\le(N-x)(x^2+kx).
\]
If $x>0$, divide by $x$ and use $N-k=q^2$ to obtain $x^2\le kN$.
Since $kN=q^3+2q^2+2q+1\le q^2(n+2)^2$, we have in all cases
\begin{equation}\label{cvblockedbound}
                           |Y_X|\le q(n+2).
\end{equation}
This is where the coefficient one on the scale $nq$ enters.

For each $i\in L'$ we claim that
\[
 U(i,X)+1\le U(i,T)+R(i,T)+\one_{L_0}(i)+\one_{Y_X}(i)+h_X(i).
\]
Indeed, if some $U$-partner lies in $T\setminus X$, the difference
$U(i,T)-U(i,X)$ pays for the extra unit. Otherwise all $U$-partners
lie in $X$ by \eqref{cvnewholes}. Unless $i\in L_0$ or $R(i,T)>0$,
its full $R$-row consists of its unique partner in $L'$. It then
either has a neighbor in $X$ or belongs to $Y_X$. This proves the
claim. Summing, using \eqref{cvblockedbound} and
$\sum_{i\in L'}h_X(i)=\sum_{j\in X}h_{L'}(j)\le k|X|$ from
Lemma~\ref{cvcutfacts}, proves \eqref{cvlevelineq}.
\end{proof}

\subsection{Summing the levels and retaining the overlap}

Since the matching on $L'$ has precisely $|L_0|$ isolated vertices,
its ordered weight is $|L'|-|L_0|$. Applying \eqref{cvbalance}
for $T$ gives
\[
                 \mu_T=|L'|-|L_0|+\xi_T+kF-\Psi_T(T).
\]
The missing-pair budget $2\mu_T+U(T,T)\le2q^2+8q$ consequently
yields
\begin{equation}\label{cvbottom}
  2\xi_T+U(T,T)\le2\Psi_T(T)+2|L_0|+2|T|+8q.
\end{equation}
Here we used $|L'|=N-|T|$ and $F\ge1$. We also have
$\mu_T\le |L'|+|T|+4q$.

The next estimate removes $\Psi_T(W)$ from \eqref{cvbottom}.
It is essential to keep the part $U(P,P)$ of the internal count.
It will account for the adjacency term in \eqref{cvtarget} which
remains when the two distinguished sets coincide.

\begin{lemma}\label{cvoffset}
With the notation of \eqref{cvintersection}--\eqref{cvreservepoint},
\begin{equation}\label{cvoffsetbound}
            U(P,P)\le2\psi+4|L_0|+2an+34q+500V_W.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{comm}, $kf_i\le u_i+204q$, using $f_i\le k$ and
$|c_i|\le202q$. Multiplication by $v_i\ge0$ and summation on $W$
give
\begin{equation}\label{cvheavy}
 k\Psi_T(W)\le\sum_{i\in W}v_iU(i,L')+
                   \sum_{i\in W}v_iU(i,T)+204qV_W.
\end{equation}

For the first sum use the sets
$W^{(h)}=\{i\in W:v_i>h\}$ for $h=0,\ldots,a-1$.
Each vertex $i\in W$ occurs exactly $v_i$ times by
\eqref{cvreservepoint}. For $a=0$ both sums over levels are empty.
Thus for any numbers $g_i^*$,
\[
          \sum_{h=0}^{a-1}\sum_{i\in W^{(h)}}g_i^*
                                      =\sum_{i\in W}v_i g_i^*.
\]
Apply Lemma~\ref{cvlevel} at each level, using the upper bound on
$\mu_T$ following \eqref{cvbottom}. Symmetry and the preceding
identity give
\begin{equation}\label{cvweightedout}
 \sum_{i\in W}v_iU(i,L')\le
       a\bigl(|T|+4q+\xi_T+|L_0|+q(n+2)\bigr)+kV_W.
\end{equation}

For the second sum in \eqref{cvheavy}, the part on $W\times W$
is at most $3qV_W$ since $U$ is binary and $|W|\le|T|\le3q$.
For the part on $W\times(T\setminus W)$ use $v_i\le k$.
As $P\subseteq T\setminus W$, both orders of this crossing block
are disjoint from $P\times P$. Hence
\begin{equation}\label{cvweightedinside}
 2\sum_{i\in W}v_iU(i,T)
              \le k\bigl(U(T,T)-U(P,P)\bigr)+6qV_W.
\end{equation}

Insert \eqref{cvweightedout} and \eqref{cvweightedinside} into
\eqref{cvheavy} and multiply by $2/k$. The result is
\begin{align*}
 2\Psi_T(W)\le {}&U(T,T)-U(P,P)\\
 &+\frac{2a}{k}\bigl(\xi_T+|L_0|+|T|+6q+qn\bigr)
                  +\left(2+\frac{414q}{k}\right)V_W.
\end{align*}
Here $414q=6q+2\cdot204q$. Since $0\le a\le k$ and $|T|\le3q$,
the terms with $|T|+6q$ cost at most $18q$, and the term with
$qn$ costs at most $2an$. The coefficient of $V_W$ is at most
$416$. We obtain the convenient bound
\begin{align*}
 2\Psi_T(W)\le {}&2\xi_T+2|L_0|+U(T,T)-U(P,P)\\
                  &+2an+20q+500V_W.
\end{align*}
Now $\Psi_T(T)=\psi+\Psi_T(W)$. Substitute into \eqref{cvbottom}.
The terms $2\xi_T$ and $U(T,T)$ cancel from the two sides, and
$20q+2|T|+8q\le34q$. This proves \eqref{cvoffsetbound}.
\end{proof}

\subsection{Comparing the two bounds}

\begin{proof}[Proof of Lemma~\ref{cvimpossible}]
Recall that $P=C\cap Z'$ and $\zeta=A(Z'\setminus P,Z')$.
The inclusion $P\subseteq Z'$ allows us to apply
Lemma~\ref{cvseparate} with the estimates of Lemma~\ref{cvroof}.
The inclusion $P\subseteq C$ allows us to apply
Lemma~\ref{cvtraces}. Since $W$ is disjoint from $C\cup Z'$, we
also have $P\subseteq T\setminus W$, as used in
Lemma~\ref{cvoffset}. Combining the three estimates gives
\begin{align}
 110nq
  &\le100np+100\zeta+50A(P,P)\notag\\
  &\le100np+100\zeta+50U(P,P)+50p\notag\\
  &\le100n(p+a)+100(\psi+\zeta)+200|L_0|\notag\\
  &\hspace{32mm}{}+1700q+25000V_W+50p.\label{cvlastcomparison}
\end{align}
The choice of $a$ in \eqref{cvcap} makes the first term at most
$100.1nq$. Lemma~\ref{cvcrosscost} bounds the second by $0.01nq$.
The remaining terms satisfy
\[
 200|L_0|\le2\cdot10^{-6}nq,\qquad
 25000V_W\le2.5\cdot10^{-6}nq,
\]
by Lemma~\ref{cvisolated} and \eqref{cvsparsecost}, and
$1700q+50p\le1800q\le1800\cdot10^{-20}nq$ since $p\le2q$.
Thus the right side of \eqref{cvlastcomparison} is at most
\[
 \bigl(100.1+0.01+2\cdot10^{-6}+2.5\cdot10^{-6}
                           +1800\cdot10^{-20}\bigr)nq<100.111nq.
\]
This contradicts \eqref{cvlastcomparison} and completes the
exclusion.
\end{proof}

This completes the proof of Proposition~\ref{cvuniform} and
Theorem~\ref{blanket}, apart from Lemma~\ref{fewimpossible}, which
enters through Corollary~\ref{smallrows} and is proved in
Section~\ref{sec:boundary}. The bound is uniform in $t$, and the
argument has used no host graph. For the next section we return
to a cover $S$ of $R$ supplied by Proposition~\ref{cvuniform}.
On its complement the repeated matrix is zero. Both opposite
pairs of every four-cycle meet $S$, so every such cycle has an
edge inside $S$. The remaining problem is to choose sufficiently
few of these edges to delete.

\section{Choosing the edges to delete}\label{sec:removal}

We now prove Lemma~\ref{rem} in the following form, using the cover
from Section~\ref{sec:cover}.

\begin{proposition}[Uniform deletion]\label{rmuniform}
There is an integer $m\ge10^{1850}$ such that every candidate $H$
with $q\ge m$ has a spanning $C_4$-free subgraph $K$ satisfying
\[
                          100(2E-2e(K))\le q.
\]
\end{proposition}

Recall the cover consisting of the absolute points and the nucleus
in the matching example. It contains $t+k$ edges, yet $t$ of them
suffice to destroy all the four-cycles. We have to make a comparable
selection without knowing the underlying polarity. In this section
a cycle always means a four-cycle.

There will be three changes of graph,
\[
                         H\supseteq G\supseteq G_1\supseteq K.
\]
First we choose which edges to retain at vertices of exceptionally
large degree. The resulting graph $G$ has a new degree deficit and
a new cycle budget. Next we count the cycles carried by individual
edges inside a cover of $G$. Deleting the edges of large load gives
$G_1$. Finally we remove the remaining cycles, using a separate
estimate for graphs with very few cycles.

For any current graph write
\[
 \mathcal C(G)=8N_4(G),\qquad
 \lambda(G,G')=2e(G)-2e(G')\quad(G'\subseteq G).
\]
The second quantity counts both orientations of a deleted edge.
Thus $F_{G'}=F_G+\lambda(G,G')$. We keep the vertex set throughout.
The matrices $A,R,U,Y$ and the quantities $f,F,c,\epsilon,u,
\mathcal T$ always refer to the graph currently being counted.
We insert a graph subscript when comparing two graphs. We use
$J$ for the all-ones matrix and $\mathcal J$ for a set of vertices
of large degree, which we call \emph{centers}.

\subsection{What the cover tells us about the cycles}

For the moment let $S$ be any cover of the repeated pairs in the
current graph, and put $L=V\setminus S$. For distinct $i,j$ let
$m_X(i,j)=|N(i)\cap N(j)\cap X|$, and set $m_X(i,i)=0$. Put
\[
 W_X(i,j)=m_X(i,j)(m_X(i,j)-1),\qquad W=W_V,
 \qquad \Xi_{ij}=R_{ij}(R_{ij}-1).
\]
Thus $W=2R+\Xi$ and $\Xi(V,V)=\mathcal T$. The restriction on $L$
has two consequences,
\begin{equation}\label{rmoutside}
 R(L,L)=0,\qquad m_L(i,j)\le1\quad(i\ne j).
\end{equation}
Indeed, two common neighbors in $L$ would themselves be a repeated
pair in $L$. Also, each of the two opposite pairs of a four-cycle
meets $S$. Choosing one vertex from each of them gives an edge of
the cycle inside $S$ (see Sun
\cite[proof of Proposition~3.3]{sun}). Every vertex of the cycle
in $S$ is incident with such an edge, since the opposite pair
consisting of its two neighbors meets $S$.

Let $M_i$ denote the number of cycles having exactly $i$ vertices
in $S$. Only $M_2,M_3,M_4$ can be nonzero. When there are exactly
two vertices in $S$ they are adjacent on the cycle. Write
$M=M_2+M_3+M_4$ and $\xi=R(L,S)$. Counting a crossing opposite pair
with its $L$-end first gives
\begin{equation}\label{rmcrosscount}
 2M_2+M_3=\sum_{i\in L,\,j\in S}\binom{m_{ij}}2
          =\xi+\tfrac12\Xi(L,S).
\end{equation}
A cycle of the first kind supplies two such pairs and a cycle of
the second kind supplies one. An opposite pair inside $S$ has two
orders, and the two other vertices have two orders as well. Thus
\begin{equation}\label{rmoppositecount}
 W(S,S)=4M_3+8M_4,\qquad
 8M=4\xi+2\Xi(L,S)+W(S,S).
\end{equation}

We shall usually include all vertices of nonzero deficit in $S$.
In this case every vertex of $L$ has degree $k$. We keep the
notation $h_X(i)=|N(i)\cap X|$ and write
\[
 b_i=h_S(i),\qquad v_i=k-h_L(i)=f_i+b_i,\qquad
 \Psi=\sum_{i\in S} f_i v_i,\qquad
 B(S)=\sum_{i\in L}(u_i-1)^+.
\]
In particular $v_i$ is the reserve for the current partition.
We have $0\le v_i\le k$. In fact the $q$ neighbors other than $i$
of each member of $N(i)\cap L$ form pairwise disjoint sets, by
$R(L,L)=0$. They fit in the $N-1=kq$ vertices other than $i$.

\begin{lemma}\label{rmbalance}
Suppose $q$ is even, $S$ covers $R$ and $f_i=0$ on $L$. Then
\begin{align}
 |L|+B(S)&\le U(L,V)+A(S,S),\notag\\
 U^{\rm n}(L,V)&\le B(S)+A(S,S),\label{rmoutsidebudget}\\
 W(S,S)+2\Xi(L,S)+4B(S)+4\Psi
 &\le 8M+4kF-4|L|+4A(S,S).\label{rmmaster}
\end{align}
Here $U^{\rm n}_{ij}=(1-A_{ij})U_{ij}$.
\end{lemma}
\begin{proof}
If $i\in L$ has no adjacent $U$-partner, Lemma~\ref{oddneighbor}
gives an adjacent $R$-partner $j\in S$. The pair $i,j$ has a common
neighbor $y\in S$ by \eqref{rmoutside}. Assign $i$ to the ordered
edge $(j,y)$ in $S$. For a fixed $(j,y)$ there is at most one
possible $i$, again by \eqref{rmoutside}. Thus at most $A(S,S)$
vertices of $L$ lack an adjacent $U$-partner.

At all other vertices the row of $U$ has sum at least one and at
most $(u_i-1)^+$ of its entries are at nonneighbors. Allowing one
more unit at each exceptional vertex proves \eqref{rmoutsidebudget}
and the preceding inequality. Since $f$ is supported on $S$,
\[
 \sum_{i\in L}c_i=\sum_{j\in S} f_j h_L(j)=kF-\Psi.
\]
The row identity \eqref{comm} now gives
$U(L,V)=\xi+kF-\Psi$. Substitute this in the first inequality and
use \eqref{rmoppositecount}.
\end{proof}

For a candidate the right side of \eqref{rmmaster} is at most
\begin{equation}\label{rmfirstbudget}
                         12q+4|S|+4A(S,S).
\end{equation}
Indeed \eqref{candidatecycles} gives
$8M+4kF-4N\le4q-16+8F\le12q$. A large negative deficit can make
$\Psi$ substantially negative. The next part of the proof explains
how cycles through its vertex compensate for this effect.

\subsection{The target after treating exceptional degrees}

We specify the estimates that must survive the first deletion.
All inequalities in the following definition concern the new graph.

\begin{definition}\label{rmreduced}
For a positive integer $d$, a graph $G$ with a set $S$ is
\emph{reduced at tolerance $d$} if $q\ge10^{210}$ is even, the
graph has $N$ vertices, and, with $L=V\setminus S$,
\begin{equation}\label{rmreduceddata}
\begin{aligned}
 1\le F&\le2q,& \mathcal C(G)&\le4q^2+4q,\\
 \mathcal C(G)&\le4(k-F)q+dq,& \mathcal T&\le d^2,\\
 \sum_i|f_i|&\le204q,& |f_i|&\le d\quad(i\in V),\\
 f_i&=0\quad(i\in L),& R(L,L)&=0.
\end{aligned}
\end{equation}
\end{definition}

\begin{proposition}[Treating vertices of exceptional degree]\label{rmreduction}
There is an integer $c_*\ge10^6$ with the following property.
For each integer $u\ge1$ there is an integer $m_u\ge10^{1500}$
such that if $q\ge m_u$, $H$ is a candidate and $q\le ud$, $d\le q$,
then there are a spanning subgraph $G\subseteq H$ and a set $S$
of size at most $c_*q$ for which \eqref{rmreduceddata} holds.
\end{proposition}

The independence of $c_*$ from $u$ is important. Later we will
choose the accuracy of the reduction using the width $c_*q$ of
the cover. We will also need the coefficient $4q$ in the second
cycle bound in \eqref{rmreduceddata}. Deleting one edge increases
$F$ by two, so we must account for about $8q$ ordered cycles per
edge deleted at this step.

\subsection{Switching opposite pairs at the centers}

Until Proposition~\ref{rmreduction} is proved we work in the
candidate $H$, except where a subgraph is specified explicitly.
Let $S_0$ cover $R$ and contain $\mathcal P=\{i:f_i\ne0\}$.
We will use temporary enlargements of $S_0$ for counting purposes.
Put
\[
 \gamma_i=f_i^-,\qquad P_+=\sum_i(f_i^+)^2,\qquad
 \mathcal J(u)=\{i:u\gamma_i\ge q\},\qquad
 H_u=\sum_{i\in\mathcal J(u)}\gamma_i.
\]
By \eqref{massl}, $|\mathcal J(u)|\le100u$ and $H_u\le100q$.
For any set $\mathcal J$ of negative-deficit vertices take
\[
 S=S_0\cup\bigcup_{x\in\mathcal J}N(x),\quad L=V\setminus S,
 \quad \mathcal E=W_{V\setminus\mathcal J}(S,S)+W_{\mathcal J}(S,S),
 \quad D_-=\sum_{i\in S\setminus\mathcal J}\gamma_i v_i.
\]
Here $v_i$ is computed with this enlarged $S$. In particular
$v_x=k$ for $x\in\mathcal J$.

Recall the integer conditions $\mathsf{Window}$ and $\mathsf{Jump}$
in \eqref{cvwindow} and \eqref{cvjump}. For a window $(q,w,s)$ we
will use
\begin{equation}\label{rmroom}
 10^6 w^j\le s,\qquad 10^6 w^j s\le q,\qquad
 10^6 w^j q\le s^2\qquad(0\le j<20).
\end{equation}
In a jump from $s$ to $s'$ with width parameter $w$ we also have
$10^6 w^j s q\le(s')^2$ and $10^6w^j s\le s'$.

\begin{lemma}\label{rmswitch}
Suppose $|S|\le wq$, $|\mathcal J|\le w$ and
$\mathsf{Window}(q,w,s)$. Then
\begin{align}
 W(S,S)&=\mathcal E+
       2\sum_{i\in\mathcal J,\,j\notin\mathcal J}R_{ij}(R_{ij}+1),
                                           \label{rmswitchidentity}\\
 \mathcal E+2\Xi(L,S)+4B(S)+4P_+
       &\le4D_-+sq/10.                    \label{rmswitchbudget}
\end{align}
Also $\Xi(S,S)\le2\mathcal E$. For any $X,Z\subseteq S$,
\begin{equation}\label{rmmixed}
 R(X,Z)\le\mathcal E+
                \sum_{i\in\mathcal J}h_X(i)h_Z(i).
\end{equation}
\end{lemma}
\begin{proof}
For an ordered pair in $S$ split its ordered choices of two
common neighbors according as both are outside $\mathcal J$, both
are inside or they lie on different sides. In the last case
interchange the two ordered opposite pairs. If $i\in\mathcal J$
and $j\notin\mathcal J$, all their common neighbors belong to $S$.
Thus the count for this order is $R_{ij}(R_{ij}+1)$, and the other
order gives the factor two in \eqref{rmswitchidentity}.

For distinct $v,w\in S$ put $a=m_{\mathcal J}(v,w)$ and
$b=m_{V\setminus\mathcal J}(v,w)$. If $a+b\ge2$, then
\[
  2a(a-1)+2b(b-1)-R_{vw}(R_{vw}-1)=(a-b)^2+a+b-2\ge0.
\]
For $a+b\le1$ the required inequality is immediate. Summation
proves the bound on $\Xi(S,S)$. Also $R_{vw}\le b(b-1)+a$.
Summing the last term by its common neighbor gives \eqref{rmmixed},
where allowing the diagonal in the last sum only increases it.

Write $j_0=|\mathcal J|$ and $H_{\mathcal J}=\sum_{i\in\mathcal J}
\gamma_i$. By \eqref{comm} and Lemma~\ref{massbound},
\[
 R(\mathcal J,V\setminus\mathcal J)
       \ge qH_{\mathcal J}-202j_0q-102j_0^2q.
\]
Here the last term bounds the entries with both ends in
$\mathcal J$ using the degree bound. For an integer $a\ge0$ we
have $a(a+1)\ge2a$. Hence the second term of
\eqref{rmswitchidentity} is at least
$4qH_{\mathcal J}-(808j_0+408j_0^2)q$.
On the other hand, $v_i\ge f_i$ at positive deficits and
\[
             \Psi\ge P_+-kH_{\mathcal J}-D_-.
\]
Inserting both estimates in \eqref{rmmaster} leaves a cost of
$4(k-q)H_{\mathcal J}\le400q$ from the center deficits.

By \eqref{spectrum} and Cauchy--Schwarz,
\[
 \sum_i b_i^2\le2w^2q^2,\qquad
 A(S,S)^2\le2w^3q^3,\qquad A(S,S)\le sq/100.
\]
For the last inequality use $w^{20}q\le s^2$. The errors from
\eqref{rmfirstbudget} and the preceding calculation are at most
\[
          (412+812w+408w^2)q+4A(S,S)\le sq/10
\]
by \eqref{rmroom}. This proves \eqref{rmswitchbudget}.
\end{proof}

\subsection{A finite increase in the mass of the centers}

We next make the total cost of large codegrees and of positive
squared deficits small at any fixed prescribed accuracy. This
step precedes the choice of the edges to retain.

\begin{lemma}\label{rmtiny}
Fix integers $r\ge10^6$ and $z\ge1$. For all sufficiently large
$q$, uniformly over candidates with $|S_0|\le rq$ as above,
\begin{equation}\label{rmtinyconclusion}
                         z(\mathcal T+P_+)\le q^2.
\end{equation}
\end{lemma}
\begin{proof}
For any cover $S$ containing $\mathcal P$ with $|S|\le wq$,
\eqref{cvresnorm} gives $\sum_i v_i^2\le10w^2q^2$.
Outside $\mathcal J(v)$ we have
$\sum\gamma_i^2\le(q/v)\sum\gamma_i\le100q^2/v$.
Consequently if $v\ge u$ and $v\ge1000w^2 y^2$, then
\begin{equation}\label{rmtail}
 \sum_{i\in S\setminus\mathcal J(u)}\gamma_i v_i
     \le q^2/y+k(H_v-H_u).
\end{equation}
Indeed Cauchy--Schwarz bounds the part outside $\mathcal J(v)$,
and $v_i\le k$ bounds the part newly included in the centers.

Start with $u_0=1$ and make $10000z+1$ successive choices
\[
 w_j=r+10^5u_j,\qquad
 u_{j+1}=\max\{u_j,1000w_j^2(100z)^2\}.
\]
All these integers are fixed before choosing $q$. For each $w_j$
choose a window $s_j$ with $100z s_j\le q$. To see that this is
possible simultaneously, use the construction in
Lemma~\ref{cvscales} with $w_j$ as the width and $z$ as the input
$w_0$. It gives $w_j^{20}z^2s_j\le q$ once $q$ exceeds a fixed
threshold. Take the maximum of the finitely many thresholds.

At step $j$ enlarge $S_0$ by the neighborhoods of $\mathcal J(u_j)$.
Its size is at most $(r+102\cdot100u_j)q\le w_jq$.
Since $\mathcal T=\Xi(S,S)+2\Xi(L,S)$, Lemma~\ref{rmswitch}
gives $\mathcal T+P_+\le8D_-+s_jq$. Apply \eqref{rmtail} with
$y=100z$ and $v=u_{j+1}$. If \eqref{rmtinyconclusion} failed,
we would have
\[
 q^2<\tfrac9{100}q^2+8zk(H_{u_{j+1}}-H_{u_j}).
\]
In particular $100z(H_{u_{j+1}}-H_{u_j})>q$, using $k\le2q$.
Summation over the prescribed steps contradicts $H_{u_j}\le100q$.
\end{proof}

\subsection{The neighborhood of one center}

Fix a center $x$ with $\gamma_x=h>0$ and put $X=N(x)$,
$m_x=|X|=q+1+h$. On $X$ form the simple graph $\Gamma_x$ in which
two vertices are adjacent precisely when their $R$-entry is
positive. Write
\[
 s_v=|N_{\Gamma_x}(v)|,\qquad s'_v=R(v,X),\qquad
 T_v=X\setminus N_{\Gamma_x}(v)\quad(v\in X).
\]
We seek a large set $T_v$ with little repeated weight inside it.
Keeping the edges from $x$ to this set will leave few cycles through
$x$. We first arrange uniform quantitative hypotheses for the
calculation on $X$.

\begin{lemma}\label{rmlocaldata}
Fix integers $r\ge10^6$ and $u,t_0\ge1$. For all sufficiently
large $q$, suppose $H$ is a candidate with $|S_0|\le rq$ and
$10^{20}d\le q\le t_0d$. There are an integer $\alpha\ge1$ and a
set of centers $\mathcal J\supseteq\mathcal J(u)$ for which the
enlargement $S$ of $S_0$ by their neighborhoods satisfies
\begin{equation}\label{rmlocalbounds}
\begin{aligned}
 &\mathcal T+P_+\le\alpha^2,\qquad
       m_{ij}\le3\alpha\quad(i\ne j),\\
 &|\mathcal J|\le w,\quad |S|\le wq,\quad
       10^6 w\alpha\le d,\quad w\ge10^6,\\
 &\mathcal E+4B(S)\le dq/100,\qquad A(S,S)\le\alpha q/100.
\end{aligned}
\end{equation}
In particular these choices work for every $x\in\mathcal J(u)$
at once.
\end{lemma}
\begin{proof}
Put
\[
 v=\max\{u,1000r^2(10^8t_0)^2\},\quad
 w=r+10^5v+t_0,\quad \mathcal J=\mathcal J(v).
\]
Take a window $(q,w,\alpha)$ with $q\le z\alpha$ for a fixed
integer $z$, using $z=2w^{20}$ and
$\alpha=\lfloor q/z\rfloor+1$ as in Lemma~\ref{cvscales}.
Use Lemma~\ref{rmtiny} with accuracy $z^2$. Then
$\mathcal T+P_+\le q^2/z^2\le\alpha^2$. Since
$R_{ij}(R_{ij}-1)\le\alpha^2$, integrality gives
$m_{ij}\le\alpha+2\le3\alpha$ for distinct indices.
The size bounds follow from \eqref{massl}. Also
$10^6w\alpha\le d$ follows from $10^6w^2\alpha\le q\le t_0d$
and $t_0\le w$.

On the original cover $S_0$ the tail outside $\mathcal J$ is at
most $q^2/(10^8t_0)\le dq/10^8$ by the Cauchy--Schwarz estimate
in \eqref{rmtail}. At a vertex outside $\mathcal J$ the increase
of the reserve on enlarging $S_0$ is at most
$\sum_{j\in\mathcal J}m_{ij}\le3w\alpha$. The deficit is zero
off $S_0$. Thus the new $D_-$ is at most
\[
           dq/10^8+300w\alpha q\le0.000301dq.
\]
Lemma~\ref{rmswitch} with $s=\alpha$ proves the last line of
\eqref{rmlocalbounds}, using also its estimate on $A(S,S)$.
\end{proof}

In the next two lemmas use \eqref{rmlocalbounds} and
$10^{20}d\le q$. Fix $x\in\mathcal J(u)$ and keep $X,h,m_x$
as above. We have
\begin{equation}\label{rmcenterdegree}
       h\le0.51q,\qquad m_x\le2q,\qquad u_x\le dq.
\end{equation}
Indeed, the number of cycles through $x$ is at least
$\epsilon_x\ge qh-202q$, while $M\le(q^2+q)/2$. For the last
bound use \eqref{rmoutsidebudget} to get
$u_x\le |S|+d_x+B(S)+A(S,S)$.

For $v\in X$ there is an exact change of direction,
\begin{equation}\label{rmneighborweight}
            s'_v=\sum_{y\in N(v)\setminus\{x\}}R_{xy}.
\end{equation}
Both sides count the choices of $w\in X\setminus\{v\}$ and
$y\ne x$ with $v,w\in N(y)$. On the right, $v$ is already a
common neighbor of $x,y$. Equation~\eqref{opposite} gives
\[
 \sum_{v\in X}s'_v=2\epsilon_x+\Xi(x,V),\qquad
 \sum_{v\in X}(s'_v-s_v)\le\mathcal T.
\]
For $\sigma_x=\sum_{v\in X}s_v$ we obtain
\begin{equation}\label{rmlinks}
 \sigma_x\le2qh+410dq,\qquad
           \sum_{v\in X}(s_v-q)^+\le104dq.
\end{equation}
For the first use $\epsilon_x=qh+u_x-c_x$ and
$|c_x|\le202q$. For the second, allow one unit for each neighbor
in \eqref{rmneighborweight}. The excess over that allowance,
summed over $v$, is at most
\[
 \sum_{y\ne x}m_{xy}(R_{xy}-1)^+\le2\mathcal T.
\]
The pointwise inequality follows from $m_{xy}=R_{xy}+1$ at a
positive entry. The first units cost at most $d_v-1\le q+\gamma_v$
at $v$. Use $\sum\gamma_v\le100q$ and $\alpha^2\le dq$.

\subsection{A fourth walk count at the center}

The useful property of an edge of $\Gamma_x$ is that few vertices
of $X$ can escape both its ends, on average. This one estimate
will control both the sizes of the sets $T_v$ and the repeated
weight they contain.

\begin{lemma}\label{rmlocalfourth}
With the preceding notation,
\begin{equation}\label{rmfourthgoal}
 \sum_{(v,w):\,vw\in E(\Gamma_x)}
       |X\setminus(N_{\Gamma_x}(v)\cup N_{\Gamma_x}(w))|
                    \le10000dq^2,
\end{equation}
where both orders of an edge occur. Consequently
\begin{equation}\label{rmsecondlocal}
 \sum_{v\in X}s_v^2\ge m_x\sigma_x/2-5000dq^2,
 \qquad \sum_{v\in X}R(T_v,T_v)\le51000dq^2.
\end{equation}
\end{lemma}
\begin{proof}
We use \eqref{sqtrans} on $X\times X$. For each error below we
bound the sum of its absolute values, or of an indicated
nonnegative upper bound, over this block. These bounds also apply
to the ordered edges of $\Gamma_x$.

\paragraph{The terms containing the center.}
Since $f_x=-h$,
\[
 \sum_{v\in X}|c_v+h|
    \le\sum_{y\ne x}m_{xy}|f_y|\le606\alpha q.
\]
Thus replacing $c_v+c_w$ by $-2h$ costs at most
$2424\alpha q^2$. The absolute sum of $f_vf_w$ is at most
$(202q)^2\le dq^2$.

In $(AYA)_{vw}$ the term using $x$ twice is $-h$. Those using
$x$ just once give $-s'_v-s'_w$ by \eqref{rmneighborweight}.
Indeed, every $y\in N(v)\setminus\{x\}$ has the common neighbor
$v$ with $x$, so $U_{xy}=0$. Write
\[
              (AYA)_{vw}=-h-s'_v-s'_w+Z_{vw}.
\]
Put $g_x=0$ and $g_y=m_{xy}$ for $y\ne x$. Interchanging the
sums gives $\sum_{v,w\in X}|Z_{vw}|\le g^{\mathsf T}|Y|g$,
where absolute values of matrices are entrywise. Set
$g'_y=\min(g_y,2)$. The bound
$(m_{xy}-2)_+^2\le\Xi_{xy}$ off the diagonal gives
$\|g-g'\|_2\le\alpha$. Also $\|g\|_2\le4q$ by
$m_{xy}\le1+R_{xy}$ and $\sum R_{ij}^2\le8M\le5q^2$.
By \eqref{massl}, \eqref{repeatbudget} and \eqref{simplebudget},
$\sum|Y_{ij}|\le7q^2$. Using $\|Y\|_F\le3q$ gives
\begin{align*}
 g^{\mathsf T}|Y|g
 &\le (g')^{\mathsf T}|Y|g'
       +\alpha\|Y\|_F(\|g\|_2+\|g'\|_2)\\
 &\le28q^2+24\alpha q^2\le52dq^2.
\end{align*}
Finally replacing $s'_v+s'_w$ by $s_v+s_w$ costs at most
$2m_x\mathcal T\le4dq^2$.

\paragraph{The products of opposite signs.}
For $y\in V$ write $r'_y=R(y,X)$ and $u'_y=U(y,X)$. We claim
\begin{equation}\label{rmmixedlocal}
                      \sum_y r'_y u'_y\le11dq^2.
\end{equation}
For $y\in X$ we have $u'_y=0$ since all members of $X$ have $x$
as a neighbor. On $L$, first allow one unit of $u'_y$ at cost
$\sum_{y\in L}r'_y\le3q^2$. In the remaining product the support
of the $R$-row on $X$ has size at most $m_x$. The weight above
one has sum at most $\Xi(y,V)$, and $u'_y\le m_x$. Thus the cost
on $L$ is at most
\[
                 3q^2+m_x(B(S)+\mathcal T)\le7dq^2.
\]
For $y\in S\setminus X$ apply \eqref{rmmixed}. The contribution
of $j=x$ in its last sum vanishes. Each other $j\in\mathcal J$
has $h_X(j)\le3\alpha$, and $d_j\le102q$. Consequently
\[
 R(S\setminus X,X)\le\mathcal E+306w\alpha q\le2dq.
\]
Multiplying by $m_x$ proves \eqref{rmmixedlocal}.

For $v\ne w$ in $X$ the nonnegative products of two repeated
entries in $Y^2$ include every common neighbor of $v,w$ in
$\Gamma_x$. Negative products between $U$ and $R$ cost at most
twice \eqref{rmmixedlocal} in total. The diagonal terms cost at most
\[
 \sum_{v,w\in X}(|f_v|+|f_w|)R_{vw}
                  \le 2m_x\cdot3\alpha\cdot202q
                  \le2424\alpha q^2.
\]
It follows that $(Y^2)_{vw}$ is at least
$|N_{\Gamma_x}(v)\cap N_{\Gamma_x}(w)|$ up to nonnegative errors
of total at most $(22+2424)dq^2$.

\paragraph{Combining the counts.}
On an edge $vw$ of $\Gamma_x$ we have $Y_{vw}=-R_{vw}\le-1$.
Substitute the preceding estimates in
$Y^2+AYA=qY+ff^{\mathsf T}+c\one^{\mathsf T}+\one c^{\mathsf T}$.
They give
\[
 |N_{\Gamma_x}(v)\cap N_{\Gamma_x}(w)|
                \le s_v+s_w-q-h+\text{error}_{vw},
\]
with nonnegative errors of total at most
$(2424+1+52+4+22+2424)dq^2$. Since $m_x=q+1+h$, the summand in
\eqref{rmfourthgoal} is at most $1+\text{error}_{vw}$.
There are at most $4q^2$ ordered edges. This proves
\eqref{rmfourthgoal}.

The same summand is at least $m_x-s_v-s_w$. Summing gives the
first inequality of \eqref{rmsecondlocal}. For the second, count
triples consisting of an ordered edge and a vertex outside both
neighborhoods. Reversing the order of summation shows that the
sum in \eqref{rmfourthgoal} equals $\sum_v 2e(\Gamma_x[T_v])$.
Restoring the full $R$-weight on each $T_v$ adds at most
$m_x\mathcal T\le2dq^2$. This gives the asserted bound with room
to spare.
\end{proof}

\subsection{One choice controlling both the size and the weight}

\begin{lemma}\label{rmkeep}
Suppose the hypotheses of Lemma~\ref{rmlocaldata} hold and
$\mathsf{Jump}(q,r',d,e)$ holds for some $r'$. For every
$x\in\mathcal J(u)$ there is a set $T_x^*\subseteq N(x)$ with
\begin{equation}\label{rmkeepdata}
 k-300000e\le |T_x^*|\le k,\qquad
                     R(T_x^*,T_x^*)\le300001eq.
\end{equation}
\end{lemma}
\begin{proof}
Fix $x$ and abbreviate $B_v=R(T_v,T_v)$,
$w_v=(q-s_v)^+$ for $v\in X$. The weights favor vertices with
many nonneighbors in $\Gamma_x$. By \eqref{rmcenterdegree} and
\eqref{rmlinks},
\[
 \sum_v w_v\ge qm_x-\sigma_x
       \ge q(q+1-h)-410dq\ge q^2/3.
\]
For $s_v\le q$ expand $(q-s_v)(s_v-h)$. For $s_v>q$ use
$s_v-h\le2q$. Both cases give
\[
 w_v(s_v-h)\le(q+h)s_v-s_v^2-qh+2q(s_v-q)^+.
\]
By \eqref{rmlinks} and \eqref{rmsecondlocal},
\begin{align*}
 \sum_v w_v(s_v-h)
 &\le(q+h-m_x/2)\sigma_x-qhm_x+5208dq^2\\
 &\le30000dq^2.
\end{align*}
For the last step the coefficient of $\sigma_x$ lies between zero
and $q$. Its product with $2qh$, less $qhm_x$, is $-2qh$.
The remaining contribution to that product is at most $410dq^2$.

Since $0\le w_v\le q$ and $e\le q$,
\[
 \sum_v w_v\bigl(e(s_v-h)+B_v\bigr)
 \le30000edq^2+51000dq^3
 \le300000dq\sum_v w_v.
\]
The positive total weight therefore gives a single $v$ with
$e(s_v-h)+B_v\le300000dq$. As $dq\le e^2$ and $B_v\ge0$, this
implies $s_v\le h+300000e$. Also
$B_v\le300000dq+eh\le300001eq$. Thus $|T_v|=m_x-s_v\ge
k-300000e$. Choose any subset of $T_v$ of size $\min(k,|T_v|)$.
Its repeated weight can only decrease, proving \eqref{rmkeepdata}.
\end{proof}

\subsection{Deleting at all the centers together}

The center sets in the next calculation are the ones at the
original cutoff $u$. The larger set used in Lemma~\ref{rmlocaldata}
served to establish the estimates for each individual choice.

\begin{lemma}\label{rmretain}
Put $\mathcal J=\mathcal J(u)$, $j_0=|\mathcal J|$, and suppose
sets $T_x^*$ satisfying \eqref{rmkeepdata} have been chosen for all
$x\in\mathcal J$. At other vertices set $T_i^*=N_H(i)$. Form $G$
by retaining an edge $ij$ of $H$ precisely when $j\in T_i^*$ and
$i\in T_j^*$. Then
\begin{equation}\label{rmbill}
 \lambda(H,G)\le2H_u+600000ej_0,\qquad
 |T_i^*|-j_0\le d_G(i)\le |T_i^*|.
\end{equation}
If $\mathsf{Window}(q,r',e)$, $j_0\le r'$ and $10^7r'e\le D$,
then
\begin{equation}\label{rmrebalance}
                       \mathcal C(G)\le4(k-F_G)q+Dq.
\end{equation}
\end{lemma}
\begin{proof}
At a center $x$ the number of edges omitted from its own choice is
at most $\gamma_x+300000e$. An edge omitted at both ends still
costs only one deletion. Summing the requests and then doubling
proves the first bound of \eqref{rmbill}. Any further loss from a
chosen row comes from a center at its other end, proving the second.

To count the savings in cycles we use only cycles with exactly one
center. This prevents a cycle through several centers from paying
for several deletions. Write $D_0=V\setminus\mathcal J$ and
\[
            Z_H=W_{D_0,H}(\mathcal J,D_0),\qquad
            Z_G=W_{D_0,G}(\mathcal J,D_0).
\]
In this notation the first subscript on $W$ restricts the common
neighbors, and the second specifies the graph. A cycle with a
unique center has a specified opposite vertex in $D_0$ and two
orders of its other vertices in $D_0$. Thus $Z_H$ counts each such
cycle twice. Since the full count uses eight orders,
\begin{equation}\label{rmuniqueprice}
                 \mathcal C(G)\le\mathcal C(H)-4Z_H+4Z_G.
\end{equation}
All cycles of the other kinds can only be lost.

For $i\in\mathcal J$, $j\in D_0$ the inequality
$z(z-1)\ge2(z-1)$ for nonnegative integers gives
\[
 2R_{H,ij}\le W_{D_0,H}(i,j)+2m_{\mathcal J,H}(i,j).
\]
The sum of the restricted codegrees on the right is
$\sum_{x\in\mathcal J}h_{\mathcal J}(x)h_{D_0}(x)\le102j_0^2q$.
As in Lemma~\ref{rmswitch},
$R_H(\mathcal J,D_0)\ge qH_u-202j_0q-102j_0^2q$. Hence
\[
             Z_H\ge2qH_u-404j_0q-408j_0^2q.
\]
For $Z_G$ use \eqref{opposite} in $G$ and the monotonicity of
codegrees under deletion. At each center the sum of its ordered
cycle count is bounded by
\[
 R_G(N_G(x),N_G(x))\le R_H(T_x^*,T_x^*)\le300001eq.
\]
Thus $Z_G\le300001ej_0q$.

Finally $F_G=F_H+\lambda(H,G)$ and
$\mathcal C(H)\le4(k-F_H)q+8q$ by the candidate budget.
Substituting in \eqref{rmuniqueprice}, the term $-8qH_u$ cancels
the corresponding part of $4q\lambda(H,G)$ from \eqref{rmbill}.
The resulting estimate is
\[
 \mathcal C(G)-4(k-F_G)q
       \le(8+1616j_0+1632j_0^2+3600004ej_0)q.
\]
Since $j_0\le r'$, $r'\ge10^6$ and $10^6r'\le e$, the coefficient
is at most $10^7r'e\le D$. This proves \eqref{rmrebalance}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{rmreduction}]
Take $b,q_0$ from Proposition~\ref{cvuniform}. The union of its
cover with $\mathcal P$ gives $|S_0|\le(b+202)q$ by \eqref{massl}.
Choose
\[
                              c_*=b+406
\]
now, before fixing the accuracy $u$.

Given $u\ge1$ put $r'=10^{20}+100u$. Use Lemma~\ref{cvscales}
with $r'$ to obtain a fixed $t_0$ and, for all sufficiently large
$q$, three tolerances whose first two we denote by $l,e$.
Thus $\mathsf{Jump}(q,r',l,e)$ and $q\le t_0l$. In particular
$10^{20}l\le q$. Apply Lemma~\ref{rmlocaldata} with width $b+202$,
cutoff $u$ and this $t_0$, using $l$ in place of its $d$. Take
$m_u$ to be the maximum of $q_0$ and the two thresholds just used.
The choice of $m_u$ is independent of the requested $d$ and of $H$.

We have $j_0\le100u\le r'$. Also $q\le ud$ and
$(r')^{20}e\le q$ imply $10^7r'e\le d$. Consequently
$300000e+j_0\le d$. Apply Lemmas~\ref{rmkeep} and~\ref{rmretain}
with $D=d$. They give a spanning $G$ with the cycle bound
\eqref{rmrebalance}. At a center \eqref{rmbill} gives
$0\le f_{G,i}\le300000e+j_0$. Off the centers the original negative
part is less than $q/u\le d$. The original positive part is at
most $\alpha\le l\le e$ by \eqref{rmlocalbounds}, and the loss
of degree is at most $j_0$. This proves $|f_{G,i}|\le d$ throughout.
The repeated cost decreases under deletion, so
$\mathcal T_G\le\alpha^2\le d^2$.

Since $\mathcal C(G)\ge0$, \eqref{rmrebalance} implies
$F_G\le k+d/4\le2q$. We have $F_G\ge F_H\ge1$, and
\[
 \sum_i|f_{G,i}|\le\sum_i|f_{H,i}|+\lambda(H,G)
                  \le202q+F_G-F_H\le204q.
\]
The other cycle bound follows from $\mathcal C(G)\le\mathcal C(H)$.
Enlarge $S_0$ by all vertices with $f_{G,i}\ne0$ to get the final
$S$. This costs at most $204q$ vertices. Every repeated pair of $G$
was repeated in $H$, so $S$ is a cover in $G$. Its size is at most
$(b+202+204)q=c_*q$. This verifies all of \eqref{rmreduceddata}.
\end{proof}

\subsection{The cycle budget in the reduced graph}

We now change to $G$ and recompute all graph quantities. In
particular, we use $F=Nk-2e(G)$ even if $e(G)<E$. We do not
assume that $G$ is a candidate. The identities of the first
subsection hold in $G$ with the new cover $S$.

\begin{lemma}\label{rmsettle}
Suppose $G,S$ are reduced at tolerance $d$, $|S|\le rq$ and
$\mathsf{Jump}(q,r,d,e)$ holds. Then $G,S$ are reduced at tolerance
$e$ and
\begin{equation}\label{rmsettled}
                         W(S,S)+4B(S)\le eq.
\end{equation}
\end{lemma}
\begin{proof}
All the reduced bounds persist with the larger tolerance.
By \eqref{gramidentity} and \eqref{rmreduceddata},
\[
 \|Y\|_F^2\le(2q+1)2q+4q^2+4q\le9q^2.
\]
Thus \eqref{spectrum} holds by the same proof as before. Using
the original tolerance we have
\begin{align*}
 \sum_i f_i^2&\le204dq,& \sum_i b_i^2&\le2r^2q^2,\\
 \sum_i v_i^2&\le10r^2q^2,& A(S,S)&\le dq/100.
\end{align*}
The last two follow from $v_i=f_i+b_i$ and Cauchy--Schwarz on
$S$, using the window for $d$. Consequently
\[
                  \Psi^2\le2040r^2dq^3\le e^2q^2/10^4.
\]
In \eqref{rmmaster} the cycle bound now gives
\[
 8M+4kF-4|L|\le dq+4F+4|S|-4\le dq+8q+4rq.
\]
Thus $W(S,S)+4B(S)\le dq+8q+4rq+4dq/100+4eq/100\le eq$,
by the jump and \eqref{rmroom}.
\end{proof}

For the next part fix integers $s,\ell,p$ such that
\begin{equation}\label{rmthree}
 \mathsf{Jump}(q,r,s,\ell),\qquad \mathsf{Jump}(q,r,\ell,p).
\end{equation}
Assume $G,S$ are reduced at tolerance $s$, $|S|\le rq$ and
$W(S,S)\le sq$, $B(S)\le sq$. We call these conditions the
\emph{settled hypotheses}. They follow from
Lemma~\ref{rmsettle} with $s=e$ in the application. The letter
$\ell$ here denotes a tolerance in the deletion calculation.
The host loss in Section~\ref{sec:recovery} plays no role in it.

\subsection{Where the second moment must go}

The goal is a lower bound for the squared loads of edges inside
$S$. We first obtain it for a matrix which also has entries at
nonedges. In the order $L,S$ put
\[
 A=\begin{pmatrix}C&P\\ P^{\mathsf T}&A_{SS}\end{pmatrix},
 \qquad T=R_{LS},\quad U_0=U_{LL},\quad U_1=U_{LS},\quad
 \tau_j=\sum_{i\in L}T_{ij}\quad(j\in S).
\]
In particular $\sum_j\tau_j=\xi$. The matrix $P^{\mathsf T}T$
adds the repeated weights at the outside neighbors of each vertex
of $S$. To force a large second moment there, we must limit the
part of the same calculation that stays on $L$.

Since $f=0$ and $R_{LL}=0$ on the outside block, the $L,L$ block
of $A^2$ gives
\begin{equation}\label{rmgram}
\begin{aligned}
 C^2+PP^{\mathsf T}&=qI+J-U_0,\\
 \|P^{\mathsf T}T\|_F^2
   &=q\|T\|_F^2+\sum_j\tau_j^2
                       -\langle T,U_0T\rangle-\|CT\|_F^2.
\end{aligned}
\end{equation}
Here $\langle D,D'\rangle=\sum_{ij}D_{ij}D'_{ij}$ on equally
sized matrices. Our aim is
\[
 \|CT\|_F^2\le\sum_j\tau_j^2+pq^2,\qquad
                  \langle T,U_0T\rangle\le5\ell q^2.
\]
The coefficient one in the first inequality is essential because
the sum of squared column weights could be much larger than $q^3$.

The $L,S$ block of the commutator \eqref{comm} gives the exact
identity
\begin{equation}\label{rmtransfer}
\begin{aligned}
 CT={}&CU_1+PU_{SS}-\one_L f_S^{\mathsf T}\\
      &+P\diag f_S-PR_{SS}+TA_{SS}-U_0P-U_1A_{SS}.
\end{aligned}
\end{equation}
Here $f_S$ is the column of deficits indexed by $S$.
We will estimate its first line using the column sums, and the
five products in its second line using their squared norms.

The integer matrix used for the comparison is
\begin{equation}\label{rmcentered}
                    Z=kCT-\one_L\tau^{\mathsf T}.
\end{equation}
To understand this choice, extend it to all rows by putting
$D=A_{VL}T$ and $Z_*=kD-\one_V\tau^{\mathsf T}$. Each column of
$D$ sums to $k\tau_j$, since every index in $L$ has degree $k$.
Equation~\eqref{rmgram} bounds the squared norm of that column by
$q\sum_{i\in L}T_{ij}^2+\tau_j^2$. Therefore
\begin{align}
 \sum_{i\in V}(Z_*)_{ij}^2
 &\le k^2q\sum_{i\in L}T_{ij}^2+(k^2-2k^2+N)\tau_j^2\notag\\
 &=k^2q\sum_{i\in L}T_{ij}^2-q\tau_j^2.\label{rmcenterenergy}
\end{align}
The large column term has the favorable sign before we restrict
back to $L$. This avoids dividing by the size of the outside set.

\subsection{Rows, columns and the five smaller products}

\begin{lemma}\label{rmrowbounds}
Under the assumptions of \eqref{rmthree} and the paragraph following
it we have
\begin{align}
 \|R\|_F^2&\le4q^2,& \|U\|_F^2&\le9q^2,&
               \|R_{SS}\|_F^2&\le sq,\label{rmareas}\\
 \sum_i b_i^2&\le2r^2q^2,& \sum_i v_i^2&\le10r^2q^2,&
               \sum_i c_i^2&\le820sq^2,\label{rmvectorbounds}\\
 u_i&\le5sq,& \epsilon_i&\le210sq,&
               \sum_j\tau_j^2&\le840sq^3,\label{rmcolbounds}\\
 \sum_{i\in L}\epsilon_i^2&\le6rsq^2,&
               \sum_{i\in L}u_i^2&\le14rsq^2.\label{rmrowsecond}
\end{align}
Moreover $d_i\le2q$ for all $i$ and $\|Z\|_F^2\le16q^5$.
\end{lemma}
\begin{proof}
The reduced bounds and the window give $d_i\le k+s\le2q$,
$\sum f_i^2\le204sq$ and $\|Y\|_F^2\le9q^2$ as in
Lemma~\ref{rmsettle}. We have
$\|R\|_F^2=(8M+\mathcal T)/2\le4q^2$ and
$\|R_{SS}\|_F^2\le W(S,S)$. This proves \eqref{rmareas} since
$U$ is binary and occurs on the positive off-diagonal support of
$Y$. The first two vector bounds follow as in Lemma~\ref{rmsettle}.
For the third apply \eqref{spectrum} to $f$ to get
$\sum c_i^2\le F^2+4q\sum f_i^2\le820sq^2$.
Equation~\eqref{rmcenterenergy} now gives the asserted bound on
$Z$ using $k\le2q$.

In a row of $U$ allow all $|S|$ columns in $S$, all adjacent
columns in $L$ and the total number of nonadjacent $U$-partners
from $L$. By symmetry and \eqref{rmoutsidebudget} this gives
\[
 u_i\le |S|+2q+B(S)+A(S,S)\le5sq.
\]
Here $A(S,S)\le sq/100$ as before. Since $|c_i|\le204q$ and
$|f_i|\le s$, the row identity yields $\epsilon_i\le210sq$.
Thus $\sum\tau_j^2\le210sq\sum\tau_j\le840sq^3$.

For $i\in L$ set $a_i=\sum_{j\in S}(R_{ij}-1)^+$ and
$z_i=(u_i-1)^+$. We have
\[
 0\le a_i\le\epsilon_i,\qquad
 \epsilon_i-a_i\le|S|,\qquad \epsilon_i\le1+z_i-c_i.
\]
Multiplying the last inequality by $\epsilon_i-a_i$ and adding
$a_i\epsilon_i$ gives
\[
 \epsilon_i^2\le\epsilon_i+|S|z_i+|c_i|\epsilon_i+a_i\epsilon_i
 \le\epsilon_i+|S|z_i+\tfrac12\epsilon_i^2+c_i^2+a_i^2.
\]
By Cauchy--Schwarz in each row,
$\sum_{i\in L}a_i^2\le |S|\mathcal T\le rsq^2$.
Also $\sum_{i\in L}z_i\le sq$ and
$\sum_{i\in L}\epsilon_i\le4q^2$. Summing and using
$r\ge10^6$ proves the first bound in \eqref{rmrowsecond}.
On $L$ we have $u_i=\epsilon_i+c_i$, whence the second bound.
\end{proof}

For clarity we give the product estimate we will use repeatedly.
Let $D$ be a nonnegative matrix with row set $X$ and column set
$J_0$. If $\|R_{XX}\|_F\le h$, then for any row set $Z_0$,
\begin{equation}\label{rmblockbound}
\begin{aligned}
 \|A_{Z_0X}D\|_F^2\le{}&
       \sum_{j\in J_0}\Big(\sum_{i\in X}D_{ij}\Big)^2\\
 &+\sum_{i\in X}h_{Z_0}(i)\sum_{j\in J_0}D_{ij}^2
       +h\|D\|_F^2.
\end{aligned}
\end{equation}
Indeed, on expanding one column, the coefficient for distinct
indices $i,i'$ is their number of common neighbors in $Z_0$, at
most $1+R_{ii'}$. The diagonal coefficient is $h_{Z_0}(i)$.
For the term involving $R_{XX}$ take the Frobenius inner product
with the outer product of the column with itself. Cauchy--Schwarz
bounds it by $h$ times the squared norm of the column. Summation
gives \eqref{rmblockbound}.

\begin{lemma}\label{rmsmallproducts}
Each of the five matrices
\[
           P\diag f_S,\quad PR_{SS},\quad TA_{SS},\quad
                         U_0P,\quad U_1A_{SS}
\]
has squared Frobenius norm at most $12\ell q^2$. For each such
matrix $D$,
\begin{equation}\label{rmsmallpair}
                     100|\langle Z,D\rangle|\le pq^3.
\end{equation}
\end{lemma}
\begin{proof}
We first estimate the diagonal cost in \eqref{rmblockbound} when
$Z_0=S$ and $D$ is a block of $R$ or $U$. From \eqref{rmcolbounds}
and \eqref{rmareas},
\[
 \sum_i\epsilon_i^2\le840sq^3,\qquad \sum_i u_i^2\le45sq^3.
\]
Since $R_{ij}^2=R_{ij}+\Xi_{ij}$ and $b_i\le2q$,
\begin{align*}
 \sum_i b_i\sum_jR_{ij}^2
 &\le\sqrt{1680}\,r\sqrt{sq}\,q^2+2qs^2\le\ell q^2,\\
 \sum_i b_i\sum_jU_{ij}^2
 &\le\sqrt{90}\,r\sqrt{sq}\,q^2\le\ell q^2.
\end{align*}
Here $\ell^2\ge r^{20}sq$, $\ell\ge10^6s$ and $s\le q$.
The same bounds apply to restrictions of the sums.

Apply \eqref{rmblockbound} to the transposes of the last three
matrices in the statement. Their rows are indexed by $S$ and
their columns by $L$. The sums of squared column weights are at
most $14rsq^2$ by symmetry and \eqref{rmrowsecond}. For $U_0P$
the intermediate set is $L$ and $h=0$. For the other two it is
$S$ and we can take $h=\ell$ since $\|R_{SS}\|_F^2\le sq\le\ell^2$.
The last term in \eqref{rmblockbound} is at most $9\ell q^2$.
Together these contributions are at most $12\ell q^2$.

For $PR_{SS}$ use the same estimate with intermediate set $S$ and
row set $L$. Its three terms are at most
$|S|\cdot sq$, $2q\cdot sq$ and $\ell sq$, respectively, by
\eqref{rmareas} and Cauchy--Schwarz on each column. Their sum is
at most $12\ell q^2$. Finally
$\|P\diag f_S\|_F^2\le2q\sum f_i^2\le408sq^2$.

The squared inner product in \eqref{rmsmallpair} is at most
$16q^5\cdot12\ell q^2$. The second jump gives
$p^2\ge r^{20}\ell q\ge 192\cdot10^4\ell q$, proving the claim.
\end{proof}

\subsection{Cancellation of the column terms}

We next treat the first line of \eqref{rmtransfer}. For the two
nonnegative products the main upper bounds will cancel exactly
against the subtraction in \eqref{rmcentered}.

\begin{lemma}\label{rmmean}
We have
\begin{equation}\label{rmprojected}
           \langle Z,CT\rangle\le pq^3,\qquad
           \|CT\|_F^2\le\sum_j\tau_j^2+pq^2.
\end{equation}
\end{lemma}
\begin{proof}
Let $D$ be a nonnegative matrix on $X\times S$, with $X=L$ or
$S$. Suppose $T_{ij}D_{ij}=0$ whenever $i\in L\cap X$. For each
$j\in S$ expand the product of the two columns of $CT$ and
$A_{LX}D$. Equal intermediate indices contribute zero, and distinct
ones have at most one common neighbor in $L$. Thus
\[
 \sum_{i\in L}(CT)_{ij}(A_{LX}D)_{ij}
                    \le\tau_j\sum_{a\in X}D_{aj}.
\]
But the sum of the second column is exactly
$\sum_{a\in X}(k-v_a)D_{aj}$. Consequently
\begin{equation}\label{rmmeancancel}
 \langle Z,A_{LX}D\rangle
          \le\sum_{j\in S}\tau_j\sum_{a\in X}v_aD_{aj}.
\end{equation}
The terms $k\tau_j\sum_aD_{aj}$ have canceled.

For $X=S$ and $D=U_{SS}$ the support condition is automatic.
Cauchy--Schwarz and \eqref{rmvectorbounds} give
\[
          \Big(\sum_{i\in S}v_i\Big)^2\le10r^3q^3
                                         \le s^2q^2/10^4.
\]
Since $U$ is binary and $\sum_j\tau_j\le4q^2$, we get
$\langle Z,PU_{SS}\rangle\le sq^3$.

For $X=L$ and $D=U_1$ the support condition follows from
$R_{ij}U_{ij}=0$. Here $v_i=b_i$. For the adjacent part use
\begin{equation}\label{rmcolumnadj}
                \sum_{i\in L}b_iP_{ij}\le k+|S|.
\end{equation}
Indeed, write $b_i=\sum_{a\in S}P_{ia}$. The column $j$ contributes
at most $k$ for $a=j$ and at most one for each $a\ne j$ by
\eqref{rmoutside}. Thus the adjacent part of \eqref{rmmeancancel}
is at most $4q^2(k+|S|)$. For the other part put
$D'=U^{\rm n}_{LS}$. We have
$\|D'\|_F^2\le B(S)+A(S,S)\le2sq$.
Cauchy--Schwarz gives
\[
 \sum_j\tau_j\sum_{i\in L}b_iD'_{ij}
 \le\Big(\sum_j\tau_j^2\Big)^{1/2}
       \Big(\sum_i b_i^2\Big)^{1/2}\|D'\|_F
 \le60rsq^3.
\]
The two parts together are at most $\ell q^3$ by the first jump.

It remains to account for the constant columns. The sum of column
$j$ of $CT$ is $k\tau_j-\sum_{i\in L} b_iT_{ij}$, so
\[
 \sum_{i\in L}Z_{ij}=(q+|S|)\tau_j-k\sum_{i\in L}b_iT_{ij}.
\]
We used $k^2-|L|=q+|S|$. It follows that
\begin{align*}
 |\langle Z,\one_L f_S^{\mathsf T}\rangle|
 &\le (q+|S|)s\sum_j\tau_j
              +k\|T\|_F\Big(\sum_i b_i^2\sum_j f_j^2\Big)^{1/2}\\
 &\le 8rsq^3+81r\sqrt{sq}\,q^3\le\ell q^3.
\end{align*}
The last inequality uses $\ell^2\ge r^{20}sq$.

Take the inner product of \eqref{rmtransfer} with $Z$. The first
line costs at most $(s+2\ell)q^3$ in the upper bound and the five
other terms together at most $5pq^3/100$ by \eqref{rmsmallpair}.
Their sum is at most $pq^3$. Now
\[
 k\|CT\|_F^2=\langle Z,CT\rangle+
             \sum_j\tau_j\sum_{i\in L}(CT)_{ij}
           \le pq^3+k\sum_j\tau_j^2.
\]
Division by $k\ge q$ proves \eqref{rmprojected}.
\end{proof}

\begin{lemma}\label{rmconcentrate}
The small block satisfies
\begin{equation}\label{rmconcentration}
                         q\xi\le\|P^{\mathsf T}T\|_F^2+2pq^2.
\end{equation}
\end{lemma}
\begin{proof}
First, by \eqref{rmgram} and nonnegativity,
\[
            \|CT\|_F^2\le q\|T\|_F^2+\sum_j\tau_j^2
                                      \le850sq^3.
\]
This rougher estimate is useful in a product with $T$ itself.
It gives
\[
       100\langle T,CT\rangle\le100\sqrt{4q^2\cdot850sq^3}
                                      \le\ell q^2.
\]
The adjacent part of $U_0$ is bounded entrywise by $C$. The
nonadjacent part has squared norm at most $2sq\le\ell^2$ by
\eqref{rmoutsidebudget}. Applying Cauchy--Schwarz to the outer
product of each column of $T$ with itself yields
\[
 \langle T,U_0T\rangle\le\langle T,CT\rangle+\ell\|T\|_F^2
                                      \le5\ell q^2.
\]
Insert this and the precise estimate \eqref{rmprojected} in
\eqref{rmgram}. The two sums of squared column weights cancel.
Since the entries of $T$ are nonnegative integers,
$\|T\|_F^2\ge\xi$. Finally $5\ell+p\le2p$.
\end{proof}

\subsection{Returning the second moment to edges}

For $v,w\in S$ let $a_{vw}$ count cycles through the oriented
edge $vw$ with the other two vertices in $L$, and put $a_{vw}=0$
when $vw$ is absent, including $v=w$. Explicitly,
\begin{equation}\label{rmbridgedef}
 a_{vw}=A_{vw}\sum_{x\in N(v)\cap L}m_L(x,w).
\end{equation}
For each $x$ the second outside vertex is a common neighbor of
$x,w$ in $L$. The four vertices are distinct by the partition and
absence of loops. Reversing the path between $v,w$ proves symmetry.
By \eqref{rmoutside} and $h_L(v)\le k$,
\begin{equation}\label{rmbridgesum}
       0\le a_{vw}\le k,\qquad \sum_{v,w\in S}a_{vw}=2M_2.
\end{equation}
The sum is over ordered positions. Each cycle with exactly two
vertices in $S$ has a unique internal edge.

\begin{lemma}[Second moment of the edge loads]\label{rmbridge}
Under the settled hypotheses and \eqref{rmthree}, the loads $a_{vw}$
in \eqref{rmbridgedef} satisfy
\begin{equation}\label{rmbridgeenergy}
               q\xi\le\sum_{v,w\in S}a_{vw}^2+1650rpq^2.
\end{equation}
\end{lemma}
\begin{proof}
We have to control the positions of $P^{\mathsf T}T$ at nonedges
as well as the excess over the load at edges. We give a direct
truncation of the rows of $T$ for this purpose.

First cap each entry of $T$ at one. From each resulting row $i$
retain at most $1+\sum_{j\in S}P_{ij}f_j^-$ ones, taking as many
as this permits. Let $T_0$ be the resulting binary matrix. On $L$,
\[
 \epsilon_i=u_i-c_i\le1+(u_i-1)^++\sum_{j\in S}P_{ij}f_j^-.
\]
Thus at most $B(S)$ ones are removed in the second operation.
The squared cost of the first is at most $\mathcal T$ because
$((R_{ij}-1)^+)^2\le\Xi_{ij}$. Hence
\begin{equation}\label{rmtruncate}
 0\le T_0\le T,\qquad \|T-T_0\|_F^2\le2\mathcal T+2B(S)\le4sq.
\end{equation}

For a vector supported in $S$, \eqref{spectrum} gives
$\|Pz\|_2^2\le(|S|+4q)\|z\|_2^2\le2rq\|z\|_2^2$.
By duality the same bound holds for the transpose on vectors
supported in $L$. Applying it column by column, and putting
$D_0=P^{\mathsf T}T_0$, gives
\begin{align*}
 \|P^{\mathsf T}T\|_F^2-\|D_0\|_F^2
 &\le2\|P^{\mathsf T}T\|_F\|P^{\mathsf T}(T-T_0)\|_F\\
 &\le16r\sqrt{sq}\,q^2\le\ell q^2.
\end{align*}
For the first inequality we used $0\le D_0\le P^{\mathsf T}T$.
The purpose of truncating the rows is the following bound on the
sum of the entries,
\begin{align}
 \sum_{v,w\in S}(D_0)_{vw}
 &\le\sum_{i\in L}b_i+
           \sum_{j\in S}f_j^-\sum_{i\in L}b_iP_{ij}\notag\\
 &\le2rq^2+204q(k+|S|)\le410rq^2.\label{rmmoderatemass}
\end{align}
Here we used \eqref{rmcolumnadj}. In particular the cost of a
column will not have to be multiplied by the number of all
positions in that column.

For every $v,w\in S$ we claim
\begin{equation}\label{rmedgecompare}
                (D_0)_{vw}\le(P^{\mathsf T}T)_{vw}
                                     \le a_{vw}+b_w.
\end{equation}
Fix $x\in N(v)\cap L$. If $vw$ is an edge, $v$ is already a
common neighbor of $x,w$. Beyond this one, common neighbors in
$L$ give the summand of \eqref{rmbridgedef}. If $vw$ is absent,
there is at most one common neighbor in $L$, and it can be allowed
in the first unit of codegree. In both cases the remaining cost is
at most the number of common neighbors of $x,w$ in
$S\setminus\{v\}$. Summing over $x$, each such vertex $y$ occurs
at most once because $v,y$ have at most one common neighbor in
$L$. There are at most $b_w$ choices of $y$. This also proves the
claim when $v=w$.

For columns with $b_w\le p$, \eqref{rmedgecompare} implies
$(D_0)_{vw}^2-a_{vw}^2\le2p(D_0)_{vw}$. Their total contribution
to the difference is at most $820rpq^2$ by \eqref{rmmoderatemass}.
There are at most $2r^2q^2/p^2$ remaining columns by
\eqref{rmvectorbounds}. For each of them,
\[
 \sum_v(D_0)_{vw}^2\le2rq\sum_{i\in L}(T_0)_{iw}^2
               \le2rq\tau_w\le422rsq^2.
\]
The cost of these columns is at most $844r^3sq^4/p^2\le rpq^2$.
Indeed the two jumps give
$p^3\ge r^{20}\ell^2q\ge r^{40}sq^2$, using $p\ge\ell$.
We have proved, in particular,
\[
                 \|D_0\|_F^2\le\sum_{v,w}a_{vw}^2+1641rpq^2.
\]
Combine this with the truncation cost $\ell q^2$ and
\eqref{rmconcentration}. Since $2p+\ell\le3p$ and $r\ge1$,
we obtain \eqref{rmbridgeenergy}.
\end{proof}

\subsection{Selecting edges and counting what survives}

It remains to turn the second moment into two simultaneous savings.
An edge with load close to $k$ can be selected economically. An
edge with load close to zero leaves little to remove later. The
sum of the differences between the first and second moments
measures the cost of all intermediate loads.

\begin{lemma}[Deleting edges on many four-cycles]\label{rmburn}
Under the settled hypotheses and \eqref{rmthree}, delete the
unordered edges
\[
             \mathcal D=\{vw\in E(G[S]):2a_{vw}\ge q\}
\]
to obtain $G_1$. Then
\begin{equation}\label{rmburnresult}
       2E-2e(G_1)\le4000rp,\qquad
                          \mathcal C(G_1)\le14000rpq.
\end{equation}
\end{lemma}
\begin{proof}
Write $A_1=\sum_{v,w\in S}a_{vw}=2M_2$, and put
$A_2=\sum_{v,w\in S}a_{vw}^2$. By \eqref{rmcrosscount},
$A_1\le\xi+\mathcal T/2$. Also $A_1\le2q^2$ by the cycle budget.
Lemma~\ref{rmbridge} gives
\begin{align}
 kA_1-A_2
 &\le1650rpq^2+q\mathcal T/2+A_1\notag\\
 &\le1652rpq^2.\label{rmgap}
\end{align}
Here $\mathcal T\le s^2$, $s\le p$, $s\le q$, and the window
ensures $p\ge10^6$. By symmetry the left side is twice the
unordered sum $\sum_{vw\in E(G[S])}a_{vw}(k-a_{vw})$.

For a single position let $a$ be its load, $a'$ the load after
deletion and $z=\one_{\{2a\ge q\}}$. We have $a'\le a$, with
$a'=0$ when $z=1$. Directly,
\[
 q^2z+2qa'\le qa+2a(k-a),\qquad qa'\le2a(k-a).
\]
For $z=1$ use $q(q-a)\le2a(k-a)$ since $2a\ge q$ and $a\le k$.
For $z=0$ use $k-a>q/2$. This includes the load $q/2$ among the
selected edges. Summing over ordered positions and using
\eqref{rmgap} gives
\begin{equation}\label{rmburnbounds}
 \begin{aligned}
 q\lambda(G,G_1)&\le A_1+3304rpq,\\
                 2M_2(G_1)&\le3304rpq.
 \end{aligned}
\end{equation}
These are the two estimates in \eqref{selectionguide} in the
directed convention.

We now include the earlier deletion cost through the current
value of $F$. Since $2E-2e(G)=F-k$ and
$4A_1=8M_2\le\mathcal C(G)\le4(k-F)q+sq$,
\[
 q(2E-2e(G_1))\le q(F-k)+A_1+3304rpq
                 \le sq/4+3304rpq\le4000rpq.
\]
For the cycle bound the cover remains valid after deletion.
Equations \eqref{rmoppositecount} and \eqref{rmbridgesum} give
$8M\le4A_1+3W(S,S)$ in any graph with this cover.
The last term can only decrease under deletion. Applying this in
$G_1$ and using \eqref{rmburnbounds} gives
\[
 \mathcal C(G_1)\le4\cdot3304rpq+3sq\le14000rpq.
\]
\end{proof}

\subsection{A removal estimate for the remaining cycles}

The two bounds in \eqref{rmburnresult} will allow us to start the
following calculation. It applies to every graph $G_1$ with the
indicated density and cycle bounds. In particular, $G_1$ need not have
positive total deficit or retain a prescribed number of extra edges.

\begin{lemma}[Removing the remaining four-cycles]\label{rmresidual}
Let $w\ge10^{150}$ be an integer, $10^{30}w^{12}\le q$, and let
$G_1$ be a graph on $N$ vertices satisfying
\begin{equation}\label{rmresinput}
              2e(G_1)\ge2E-2q,\qquad w^8\mathcal C(G_1)\le q^2.
\end{equation}
Then $G_1$ has a spanning $C_4$-free subgraph $K$ with
$10^6\lambda(G_1,K)\le q$.
\end{lemma}

The proof uses a new cover at each step. After two preliminary
deletions we will find a cover of size at most $10^{40}mw^6$,
where $m$ is about $q/w^{12}$. We can delete all its internal
edges in the last step. At earlier steps we delete only the
internal edges incident with a smaller exceptional set. This will
improve the cycle bound enough to replace $w$ by $2w$.

\subsubsection{Degree estimates and the initial isolation}

Throughout the proof of Lemma~\ref{rmresidual} write $A,f,R,U$
for the data of the graph at the current operation, using the
same $q$ and the same labels. We first record estimates valid
whenever the current degree sum is at least $2E-4q$ and the
ordered cycle count is at most $q^2$.

We have $F\le k+4q\le6q$, and \eqref{gramidentity} gives
$F\ge-q^2/(2q+1)$. Thus $|F|\le6q$, $\|Y\|_F^2\le16q^2$ and
$\sum f_i^2\le16q^2$. The norm calculation in \eqref{spectrum}
now gives
\begin{equation}\label{rmresnorm}
 \|Az\|_2^2\le(\one^{\mathsf T}z)^2+5q\|z\|_2^2,
                 \qquad \sum_i c_i^2\le100q^3.
\end{equation}
If $g_->q$, then $\rho\le q^2/2<qg_-/2$ by \eqref{cyclebudget}.
Apply \eqref{negativesum} and Cauchy--Schwarz on the negative
vertices to get $(qg_-/2)^2\le100g_-q^3$. Hence always
$g_-\le400q$, and $g_+=F+g_-\le406q$. In particular,
\begin{equation}\label{rmresmass}
                  \sum_i |f_i|\le10^3q.
\end{equation}

Starting with $G_1$, isolate a vertex whenever its positive degree
is less than $2q/10^{11}$, deleting all its incident edges. Stop
when there is no such vertex. This makes at most $1000$ choices.
Indeed the first $1001$ choices, if possible, would cost less than
$4004q/10^{11}<10^{-7}q$ in degree sum. The graph would still meet
the hypotheses of \eqref{rmresmass}, but the $1001$ distinct
isolated vertices would contribute at least $1001k$ to that sum.
We therefore obtain a graph of degree sum at least $2E-3q$ and
minimum positive degree at least $2q/10^{11}$.

In subsequent steps we will spend at most $2\cdot10^{86}q/w$ in
degree sum, with $w$ here the initial parameter. This is less
than $q/10^{11}$. Thus the estimates above will continue to apply,
and every nonisolated vertex will have degree at least $q/10^{11}$.
We justify this use of the available margin at the end of the proof.

\subsubsection{Preparing one step and finding its cover}

For a step use $w$ for its current parameter, and suppose
$10^{30}w^{12}\le q$ and $w^8\mathcal C\le q^2$. Put
\begin{equation}\label{rmphase}
 m=\lfloor q/w^{12}\rfloor+1,\qquad z_j=m w^j\quad(0\le j\le12).
\end{equation}
Then $q<z_{12}\le q+w^{12}\le2q$, $m\ge10^{30}$, and
$10^{149}z_j\le q$ for $j<12$. Also
\begin{equation}\label{rmphaseineq}
 \mathcal C\le z_8^2,\qquad z_8^2\le qz_5,\qquad
 q\le z_6^2,\qquad z_8z_{10}\le2qz_6.
\end{equation}
For example $z_8^2=z_{11}z_5$ and $z_6^2=mz_{12}$.
We will use $\theta=10^{-14}$.

First delete all edges lying on more than $\theta q$ cycles at
the start of the step. The sum of these edge loads over all
unordered edges is $4M$. Thus the loss in degree sum is at most
$\mathcal C/(\theta q)\le10^{14}z_5$. In the resulting graph
let $J_0$ consist of the nonisolated vertices with $f_i^+>z_{10}$.
By \eqref{rmresmass}, $j_0=|J_0|\le10^3w^2$.
At each vertex request deletion of all but at most one of its edges
to $J_0$. Take the union of the requests. The number of requests
is bounded by
\[
 \sum_i\binom{h_{J_0}(i)}2
 =\sum_{\{a,b\}\subseteq J_0}m_{ab}
 \le\tfrac12(j_0^2+j_0z_8),
\]
where the last step uses $\|R\|_F^2\le\mathcal C\le z_8^2$ and
Cauchy--Schwarz on $J_0\times J_0$. Thus this second loss in
degree sum is at most $10^7z_{10}$. Every vertex now has at most
one neighbor in $J_0$. A vertex outside $J_0$ can have lost at
most $j_0$ incident edges in this operation. Every nonisolated
vertex outside $J_0$ consequently has $f_i^+\le2z_{10}$.

Recompute the graph quantities after these two deletions.
All edge loads are now at most $\theta q$. We construct a cover
in this graph. Set $\delta=\lfloor\theta\sqrt q\rfloor$,
$g_i=\min(f_i^+,\delta+1)$ and $c^{(+)}=Af^+$. Mark all vertices
satisfying at least one of the tests
\begin{equation}\label{rmtests}
 \begin{aligned}
 |f_i|&>\delta,& \epsilon_i&>\theta q,\\
 (Ag)_i&>\theta q,& c^{(+)}_i&>(1-5\cdot10^{-12})q.
 \end{aligned}
\end{equation}
We check that the total number marked is at most $10^{36}z_6$.
The first two tests cost at most $2\cdot10^{17}\sqrt q$ and
$10^{14}z_5$, respectively, by \eqref{rmresmass},
$\delta\ge\theta\sqrt q/2$ and \eqref{rmphaseineq}. For the third
use \eqref{rmresnorm} to obtain
\[
        \sum_i(Ag)_i^2\le10^6q^2+5\cdot10^3(\delta+1)q^2.
\]
Division by $\theta^2 q^2$ gives at most $2\cdot10^{34}\sqrt q$
vertices.

For the last test let $p_i^*=f_i^+$ on nonisolated vertices outside
$J_0$ and zero elsewhere. The possible single neighbor in $J_0$
contributes at most $k-q/10^{11}$ to $c^{(+)}_i$. Thus a vertex
passing the last test has $(Ap^*)_i\ge4\cdot10^{-12}q$. Since
$\max p_i^*\le2z_{10}$, its sum of products of weights over
ordered distinct neighbors is at least
$\tfrac12(Ap^*)_i^2\ge8\cdot10^{-24}q^2$.
On summing over all vertices we get the upper bound
\begin{align*}
 \sum_{a\ne b}p_a^*p_b^*m_{ab}
 &\le\Big(\sum_i p_i^*\Big)^2+\|R\|_F\sum_i(p_i^*)^2\\
 &\le10^6q^2+2\cdot10^3qz_8z_{10}
       \le(10^6+4000z_6)q^2.
\end{align*}
The last test therefore costs at most $10^{30}z_6$ vertices.
This proves the claimed bound for the four tests.

\paragraph{Repeated pairs still unmarked.}
Write $D_v=\{y:U_{vy}=1\}$. The commutator expanded with the
middle index $x$ fixed gives
\begin{equation}\label{rmwalk}
 |D_v\cap N(x)|=(1-A_{vx})(f_v-f_x)
                 +(AU)_{vx}+(RA)_{vx}-(AR)_{vx}.
\end{equation}
Suppose $v,u$ are unmarked and $a=R_{vu}\ge1$. For each
$x\in N(u)$ we have $(RA)_{vx}\ge a$, whence
\[
 |D_v\cap N(x)|\ge f_v+a-a g_x-A_{vx}f_v^+-(AR)_{vx}.
\]
For an adjacent $v,x$ the term $f_v-A_{vx}f_v^+$ is nonpositive.
For a nonadjacent pair use \eqref{rmwalk} if $g_x=f_x^+$.
Otherwise $f_v+a-a(\delta+1)\le0$, so the bound still holds.

The sum of the left sides over $N(u)$ is at most $u_v+\epsilon_u$,
since $u\notin D_v$. Using $u_v=qf_v+c_v+\epsilon_v$ gives
\begin{align*}
 d_u a\le{}&c^{(+)}_v+\epsilon_v+\epsilon_u+(f_u-1)f_v\\
            &+a(Ag)_u+(a+1)f_v^++(ARA)_{vu}.
\end{align*}
Here $d_u\ge q-\delta$, $\delta^2+\delta\le2\theta q$, and
$5\cdot10^{-12}=500\theta$. By the four failed tests, all the
terms on the right except the last are together at most
$(1-493\theta)qa$. Thus
\begin{equation}\label{rmexpense}
                              q\le10^{14}(ARA)_{vu}.
\end{equation}

Take a collection of $l$ such ordered pairs $(v_j,u_j)$ with
both coordinate lists injective, first with $l\le z_8$. Let
$B_{xy}$ count the rectangles $N(v_j)\times N(u_j)$ containing
$(x,y)$. As in the cover proof,
\begin{align*}
 \sum_{x,y}B_{xy}(B_{xy}-1)
 &=\sum_{a\ne b}m_{v_av_b}m_{u_au_b}\\
 &\le2l^2+2\|R\|_F^2\le4z_8^2.
\end{align*}
Indeed $2xy\le x^2+y^2$ and $m_{ij}^2\le2+2R_{ij}^2$ for
distinct indices. Since $(B_{xy}-1)_+^2\le B_{xy}(B_{xy}-1)$,
\[
 \sum_{x,y}R_{xy}B_{xy}\le\rho+2z_8\|R\|_F\le3z_8^2.
\]
Summing \eqref{rmexpense} now gives
$l\le3\cdot10^{14}z_8^2/q\le10^{15}z_5<z_8$.
A larger collection would have a subcollection of size $z_8$.
Choose a maximal collection and mark all its ends. Every remaining
repeated pair meets these ends, since otherwise it could be added.
With the earlier marks this gives a cover $S$ with
\begin{equation}\label{rmressize}
                s_0=|S|\le10^{40}z_6,
                         \qquad 10^{20}s_0\le q.
\end{equation}
This is a new partition in the current graph. Put $L=V\setminus S$.

\subsubsection{Exclusive neighbors and a bound for each pair}

For $u\in S$ put
\[
 X_u=\{x\in L:N(x)\cap S=\{u\}\}.
\]
These sets are disjoint. In $N(u)$ there are at most $s_0$
vertices of $S$ and at most $s_0-1$ vertices of $L$ adjacent to
another member of $S$, by \eqref{rmoutside}. Hence
\begin{equation}\label{rmexclusive}
                       d_u-2s_0\le |X_u|\le d_u.
\end{equation}
Call $u\in S$ good if both $|f_u|\le\theta q$ and
$\sum_{x\in X_u}f_x^+\le\theta q$. By disjointness and
\eqref{rmresmass}, at most $2\cdot10^3/\theta\le10^{19}$ vertices
in $S$ are not good. For good $u$ we have
$|X_u|\ge(1-2\theta)q$ by \eqref{rmressize}.

Let $u$ be good and $a=R_{vu}>0$. Sum \eqref{rmwalk} over
$x\in X_u$. The sum of its left sides is at most $u_v$, since
$u\notin D_v$ and any other vertex has at most one common neighbor
with $u$ in $L$. For the last term of \eqref{rmwalk}, suppose
$z\in N(v)$ and $R_{zx}>0$ with $x\in X_u$. At most one common
neighbor of $z,x$ lies in $L$, and their only possible common
neighbor in $S$ is $u$. Thus $z\in N(u)$ and $R_{zx}=1$. The
two common neighbors give a cycle through the edge $uz$ with $x$
as the other neighbor of $u$ on that cycle. For each $z$ at most
$\theta q$ different $x$ can occur, by the first preliminary
deletion. There are $a+1$ choices of $z\in N(v)\cap N(u)$.
It follows that
\[
                    \sum_{x\in X_u}(AR)_{vx}\le(a+1)\theta q.
\]
Using $(RA)_{vx}\ge a$ and bounding $f_x$ by $f_x^+$, we obtain
\begin{equation}\label{rmexclusiveprice}
\begin{aligned}
 |X_u|a\le{}&c^{(+)}_v+\epsilon_v+(q-|X_u|)f_v\\
             &+\theta q+(a+1)(f_v^++\theta q).
\end{aligned}
\end{equation}
Here the last allowance for $f_v^+$ uses
$|N(v)\cap X_u|\le a+1$. In all cases \eqref{rmexclusive} gives
\begin{equation}\label{rmshift}
           (q-|X_u|)f_v\le(1+2s_0+|f_u|)|f_v|.
\end{equation}

For $v\in L$ all four tests in \eqref{rmtests} failed. In
\eqref{rmexclusiveprice} the terms other than the shifted term
are at most $(1-500\theta)q+2\theta q+2(a+1)\theta q$.
Since $a\ge1$ and $|X_u|\ge(1-2\theta)q$, this gives
\[
            \theta qa\le(1+2s_0+|f_u|)|f_v|.
\]
Summing over $L$ and using \eqref{rmresmass} proves
\begin{equation}\label{rmexternal}
                 R(u,L)\le10^{17}(1+2s_0+|f_u|)
                          \qquad(u\text{ good}).
\end{equation}

For $v,u$ both good write $b_v^*=R(v,S)$. Now
$\epsilon_v=b_v^*+R(v,L)$ and $c_v^{(+)}\le10^3q$.
Use \eqref{rmexternal}, $s_0\le q$, $|f_v|\le\theta q$ and
\eqref{rmshift} in \eqref{rmexclusiveprice}. The terms proportional
to $a$ on the right cost at most $2\theta qa$. This gives
\[
 qa\le10^{20}\bigl(q+b_v^*+(1+2s_0+|f_u|)|f_v|\bigr).
\]
The inequality also holds for $a=0$. Use it in the order with the
smaller absolute deficit in the last factor, allowing both row
sums. Since $\min(|f_u|,|f_v|)^2\le |f_uf_v|$, squaring gives
\begin{equation}\label{rminternal}
\begin{aligned}
 q^2R_{vu}^2\le10^{42}\bigl(&q^2+(b_v^*)^2+(b_u^*)^2\\
                        &+(1+s_0)^2|f_vf_u|+f_v^2f_u^2\bigr).
\end{aligned}
\end{equation}
For the constant use $(1+2s_0)^2\le4(1+s_0)^2$ and bound the
square of a sum of five terms by five times the sum of squares.

\subsubsection{Improving the cycle bound or finishing the deletion}

Suppose first that $10^{30}(2w)^{12}\le q$. Let
\[
             I=\{i\in S:i\text{ is good and }|f_i|\le z_7\}.
\]
There are at most $10^{19}+10^3w^5$ members of $S\setminus I$,
using $q\le mw^{12}$ and \eqref{rmresmass}. Delete all edges
internal to $S$ that have at least one end in $S\setminus I$.
Their cost in degree sum is at most
\begin{equation}\label{rmresstepcost}
            2s_0(10^{19}+10^3w^5)\le10^{61}z_{11}.
\end{equation}
Every vertex of a surviving cycle that lies in $S$ must belong
to $I$, by the observation following \eqref{rmoutside}.

For the cycle estimate we use the codegrees just before this
deletion. Cauchy--Schwarz gives
$\sum_{v\in S}(b_v^*)^2\le s_0\|R\|_F^2\le s_0z_8^2$.
Also $\sum_{v\in I} f_v^2\le10^3 z_7q$. Summing
\eqref{rminternal} gives
\begin{align*}
 \sum_{v,u\in I}R_{vu}^2
 &\le10^{42}\left(s_0^2+2s_0^2z_8^2/q^2
                 +10^6(1+s_0)^2+10^6z_7^2\right)\\
 &\le10^{132}z_7^2.
\end{align*}
We used $s_0\le10^{40}z_6$, $z_6\le z_7$ and $z_8\le q$.
Any surviving cycle with at least three vertices in $S$ has an
opposite pair in $I$. This sum of squares bounds their number,
since $\binom{m_{vu}}2\le R_{vu}^2$ for distinct $v,u$.

For a surviving cycle with exactly two vertices in $S$, consider
an opposite pair $u\in I$, $v\in L$. One of its common neighbors
lies in $L$ and is unique there. There are at most $R_{uv}$ choices
for the other one. Thus \eqref{rmexternal} bounds the number of
these cycles by
\[
 R(I,L)\le10^{17}(s_0+2s_0^2+10^3q)\le10^{101}z_7^2,
\]
where $q\le z_6^2$. Together the two bounds give an ordered count
$\mathcal C'\le10^{180}z_7^2$ after deletion. In particular,
\begin{equation}\label{rmimproved}
          (2w)^8\mathcal C'\le 2^8\cdot10^{180}z_{11}^2\le q^2
\end{equation}
by \eqref{rmphase}. This is the required input for the next step.

Suppose instead that $10^{30}(2w)^{12}>q$. The condition
$m w^{12}\le2q$ gives $m\le10^{34}$. We delete every edge inside
$S$. This destroys every cycle. To check the cost put
$a=A(S,S)$ before deletion and let $t_i$ be the degrees in the
graph induced by $S$. The off-diagonal codegrees in that graph
are bounded by $1+R_{ij}$, so
\[
 \sum_{i\in S}t_i(t_i-1)\le s_0^2+s_0z_8.
\]
Using $a\le s_0^2$ and Cauchy--Schwarz gives
\begin{align*}
 a^2&\le s_0\bigl(2(s_0^2+s_0z_8)+s_0\bigr)
       \le10^{41}s_0^2z_8\\
    &\le10^{121}m^3w^{20}\le10^{155}z_{10}^2.
\end{align*}
Here $s_0\le10^{40}z_6\le10^{40}z_8$. In particular the cost in
degree sum is at most $10^{79}z_{10}$.

\subsubsection{Summing the finite sequence of steps}

\begin{proof}[Conclusion of the proof of Lemma~\ref{rmresidual}]
At every step the preliminary losses are at most
$10^{14}z_5+10^7z_{10}$. Including either \eqref{rmresstepcost}
or the last deletion, the loss is at most $10^{85}z_{11}$.
By $wz_{11}\le2q$ this is at most $10^{86}q/w$.
Whenever the step does not finish the proof, \eqref{rmimproved}
allows the parameter to double. The condition
$10^{30}w^{12}\le q$ permits only finitely many doublings.

If $w_0$ is the initial parameter, the total loss after the
initial isolation is at most
\[
       \sum_{j\ge0}\frac{10^{86}q}{2^j w_0}
                           =\frac{2\cdot10^{86}q}{w_0}.
\]
Every partial sum has the same upper bound. More explicitly, the
bounds on the first preliminary deletion use only the input cycle
count, and those on the second use the estimates before that
operation. The bound on the last operation of a step uses the
estimates before it. At a putative first failure of the degree sum
or minimum positive degree condition, the same partial sum bound
therefore includes the deletion causing that failure. It is less
than $q/10^{11}$, so neither condition can fail. This justifies
all uses of \eqref{rmresnorm} and \eqref{rmresmass}.

Adding the isolation cost, the total loss in degree sum is less
than $10^{-7}q+2\cdot10^{86}q/w_0\le10^{-6}q$. The final graph
is spanning, symmetric, loopless and has no four-cycle.
\end{proof}

\subsection{The order of the choices and the total loss}

\begin{proof}[Proof of Proposition~\ref{rmuniform}]
Take the constant $c_*$ of Proposition~\ref{rmreduction} and fix
\[
                            r=\max\{c_*,10^{1300}\}.
\]
We need four tolerances in order to use the reduction, the balance
estimate and the two comparisons of second moments. We show that
there are fixed integers $u\ge1$ and $m_1$ such that for every
$q\ge m_1$ there are positive integers $d,e,a,b$ satisfying
\begin{equation}\label{rmfour}
 \begin{gathered}
 \mathsf{Jump}(q,r,d,e),\qquad \mathsf{Jump}(q,r,e,a),\\
 \mathsf{Jump}(q,r,a,b),\qquad q\le ud.
 \end{gathered}
\end{equation}
Indeed use Lemma~\ref{cvscales} to obtain a fixed $v$ and the
last three tolerances $e,a,b$ with $q\le ve$. Put $u=2r^{20}v^2$.
For $q\ge\max\{u,r^{20}u^2\}$ take $d=\lfloor q/u\rfloor+1$.
As in that lemma, $q<ud\le2q$, $r^{20}v^2d\le q$ and
$r^{20}q\le d^2$. Thus $d$ lies in its window and
$r^{20}dq\le q^2/v^2\le e^2$. Taking the maximum of the two
thresholds gives $m_1$.

Now obtain $m_u$ from Proposition~\ref{rmreduction} for this
particular $u$. Choose
\[
                   m=\max\{10^{1850},m_1,m_u\}.
\]
All these choices precede $q$ and the graph. For a candidate with
$q\ge m$ take \eqref{rmfour}. Since $d\le q$, the reduction gives
$G\subseteq H$ and $S$ with $|S|\le c_*q\le rq$ at tolerance $d$.
Lemma~\ref{rmsettle} uses the first jump to give the settled
hypotheses at tolerance $e$. Apply Lemma~\ref{rmburn} using the
other two jumps, with $(s,\ell,p)=(e,a,b)$. We obtain
\[
                2E-2e(G_1)\le4000rb,\qquad
                \mathcal C(G_1)\le14000rbq.
\]
The window for $b$ gives $r^{20}b\le q$. Since $r\ge10^{1300}$,
\[
      14000\cdot10^{1200}rb\le q,\qquad 4000\cdot1000rb\le q.
\]
Hence $10^{1200}\mathcal C(G_1)\le q^2$ and
$1000(2E-2e(G_1))\le q$.

Apply Lemma~\ref{rmresidual} to $G_1$ with $w=10^{150}$. Its order
requirement is $10^{30}w^{12}=10^{1830}\le q$ and its cycle multiplier is
$w^8=10^{1200}$. The degree sum bound is stronger than required.
The resulting $C_4$-free graph $K\subseteq G_1\subseteq G\subseteq H$
satisfies
\begin{align*}
 100(2E-2e(K))
 &=100\bigl(2E-2e(G_1)+\lambda(G_1,K)\bigr)\\
 &\le100(10^{-3}+10^{-6})q\le q.
\end{align*}
This proves the proposition. We do not compute the threshold $m$. It
includes the thresholds of the uniform cover and of the reduction.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{rem}]
Take $q_0$ to be the integer $m$ of Proposition~\ref{rmuniform}, and
let $q\ge q_0$ be even. In both cases of the lemma $H$ is a candidate,
as checked after Definition~\ref{candidate}. The proposition gives a
spanning $C_4$-free subgraph $K$ with $e(K)\ge E-q/200$. The total
number of deletions, including the changes at the centers and the last
removal, is at most
\[
                 e(H)-e(K)\le t+q/200,
\]
and by integrality at most $t+\lfloor q/200\rfloor$.
\end{proof}

This completes the proofs of Theorem~\ref{blanket} and
Lemma~\ref{rem}, except for the case of the shortfall estimate stated
in Lemma~\ref{fewimpossible}. We turn to that case now.

\section{Ruling out a small shortfall at the endpoint}\label{sec:boundary}

It remains to prove Lemma~\ref{fewimpossible}. The graphs in that
lemma have one vertex of degree $q$ and all others of degree $k$.
This is the only case left open in the proof of
Proposition~\ref{short}, and it can occur only at $2t=q$. Whenever
an $E$-edge polarity graph exists, a matching of size $q/2$ on its
absolute points gives a graph of this kind with exactly $q(q-1)/2$
four-cycles. By Example~\ref{matchingrows}, all but $q$ rows of its
matrix $R$ have sum at most one, and its shortfall is $N+1$. We have
to exclude the opposite behavior, in which almost every row of $R$
has sum two and only about $4q$ units are missing altogether. The
matching construction satisfies the same conditions on the degrees
and on the number of four-cycles, so the argument must use the bound
on $\Delta$.

\paragraph{The plan.}
Put a loop at the vertex of degree $q$. The adjacency matrix becomes a
symmetric binary matrix $C$ with all row sums $k$, and
$C^2=qI+J+W$, where the integer matrix $W$ commutes with $C$ and has
zero row sums. Let $R'$ and $U'$ be its positive and negative parts.
They again record the repeated pairs and the pairs with no common
neighbor, and the bounds on the number of four-cycles and on $\Delta$
together imply that almost all of their rows have sum two. We will add
one nonnegative integer matrix $\mathcal Z$, of total weight about
$4q$, to both parts, so that $\mathcal R=R'+\mathcal Z$ and
$\mathcal U=U'+\mathcal Z$ have all row sums two and commute with $C$.
Then we show that no such pair $\mathcal R,\mathcal U$ exists.

\paragraph{Why the correction exists.}
Since $W$ commutes with $C$, the commutators of $C$ with $R'$ and with
$U'$ are the same matrix. A positive entry of this matrix is at most
the corresponding entry of $CR'$ and at most that of $CU'$. So its
positive part is bounded by a sum of products, and the numbers of
common neighbors control that sum. On the other hand, a row of $R'$
whose sum falls short of two by $h$ forces a row sum of about $hk$ in
the commutator. The two estimates agree to leading order, at $4q^2$.
This leaves almost no room for other entries, and it shows that the
positive part is close to a matrix assembled from about $4q$ whole
rows of $C$. The positions of these rows determine $\mathcal Z$ up to
a small error. We confine the error to few rows and columns and then
remove it exactly.

\paragraph{Why the corrected matrices do not exist.}
The number of closed walks of length three at a vertex has the same
parity as its entry in the row of the loop. Since $q$ is even, it
follows that $\mathcal R$ and $\mathcal U$ can have equal rows only at
the $k$ vertices which occur in the row of the loop. The other $q^2$
vertices fall into $q$ classes of size $q$, and each of them has
exactly one neighbor in every class. Commutation with $C$ controls how
the entries of $\mathcal R$ and $\mathcal U$ pass from one class to
another. Two suitable classes then force $\mathcal R$ and $\mathcal U$
to have a common entry in a row where their supports are disjoint.

\subsection{A loop and a common correction}

Suppose that $H$ and $s$ satisfy all the conditions in
Lemma~\ref{fewimpossible}, and let $o$ be the vertex of degree $q$. We
keep this assumption until the proof of Lemma~\ref{bdtwins}, which has
its own hypotheses. From $10^{50}s\le q\le s^2$ we get
\begin{equation}\label{bdscale}
               s\ge10^{50},\qquad \sqrt{q+8}\le s+1 .
\end{equation}
In particular every fixed multiple of $q$ that occurs below is much
smaller than $sq$, and every fixed multiple of $s$ is much smaller
than $q$.

The identity \eqref{slotidentity} holds for every graph on $N$
vertices. Recall that $\sigma=\sum_i(\epsilon_i-2)^+$ and
$\mathcal T=\sum_{i,j}R_{ij}(R_{ij}-1)$. The identity gives
\[
 \sigma+\tfrac12\mathcal T=\Delta-2N+4M,\qquad
 \sum_i(2-\epsilon_i)=\Delta-\sigma=2N-4M+\tfrac12\mathcal T .
\]
Since $4M\le2q(q-1)$ and $\Delta\le4q+s$, we obtain
\begin{equation}\label{bdsurplus}
 \sigma+\tfrac12\mathcal T\le s-2,\qquad
 4q+2\le\sum_i(2-\epsilon_i)\le4q+s .
\end{equation}

Let $e_i$ denote the standard basis vectors and put
$C=A+e_oe_o^{\mathsf T}$. This matrix is symmetric and binary, all its
row sums are $k$, and $C_{oo}=1$ is its only nonzero diagonal entry.
We call its indices \emph{labels}. In this section $N(i)$ denotes the
support of row $i$ of $C$. It is the neighborhood of $i$ in $H$,
except that $N(o)$ also contains $o$. We say that $i$ \emph{sees} the
members of $N(i)$ and call them the neighbors of $i$. In particular
$o$ sees itself. Let
\[
                 W=C^2-qI-J=R'-U',
\]
where $R'$ and $U'$ are the entrywise positive and negative parts. The
sign is opposite to that of $Y$ in \eqref{ysplit}, and common
neighbors are now counted with the loop. Since $C\one=k\one$ and
$k^2=N+q$, we have $W\one=0$, $W_{ii}=0$ and $CW=WC$. For $i\ne j$,
\begin{equation}\label{bdmeet}
                   |N(i)\cap N(j)|=1+W_{ij}\ge0 .
\end{equation}
Hence $U'$ is binary. Row $i$ of $R'$ and row $i$ of $U'$ have the
same sum, which we denote by $\epsilon'_i$.

Put $[B_1,B_2]=B_1B_2-B_2B_1$. As $W$ commutes with $C$ we have
$[C,R']=[C,U']$, but this matrix need not be zero. The following
proposition changes both parts by the same matrix so that it becomes
zero. Letters introduced in this section keep their meaning only here.

\begin{proposition}[Completion to two commuting matrices]\label{bdlift}
Let $H$ and $s$ satisfy all the conditions in
Lemma~\ref{fewimpossible}, and let $C,R',U'$ be as above. There is a
symmetric nonnegative integer matrix $\mathcal Z$ such that all row
sums of $\mathcal R=R'+\mathcal Z$ and of $\mathcal U=U'+\mathcal Z$
are two and
\begin{equation}\label{bdcommute}
\begin{gathered}
 C^2=qI+J+\mathcal R-\mathcal U,\\
 C\mathcal R=\mathcal RC,\qquad C\mathcal U=\mathcal UC,\qquad
 \mathcal R\,\mathcal U=\mathcal U\mathcal R .
\end{gathered}
\end{equation}
Moreover $\mathcal Z=\min\{\mathcal R,\mathcal U\}$ entrywise, and
\begin{equation}\label{bdtwobounds}
\begin{gathered}
 3.9q\le\sum_{i,j}\mathcal Z_{ij}\le4.1q,\\
 \bigl|\{i:\mathcal R_{ij}-\mathcal U_{ij}\ge2
                          \text{ for some }j\}\bigr|\le q/100 .
\end{gathered}
\end{equation}
\end{proposition}

\begin{lemma}[No commuting pair with a single loop]\label{bdtwins}
Let $q\ge1000$ be even, and let $C$ be a symmetric binary matrix of
order $N=q^2+q+1$ with all row sums $k=q+1$ and exactly one nonzero
diagonal entry. There are no symmetric nonnegative integer matrices
$\mathcal R,\mathcal U$ with all row sums two that satisfy
\eqref{bdcommute} and, with
$\mathcal Z=\min\{\mathcal R,\mathcal U\}$ entrywise, also
\eqref{bdtwobounds}.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{fewimpossible} assuming these two results]
A graph $H$ as in Lemma~\ref{fewimpossible} would give matrices as in
Proposition~\ref{bdlift}. Here $q$ is even and $q\ge10^{50}s\ge1000$,
so Lemma~\ref{bdtwins} applies and says that there are none.
\end{proof}

The next four subsections prove Proposition~\ref{bdlift}, and the last
three prove Lemma~\ref{bdtwins}.

\subsection{Bounds after adding the loop}

\begin{lemma}[Row sums after adding the loop]\label{bdrows}
We have $\epsilon'_i\le4$ for every $i$. Moreover
\begin{equation}\label{bderrors}
\begin{gathered}
 \sum_i(\epsilon'_i-2)^+\le15s,\qquad
 \sum_{i,j}R'_{ij}(R'_{ij}-1)\le6s,\\
 4q-15s\le\sum_i(2-\epsilon'_i)\le4q+s .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
We have $C^2=A^2+Ae_oe_o^{\mathsf T}+e_oe_o^{\mathsf T}A
+e_oe_o^{\mathsf T}$. Away from row and column $o$ the matrices
$R',U'$ therefore agree with $R,U$, and for $j\ne o$ the number of
common neighbors of $o,j$ increases by $A_{oj}$. Hence $R'\ge R$
entrywise, with $R'_{oj}\le R_{oj}+A_{oj}$. This gives
$\epsilon'_i\le\epsilon_i+1$ for $i\ne o$ and
$\epsilon'_o\le\epsilon_o+q$, and by symmetry
\begin{equation}\label{bdchange}
             \sum_{i\ne o}(\epsilon'_i-\epsilon_i)
                           =\epsilon'_o-\epsilon_o .
\end{equation}
By \eqref{bdsurplus}, $\epsilon_i\le2+\sigma\le s$. Thus
$\epsilon'_i\le s+1$ for $i\ne o$ and $\epsilon'_o\le q+s$.

\paragraph{The sum of row $o$.}
Row $o$ is the only one whose sum could have changed by an amount of
order $q$. We exclude this with the following identity. If
$\one^{\mathsf T}v=0$, then
\begin{equation}\label{bdnorm}
               \|Cv\|_2^2=q\|v\|_2^2+v^{\mathsf T}Wv .
\end{equation}
Here $|v^{\mathsf T}Wv|\le b\|v\|_2^2$ if every row of $W$ indexed by
the support of $v$ has absolute sum at most $b$. Take $v=We_i$. Then
$\one^{\mathsf T}v=0$, and integrality gives
$\|v\|_2^2\ge\sum_j|W_{ji}|=2\epsilon'_i$. Moreover $Cv=WCe_i$. Its
entry at $j$ is $\sum_{l\in N(i)}W_{jl}$, which has absolute value at
most $\epsilon'_j$, and its absolute values add up to at most
$2\sum_{l\in N(i)}\epsilon'_l$.

First let $i=o$. As $v_o=W_{oo}=0$, the row of $W$ at $o$ is not
needed, and we have $|v^{\mathsf T}Wv|\le2(s+1)\|v\|_2^2$. Since
$o\in N(o)$ and $\epsilon'_l\le3+(\epsilon_l-2)^+$ for $l\ne o$, we get
$\sum_{l\in N(o)}\epsilon'_l\le\epsilon'_o+3q+s$. The entry of $Cv$ at
$o$ contributes at most $(\epsilon'_o)^2$ to $\|Cv\|_2^2$, and its
other entries are at most $s+1$ in absolute value. This gives
\[
 (q-2s-2)\,2\epsilon'_o\le\|Cv\|_2^2
        \le(\epsilon'_o)^2+(s+1)(2\epsilon'_o+6q+2s).
\]
With $(\epsilon'_o)^2\le(q+s)\epsilon'_o$ this becomes
$(q-7s-6)\epsilon'_o\le(s+1)(6q+2s)$. The right side is less than
$7s(q-7s-6)$, so $\epsilon'_o\le7s$.

Together with \eqref{bdchange} this proves \eqref{bderrors}. For the
first bound use
$(\epsilon'_i-2)^+\le(\epsilon_i-2)^++(\epsilon'_i-\epsilon_i)$ when
$i\ne o$. These terms add up to at most $\sigma+7s\le8s$, and row $o$
adds at most $7s$. For the second, raising $R_{oj}$ by one raises
$R_{oj}(R_{oj}-1)$ by $2R_{oj}$. Counting both orders, the sum
increases by at most $4\epsilon_o\le4s$, starting from
$\mathcal T\le2s$. For the third,
$\sum_i(\epsilon'_i-\epsilon_i)=2(\epsilon'_o-\epsilon_o)$ lies
between $0$ and $14s$.

\paragraph{A row of largest sum.}
We can now repeat the comparison. Let $r=\max_i\epsilon'_i$, which is
at most $7s$, choose $i$ with $\epsilon'_i=r$ and put
$w=CWe_i=WCe_i$. The absolute row sums of $W$ are at most $2r$ and
$\sum_{l\in N(i)}\epsilon'_l\le2k+15s$, so $\sum_j|w_j|\le4k+30s$.
From $|w_j|\le r$ and $|w_j|\le\epsilon'_j\le2+(\epsilon'_j-2)^+$ we
get
\[
 (q-2r)\,2r\le\sum_jw_j^2\le\sum_j|w_j|\bigl(2+(\epsilon'_j-2)^+\bigr)
                \le8k+60s+15sr .
\]
As $4r^2\le28sr$, this gives $(2q-43s)r\le8k+60s$ and hence $r<5$. By
integrality $\epsilon'_i\le4$ for every $i$.
\end{proof}

By Lemma~\ref{bdrows} and \eqref{bdmeet}, any two distinct rows of $C$
meet in at most five columns. The absolute row sums of $W$ are at most
eight, so \eqref{bdnorm} gives
\begin{equation}\label{bdcontract}
 \|Cv\|_2^2\le(q+8)\|v\|_2^2
              \qquad\text{whenever }\one^{\mathsf T}v=0 .
\end{equation}
Applied to a centered indicator vector, this says that every set $X$
of labels satisfies
\begin{equation}\label{bdmeans}
 \sum_i\Bigl(|N(i)\cap X|-\frac{k|X|}N\Bigr)^2\le(q+8)|X| .
\end{equation}

\subsection{Where the commutator is concentrated}

Put
\[
 \mathcal X=\{i:\epsilon'_i\ne2\},\qquad h_i=(2-\epsilon'_i)^+,\qquad
 \Pi=[C,R']=[C,U'] .
\]
The matrix $\Pi$ is skew-symmetric. By \eqref{bderrors} and
integrality
\begin{equation}\label{bdexceptional}
 |\mathcal X|\le\sum_i|2-\epsilon'_i|\le4q+31s\le5q,\qquad
 \sum_ih_i\le4q+16s .
\end{equation}
As before, $B(X,Z)$ is the sum of the entries of $B$ on $X\times Z$.
Splitting $\one_{\mathcal X}$ into its mean and a vector of sum zero
and using \eqref{bdcontract} and \eqref{bdscale}, we also get
\begin{equation}\label{bdinside}
 C(\mathcal X,\mathcal X)\le\frac{k|\mathcal X|^2}N
       +\sqrt{q+8}\,|\mathcal X|\le30q+5sq\le6sq .
\end{equation}
Write $\|\cdot\|_1$ for the sum of the absolute values of the entries
of a matrix.

\begin{lemma}[A binary approximation of the commutator]\label{bdtrim}
There is a binary matrix $\mathcal B$ with the following properties.
Its row $i$ is zero if $i\notin\mathcal X$ and has at most $kh_i+k/8$
ones if $i\in\mathcal X$. Each of its columns has at most $80$ ones.
Moreover
\begin{equation}\label{bdbinary}
 \bigl|\,\|\mathcal B\|_1-4q^2\bigr|\le200sq,\qquad
 \|\Pi-(\mathcal B-\mathcal B^{\mathsf T})\|_1\le800sq .
\end{equation}
\end{lemma}
\begin{proof}
We bound the positive part of $\Pi$ from above and from below.

\paragraph{An upper bound from products.}
Let $\mathcal Q_{iy}=(CR')_{iy}(CU')_{iy}$ and
$\Pi^+_{iy}=\max\{\Pi_{iy},0\}$. Since $\Pi=CR'-R'C=CU'-U'C$, a
positive entry of $\Pi$ is at most each of the two factors of
$\mathcal Q_{iy}$. Thus
\begin{equation}\label{bdpoint}
       \Pi^+_{iy}\le(\Pi^+_{iy})^2\le\mathcal Q_{iy}.
\end{equation}
The supports of $R',U'$ are disjoint. Expanding the product and
summing over $i$ gives, for every column $y$,
\begin{equation}\label{bdcolumn}
 \sum_i\mathcal Q_{iy}
   =\sum_{a\ne b}R'_{ay}U'_{by}\,|N(a)\cap N(b)|
                       \le4\cdot4\cdot5=80 .
\end{equation}

The rows in $\mathcal X$ will turn out to carry almost all of
$\mathcal Q$. To see this we give them extra weight. We claim that
\begin{equation}\label{bdweighted}
 \sum_{i,y}\mathcal Q_{iy}+4\sum_{i\in\mathcal X}\sum_y\mathcal Q_{iy}
                                  \le20q^2+sq .
\end{equation}
For $a\ne b$ put $x_{ab}=|N(a)\cap N(b)\cap\mathcal X|$. Since $U'$ is
symmetric, the left side is
$\sum_{a\ne b}(R'U')_{ab}(1+W_{ab}+4x_{ab})$ by \eqref{bdmeet}, and
$0\le(R'U')_{ab}\le4$ because $U'$ is binary. We use
\[
             1+W_{ab}+4x_{ab}\le5+5R'_{ab}x_{ab}.
\]
This is clear if $x_{ab}=0$. If $x_{ab}\ge1$ and $R'_{ab}=0$, then
$1+W_{ab}=x_{ab}=1$. If both are positive, then
$1+W_{ab}=1+R'_{ab}\le1+R'_{ab}x_{ab}$ and
$4x_{ab}\le4R'_{ab}x_{ab}$.

The sum of all entries of $R'U'$ is $\sum_y(\epsilon'_y)^2$. Since
$(\epsilon'_y)^2\le4+6(\epsilon'_y-2)^+$ for $0\le\epsilon'_y\le4$, it
is at most $4N+90s$ by \eqref{bderrors}. It remains to bound
$\sum_{a\ne b}R'_{ab}x_{ab}=\sum_{i\in\mathcal X}(CR'C)_{ii}$. Two
distinct members of $N(i)$ have the common neighbor $i$, so $U'$
vanishes on $N(i)\times N(i)$ and $(CR'C)_{ii}=(CWC)_{ii}$. As
$CWC=WC^2=W(qI+J+W)=qW+W^2$,
\[
 \sum_{a\ne b}R'_{ab}x_{ab}
      =\sum_{i\in\mathcal X}\sum_jW_{ij}^2\le4\cdot8\,|\mathcal X| .
\]
The left side of \eqref{bdweighted} is therefore at most
\[
 5(4N+90s)+5\cdot4\cdot32\cdot5q
      =20q^2+3220q+20+450s\le20q^2+sq .
\]

\paragraph{A lower bound from row sums.}
Let $v$ be the vector with entries $v_i=2-\epsilon'_i$. It is
supported on $\mathcal X$, and $|v_i|\le2$. Since $R'\one=2\one-v$ and
$C\one=k\one$, we have $\Pi\one=kv-Cv$. By \eqref{bderrors} and
\eqref{bdinside},
\begin{equation}\label{bdlower}
\begin{aligned}
 \sum_{i\in\mathcal X}\sum_y\mathcal Q_{iy}
   &\ge\sum_{i\in\mathcal X}\sum_y\Pi^+_{iy}
    \ge\sum_{i\in\mathcal X}(\Pi\one)_i\\
   &\ge k(4q-15s)-2C(\mathcal X,\mathcal X)\ge4q^2-30sq .
\end{aligned}
\end{equation}
Combining this with \eqref{bdweighted} gives
\begin{equation}\label{bdlocal}
 \sum_{i,y}\mathcal Q_{iy}\le4q^2+121sq,\qquad
 \sum_{i\in\mathcal X}\sum_y(\mathcal Q_{iy}-\Pi^+_{iy})\le151sq .
\end{equation}

\paragraph{The choice of $\mathcal B$.}
Keep a row $i\in\mathcal X$ if $\sum_y\Pi^+_{iy}\le kh_i+k/8$, and in
that row put $\mathcal B_{iy}=1$ when $\Pi^+_{iy}>0$. All other entries
of $\mathcal B$ are zero. The bound for the rows is clear, and
\eqref{bdpoint} and \eqref{bdcolumn} give the one for the columns.

Few rows are lost in this way. By skew symmetry and \eqref{bdcolumn},
every $i\in\mathcal X$ satisfies
\[
 \sum_y\Pi^+_{iy}=(\Pi\one)_i+\sum_y\Pi^+_{yi}
                 \le kh_i+2|N(i)\cap\mathcal X|+80 .
\]
If row $i$ is not kept, then $|N(i)\cap\mathcal X|>k/16-40$, while the
mean $k|\mathcal X|/N$ is at most five. By \eqref{bdmeans} with
$X=\mathcal X$ there are at most $1500$ such rows. Each of them has
sum at most $5k$ in $\Pi^+$, so together they contribute at most
$7500k\le sq$.

For integers $x\ge0$ we have $2x-x^2\le\one_{\{x>0\}}\le x$. By
\eqref{bdpoint} the sum of $\mathcal B$ over the kept rows is at least
that of $2\Pi^+-\mathcal Q=\Pi^+-(\mathcal Q-\Pi^+)$. Hence
\eqref{bdlower} and \eqref{bdlocal} give
\[
 \|\mathcal B\|_1\ge(4q^2-30sq-sq)-151sq=4q^2-182sq .
\]
Also $\mathcal B\le\Pi^+\le\mathcal Q$ entrywise, so
$\|\mathcal B\|_1\le\|\Pi^+\|_1\le4q^2+121sq$. This gives the first
bound in \eqref{bdbinary}. Since $\Pi=\Pi^+-(\Pi^+)^{\mathsf T}$, the
left side of the second is at most
$2\|\Pi^+-\mathcal B\|_1\le606sq$.
\end{proof}

\subsection{Recovering whole neighborhoods}

Fix $\mathcal B$ as in Lemma~\ref{bdtrim}. For a symmetric matrix
$\mathcal Z_0$ we have
$[C,\mathcal Z_0]=(\mathcal Z_0C)^{\mathsf T}-\mathcal Z_0C$. If
$\mathcal Z_0C$ is close to $\mathcal B$, then \eqref{bdbinary} shows
that $[C,R'+\mathcal Z_0]$ and $[C,U'+\mathcal Z_0]$ are small. Row $j$
of $\mathcal Z_0C$ is a sum of rows of $C$. We therefore look for the
rows of $C$ which have a large part in common with a row of
$\mathcal B$.

\begin{lemma}[An approximate correction]\label{bdnear}
There is a symmetric binary matrix $\mathcal Z_0$ for which
$\mathcal R_0=R'+\mathcal Z_0$ and $\mathcal U_0=U'+\mathcal Z_0$ have
the following properties. They have the same row sums. These are at
most four, and at most $10^5s$ of them are different from two. Moreover
\begin{equation}\label{bdapprox}
 \Pi_0:=[C,\mathcal R_0]=[C,\mathcal U_0]
        \qquad\text{satisfies}\qquad \|\Pi_0\|_1\le10^5sq .
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal B_j$ be the support of row $j$ of $\mathcal B$ and put
\[
 \kappa_{ij}=(C\mathcal B^{\mathsf T})_{ij}=|N(i)\cap\mathcal B_j| .
\]
This vanishes unless $j\in\mathcal X$. Since $\mathcal Z_0$ has to be
symmetric, $\kappa_{ij}$ and $\kappa_{ji}$ should be large together.

\paragraph{Overlaps in both directions.}
We claim that
\begin{equation}\label{bdtrace}
 \sum_{i,j}\kappa_{ij}\kappa_{ji}\ge k\|\mathcal B\|_1-2000ksq .
\end{equation}
By transposition and cyclicity of the trace, the left side is
$\tr(C\mathcal B^{\mathsf T}C\mathcal B^{\mathsf T})
=\tr(C\mathcal BC\mathcal B)
=\sum_{i,j}(C\mathcal B)_{ij}(C\mathcal B)_{ji}$. We compare
$C\mathcal B$ with its transpose. Write $\kappa$ also for the matrix
with entries $\kappa_{ij}$. Direct expansion gives
\begin{align*}
 C\Pi+\Pi C&=[C^2,R']=[J,R']+[W,R'],\\
 C(\mathcal B-\mathcal B^{\mathsf T})
   +(\mathcal B-\mathcal B^{\mathsf T})C
   &=\bigl(C\mathcal B-(C\mathcal B)^{\mathsf T}\bigr)
                        -(\kappa-\kappa^{\mathsf T}).
\end{align*}
Consider entries $(i,j)$ with $i,j\notin\mathcal X$. There $\kappa$ and
$\kappa^{\mathsf T}$ vanish, and so does
$[J,R']_{ij}=\epsilon'_j-\epsilon'_i$. The absolute row sums of
$[W,R']$ are at most $2\cdot8\cdot4=64$. With \eqref{bdbinary} we get
\[
 \sum_{i,j\notin\mathcal X}
   |(C\mathcal B)_{ij}-(C\mathcal B)_{ji}|\le64N+1600ksq .
\]
The entries of $C\mathcal B$ have sum $k\|\mathcal B\|_1$. The nonzero
rows of $\mathcal B$ are indexed by $\mathcal X$ and have sum at most
$\frac{17}8k$. So the rows of $C\mathcal B$ in $\mathcal X$ contribute
at most $\frac{17}8k\,C(\mathcal X,\mathcal X)\le13ksq$. Its columns in
$\mathcal X$ contribute at most $80k|\mathcal X|\le400kq$. For
nonnegative integers $x,y$ we have $x\le xy+|x-y|$. Apply this to
$(C\mathcal B)_{ij}$ and $(C\mathcal B)_{ji}$ and sum over
$i,j\notin\mathcal X$. The total loss is at most
$1613ksq+400kq+64N\le2000ksq$, which proves \eqref{bdtrace}.

\paragraph{Overlaps of intermediate size.}
We next show that the pairs for which one of the two overlaps is at
most $3k/4$ contribute little to \eqref{bdtrace}. Fix
$j\in\mathcal X$ and put
\[
 w_i=\kappa_{ji},\qquad \phi_j=\sum_iw_i\kappa_{ij},\qquad
 \psi_j=\sum_{i:\,4w_i\le3k}w_i\kappa_{ij}.
\]
Then $0\le w_i\le k$, and $\sum_iw_i\le80k$ by the column bound on
$\mathcal B$. Also $\sum_{x\in\mathcal B_j}(Cw)_x=\phi_j$. Since
$y^2\ge2ky-k^2$ for real $y$ and distinct rows of $C$ meet at most five
times,
\begin{align*}
 2k\phi_j-k^2|\mathcal B_j|
   &\le\sum_{x\in\mathcal B_j}(Cw)_x^2
    \le\sum_iw_i^2\kappa_{ij}+5\Bigl(\sum_iw_i\Bigr)^2\\
   &\le k\phi_j-\tfrac k4\psi_j+32000k^2 .
\end{align*}
Thus $4\phi_j+\psi_j\le4k|\mathcal B_j|+128000k$. Summing over
$\mathcal X$ and using \eqref{bdtrace} and $|\mathcal X|\le5q$ gives
\[
 \sum_{j\in\mathcal X}\psi_j\le8000ksq+640000kq\le10000ksq .
\]
By symmetry the products $\kappa_{ij}\kappa_{ji}$ over all pairs with
$\min\{\kappa_{ij},\kappa_{ji}\}\le3k/4$ have sum at most $20000ksq$.

\paragraph{The matrix $\mathcal Z_0$.}
Let $(\mathcal Z_0)_{ij}=1$ if
$\min\{\kappa_{ij},\kappa_{ji}\}>3k/4$ and $(\mathcal Z_0)_{ij}=0$
otherwise. This matrix is symmetric and supported on
$\mathcal X\times\mathcal X$. As $\kappa_{ji}\le k$, the last bound and
\eqref{bdtrace} give
\begin{equation}\label{bdoverlap}
 \sum_{i,j}(\mathcal Z_0)_{ij}\kappa_{ij}
                        \ge\|\mathcal B\|_1-22000sq .
\end{equation}
Row $j$ of $\mathcal Z_0$ contains at most $h_j$ ones. Otherwise
$h_j+1$ rows of $C$ would cover more than
\[
 \tfrac34k(h_j+1)-5\binom{h_j+1}2\ge kh_j+k/8
\]
elements of $\mathcal B_j$, more than this set has. The displayed
inequality holds for each of the possible values $h_j=0,1,2$. In
particular each row of $\mathcal Z_0$ has at most two ones. With
\eqref{bdexceptional}, \eqref{bdbinary}, \eqref{bdoverlap} and
$\kappa_{ij}\le k$ we get
\[
       4q-23000s\le\|\mathcal Z_0\|_1\le4q+16s .
\]
Each row of $\mathcal Z_0C$ is a sum of at most two different rows of
$C$, and these meet in at most five columns. Hence
$\|\mathcal Z_0C\|_F^2\le(k+5)\|\mathcal Z_0\|_1\le4q^2+17sq$. By
integrality
\begin{align*}
 \|\mathcal B-\mathcal Z_0C\|_1
  &\le\|\mathcal B-\mathcal Z_0C\|_F^2\\
  &=\|\mathcal B\|_1-2\sum_{i,j}(\mathcal Z_0)_{ij}\kappa_{ij}
       +\|\mathcal Z_0C\|_F^2\le45000sq .
\end{align*}
Since $[C,R']=[C,U']=\Pi$, the two commutators in \eqref{bdapprox}
agree, and
\[
 \Pi_0=\bigl(\Pi-(\mathcal B-\mathcal B^{\mathsf T})\bigr)
      +(\mathcal B-\mathcal Z_0C)-(\mathcal B-\mathcal Z_0C)^{\mathsf T}.
\]
Hence $\|\Pi_0\|_1\le800sq+90000sq\le10^5sq$.

The matrices $\mathcal R_0,\mathcal U_0$ have the same row sums because
$R',U'$ do. The sum of row $i$ is at most $\epsilon'_i+h_i\le4$, and it
differs from two for at most
\[
 \sum_ih_i-\|\mathcal Z_0\|_1+\sum_i(\epsilon'_i-2)^+\le10^5s
\]
labels.
\end{proof}

\subsection{Removing the remaining error}

\begin{proof}[Proof of Proposition~\ref{bdlift}]
Take $\mathcal Z_0,\mathcal R_0,\mathcal U_0$ and $\Pi_0$ from
Lemma~\ref{bdnear}. The matrix $\Pi_0$ may still have many nonzero
entries. We first show that they lie in few rows and columns.

\paragraph{The exceptional labels.}
Let $\mathcal X_0$ be the set of labels at which the row sum of
$\mathcal R_0$ is not two, and let $\mathcal N_0$ be the set of labels
of nonzero rows of $\Pi_0$. Then $|\mathcal X_0|\le10^5s$ and
$|\mathcal N_0|\le10^5sq$. Let $S$ consist of $\mathcal X_0$, the
labels whose row in $\Pi_0$ has more than $q/10$ nonzero entries, and
the labels $i$ with $|N(i)\cap\mathcal N_0|>q/10$. The second set has
at most $10^6s$ elements by \eqref{bdapprox}. The mean
$k|\mathcal N_0|/N$ is at most $10^5s\le q/100$, so by \eqref{bdmeans}
the third has at most $10^5sq(q+8)/(0.09q)^2\le2\cdot10^7s$ elements.
Hence
\begin{equation}\label{bdsmallset}
                     |S|\le10^8s\le10^{-42}q .
\end{equation}
Let $L$ be the set of labels outside $S$.

\paragraph{Confining the error.}
We claim that $\Pi_0$ vanishes on $L\times L$. Suppose $i,j\in L$ and
$(\Pi_0)_{ij}\ne0$. From $N(i)$ discard the members of
$\mathcal N_0\cup\mathcal X_0$ and all members of $N(i')$ for each
$i'\ne i$ with $(\Pi_0)_{i'j}\ne0$. By skew symmetry there are at most
$q/10$ such $i'$, so at most $q/10+10^5s+5q/10$ labels are lost and
more than $q/3$ remain. For each remaining $x$ the row of $\Pi_0$ at
$x$ is zero, and $i$ is the only neighbor of $x$ at which column $j$ of
$\Pi_0$ is nonzero. So
\[
            (C\Pi_0+\Pi_0C)_{xj}=(\Pi_0)_{ij}\ne0 .
\]
But $C\Pi_0+\Pi_0C=[C^2,\mathcal R_0]
=[J,\mathcal R_0]+[W,\mathcal R_0]$. The first term vanishes at $(x,j)$
since $x,j\notin\mathcal X_0$. The second has absolute column sums at
most $64$, so column $j$ of it has at most $64$ nonzero entries. Since
$64<q/3$, this is a contradiction.

\paragraph{The remaining rows.}
For $i\in S$ let $L_i=\{x\in L:N(x)\cap S=\{i\}\}$. Distinct rows of
$C$ meet at most five times, so $|L_i|\ge k-6|S|\ge0.99q$ by
\eqref{bdsmallset}. In particular $|L_i|>128$, which leaves room for
the choices of labels in $L_i$ made below. Since $\Pi_0$ vanishes on
$L\times L$ and is skew-symmetric, the entry of $C\Pi_0+\Pi_0C$ at
$(x,y)$ with $x,y\in L$ is
\[
 \mathcal H_{xy}=\sum_{i\in N(x)\cap S}(\Pi_0)_{iy}
                -\sum_{j\in N(y)\cap S}(\Pi_0)_{jx}.
\]
It equals $[W,\mathcal R_0]_{xy}$, so each row and each column of
$\mathcal H$ has at most $64$ nonzero entries. For $x\in L_i$ and
$y\in L_j$ we have $\mathcal H_{xy}=(\Pi_0)_{iy}-(\Pi_0)_{jx}$. Given
$y,y'\in L_j$, choose $x\in L_i$ with
$\mathcal H_{xy}=\mathcal H_{xy'}=0$. We see that $(\Pi_0)_{iy}$ takes a
constant value on $L_j$, which we denote by $(\mathcal Z_1)_{ij}$, and
that $(\mathcal Z_1)_{ij}=(\mathcal Z_1)_{ji}$. For any $y\in L$ and
$i\in S$ choose $x\in L_i$ with $\mathcal H_{xy}=0$. Then
\begin{equation}\label{bdfactor}
 (\Pi_0)_{iy}=\sum_{j\in N(y)\cap S}(\mathcal Z_1)_{ij}
             =(\mathcal Z_1C)_{iy},
\end{equation}
where $\mathcal Z_1$ is extended by zero to all pairs of labels.

\paragraph{The corrected matrices.}
Put $\mathcal Z=\mathcal Z_0+\mathcal Z_1$, so that
$\mathcal R=R'+\mathcal Z=\mathcal R_0+\mathcal Z_1$ and
$\mathcal U=U'+\mathcal Z=\mathcal U_0+\mathcal Z_1$. By
\eqref{bdfactor} and skew symmetry the matrix
\[
 \Pi_1:=[C,\mathcal R]=[C,\mathcal U]
       =\Pi_0+C\mathcal Z_1-\mathcal Z_1C
\]
is supported on $S\times S$. The vector
$v=\mathcal R\one-2\one$ is also supported on $S$, because
$\mathcal X_0\subseteq S$. We have $\Pi_1\one=(C-kI)v$. At $x\in L_i$
the left side is zero and the right side is $v_i$. Thus all row sums
of $\mathcal R$ are two, and the same holds for
$\mathcal U=\mathcal R-W$.

The entries of $\mathcal Z_1$ may be negative, so we have to check that
$\mathcal R$ and $\mathcal U$ are nonnegative. This is clear outside
$S\times S$. Let $i,j\in S$. At most four labels $l\in L$ have
$(\mathcal R_0)_{il}>0$, and for each of them $N(l)$ meets $N(j)$ in at
most five labels. Together these sets $N(l)$ contain at most $20$
labels of $L_j$. Choose $x\in L_j$ outside all of them. Then $j$ is the
only neighbor of $x$ at which row $i$ of $\mathcal R$ can be nonzero.
Since $(\Pi_1)_{ix}=0$,
\[
 \mathcal R_{ij}=(\mathcal RC)_{ix}=(C\mathcal R)_{ix}\ge0,
\]
because column $x$ of $\mathcal R$ is that of $\mathcal R_0$. So
$\mathcal R\ge0$, and in the same way $\mathcal U\ge0$.

Since the row sums of $\mathcal R$ are equal,
$C\Pi_1+\Pi_1C=[C^2,\mathcal R]=[W,\mathcal R]$. The absolute column
sums of this matrix are at most $32$. If $(\Pi_1)_{ij}\ne0$ with
$i,j\in S$, its entry at $(x,j)$ has this same value for every
$x\in L_i$. This is impossible because $|L_i|>32$. Hence $\Pi_1=0$. We
have $\mathcal R-\mathcal U=W$ and $[W,\mathcal R]=[C^2,\mathcal R]=0$,
so $\mathcal R$ and $\mathcal U$ commute. This proves
\eqref{bdcommute}.

At each position one of $R',U'$ vanishes, so $\mathcal Z\ge0$ and
$\mathcal Z=\min\{\mathcal R,\mathcal U\}$. The sum of its entries is
$\sum_i(2-\epsilon'_i)$, which lies between $4q-15s$ and $4q+s$. If
$\mathcal R_{ij}-\mathcal U_{ij}\ge2$, then $R'_{ij}\ge2$, and by
\eqref{bderrors} at most $3s\le q/100$ rows contain such an entry. This
proves \eqref{bdtwobounds}.
\end{proof}

\subsection{The row of the loop}

We turn to Lemma~\ref{bdtwins}. Suppose that $C,\mathcal R,\mathcal U$
satisfy all the conditions in it, and let $o$ be the label with
$C_{oo}=1$. As before $N(i)$ is the support of row $i$ of $C$, and $i$
sees the members of $N(i)$. In particular $o$ sees itself.

From now on $\mathcal S$ is either $\mathcal R$ or $\mathcal U$, and
$\overline{\mathcal S}$ is the other one. An
\emph{$\mathcal S$-partner} of $i$ is a label $j$ with
$\mathcal S_{ij}>0$, counted $\mathcal S_{ij}$ times. The case $j=i$ is
allowed. We define $\mathcal Z$-partners in the same way. Every
label has two $\mathcal S$-partners, and
$C\mathcal S=\mathcal SC$ says that
\begin{equation}\label{bdswap}
\begin{gathered}
 \text{the number of $\mathcal S$-partners of $x$ that see $z$ equals}\\
 \text{the number of $\mathcal S$-partners of $z$ that see $x$.}
\end{gathered}
\end{equation}

Put $W=\mathcal R-\mathcal U$, $R'=\mathcal R-\mathcal Z$ and
$U'=\mathcal U-\mathcal Z$. As $\mathcal Z$ is the entrywise minimum,
$R'$ and $U'$ are the positive and negative parts of $W$. For the
matrices in Proposition~\ref{bdlift} this agrees with the earlier
notation. The matrix $W$ commutes with $C$, $\mathcal R$ and
$\mathcal U$. The diagonal entries of $C^2$ are $k$, so
\eqref{bdcommute} gives $W_{ii}=0$. In particular
$\mathcal R,\mathcal U,\mathcal Z$ have the same diagonal. Off the
diagonal
\[
 |N(i)\cap N(j)|=1+W_{ij}\in\{0,1,2,3\}\qquad(i\ne j).
\]
In particular $U'$ is binary. A pair with $U'_{ij}=1$ has no common
neighbor, and a pair of distinct labels with $W_{ij}=0$ has exactly
one. Let
\[
 h_i=\sum_j\mathcal Z_{ij}\in\{0,1,2\},\qquad T_a=\{i:h_i=a\}.
\]
The rows of $R'$ and $U'$ at $i$ have sum $2-h_i$ and disjoint
supports. For the matrices in Proposition~\ref{bdlift} this sum is
$\epsilon'_i$, so $h_i$ is the number $(2-\epsilon'_i)^+$ used before.
On $T_2$ the rows of $\mathcal R$ and $\mathcal U$ agree. On $T_0$ their
supports are disjoint. By \eqref{bdtwobounds},
\begin{equation}\label{bdactive}
 |T_1\cup T_2|\le4.1q,\qquad |T_1|\ge3.9q-2|T_2| .
\end{equation}

\paragraph{Closed walks of length three.}
Pairing the two orders of unequal intermediate labels gives
$(C^3)_{ii}\equiv C_{io}\pmod2$. On the other hand
$(C^3)_{ii}=qC_{ii}+k+(CW)_{ii}$. For $i\in T_2$ the row of $W$
vanishes, and this number is odd because $q$ is even. Hence
\begin{equation}\label{bdtwos}
 T_2\subseteq N(o),\qquad |T_1|\ge3.9q-2k\ge1.8q .
\end{equation}
This is the only place in this section where the parity of $q$ is used.

There is a second count of this kind. Two distinct members of $N(i)$
have the common neighbor $i$, so $(CU'C)_{ii}=0$. As
$C\mathcal U=\mathcal UC$, we obtain
\begin{equation}\label{bdloop}
\begin{aligned}
 (C\mathcal ZC)_{ii}&=(C\mathcal UC)_{ii}=(\mathcal UC^2)_{ii}\\
   &=q\mathcal Z_{ii}+h_i+\sum_j\mathcal Z_{ij}(R'_{ij}-U'_{ij}).
\end{aligned}
\end{equation}
Indeed $(\mathcal UC^2)_{ii}=q\,\mathcal U_{ii}+2
+\sum_j(\mathcal Z_{ij}+U'_{ij})W_{ij}$, where
$\mathcal U_{ii}=\mathcal Z_{ii}$ and $\sum_j(U'_{ij})^2=2-h_i$. The
last sum in \eqref{bdloop} is zero on $T_0\cup T_2$ and lies in
$\{-1,0,1\}$ on $T_1$. In particular $(C\mathcal ZC)_{ii}=0$ on $T_0$.

\paragraph{A covering bound.}
If $N(i)\subseteq T_1\cup T_2$ for every $i$ in a set $X$, then
\begin{equation}\label{bdfive}
                            |X|\le4,
\end{equation}
since five such rows would cover at least $5k-3\binom52>4.1q$ labels,
contrary to \eqref{bdactive}.

\begin{lemma}[Diagonal entries of the common part]\label{bddiagonal}
If $\mathcal Z_{ii}>0$, then $i\in T_2$.
\end{lemma}
\begin{proof}
If $\mathcal Z_{ii}>0$ and $a\in N(i)$, then $i\in N(a)$ and
$(C\mathcal ZC)_{aa}\ge\mathcal Z_{ii}>0$, so $a\notin T_0$. By
\eqref{bdfive} at most four labels have $\mathcal Z_{ii}>0$.

Suppose that one of them, $i$, belongs to $T_1$. Then
\[
 \mathcal U e_i=e_i+e_a,\qquad \mathcal R e_i=e_i+e_b
\]
with $i,a,b$ distinct, since $R'$ and $U'$ have zero diagonal and
disjoint supports. From
$\mathcal R\,\mathcal U e_i=\mathcal U\mathcal R e_i$ we get
$\mathcal R e_a-\mathcal U e_b=e_a-e_b$, so $\mathcal R_{aa}\ge1$ and
$\mathcal U_{bb}\ge1$. The diagonals of $\mathcal R,\mathcal U$ agree.
Hence $\mathcal U e_a=e_a+e_i$ and $\mathcal R e_b=e_b+e_i$. Write
$\mathcal R e_a=e_a+e_j$. Then $\mathcal U e_b=e_b+e_j$. The label $j$
differs from $a$ since $\mathcal R_{aa}=\mathcal U_{aa}=1$, and from
$i$ and $b$ since $\mathcal R_{ai}=\mathcal R_{ab}=0$. In particular
$a\in T_1$ and $\mathcal Z_{aa}=1$. The same argument at $a$, whose
partners other than $a$ are $i$ in $\mathcal U$ and $j$ in
$\mathcal R$, gives $\mathcal R e_j=e_j+e_a$ and
$\mathcal U e_j=e_j+e_b$. On the four labels $i,j,a,b$ we therefore
have
\[
 \mathcal U=I+P_1,\quad \mathcal R=I+P_2,\qquad
 P_1:\ i\leftrightarrow a,\ j\leftrightarrow b,\qquad
 P_2:\ i\leftrightarrow b,\ j\leftrightarrow a .
\]
These four are all the labels with a positive diagonal entry in
$\mathcal Z$. The pairs $ij$ and $ab$ have $W=0$ and so one common
neighbor each. The pairs $ia$ and $jb$ have $U'=1$ and so none.

Let $x$ be the common neighbor of $i,j$. It sees neither $a$ nor $b$.
The $\mathcal R$-partners of $i,j,a,b$ are $\{i,b\}$, $\{j,a\}$,
$\{a,j\}$ and $\{b,i\}$, respectively, and exactly one label of each
pair sees $x$. By \eqref{bdswap} exactly one of the two
$\mathcal R$-partners $y,y'$ of $x$ sees $i$, and the same holds for
each of $j,a,b$. Say $y$ sees $i$. If $y$ saw $b$, it would see both
$\mathcal R$-partners $b,i$ of $b$. Then both $\mathcal R$-partners of
$y$ would see $b$, and $x$ is one of them, a contradiction. So $y'$ sees
$b$. It does not see $j$, since $j,b$ have no common neighbor. So $y$
sees $j$, and $y=x$ because $i,j$ have only one common neighbor. Since
$x$ does not see $b$, we have $y'\ne x$. Thus
$\mathcal R_{xx}=\mathcal U_{xx}=1$.

As $x$ sees neither $a$ nor $b$, its second $\mathcal R$-partner $y'$
sees both. The $\mathcal U$-partners of $a$ and of $b$ are $\{a,i\}$
and $\{b,j\}$, and again exactly one label of each pair sees $x$. So
the second $\mathcal U$-partner of $x$ also sees both $a$ and $b$. Since
$a,b$ have only one common neighbor, the two second partners coincide.
So $x\in T_2$ is a fifth label with $\mathcal Z_{xx}>0$, which is
impossible.
\end{proof}

\begin{lemma}[The partners of the looped label]\label{bdanchor}
We have
\begin{equation}\label{bdsingleton}
                     \mathcal R e_o=\mathcal U e_o=2e_o ,
\end{equation}
and $\mathcal Z_{vv}\le1$ for every $v\ne o$.
\end{lemma}
\begin{proof}
Suppose first that $\mathcal Z_{vv}=2$ for some $v$. Then $v\in T_2$,
and \eqref{bdloop} gives
$2k=(C\mathcal ZC)_{vv}\le\sum_{a\in N(v)}h_a$. So $h_a=2$ for every
$a\in N(v)$, that is, $N(v)\subseteq T_2\subseteq N(o)$. As $N(v)$ and
$N(o)$ both have $k$ elements, they are equal. Distinct rows of $C$
meet in at most three columns, so $v=o$. This proves the second
assertion. For the first it suffices to show $\mathcal Z_{oo}=2$.

\paragraph{A diagonal entry equal to one.}
Suppose that $\mathcal Z_{vv}=1$ for some $v$. Then $v\in T_2$ by
Lemma~\ref{bddiagonal}, and we can write
$\mathcal U e_v=\mathcal R e_v=e_v+e_w$ with $w\ne v$. The matrix $W$
commutes with $\mathcal U$ and $We_v=0$, so
$We_w=W\mathcal U e_v=\mathcal UWe_v=0$ and $w\in T_2$. Both $v$ and
$w$ see $o$ by \eqref{bdtwos}, and therefore
$(C\mathcal ZC)_{oo}\ge\mathcal Z_{vv}+\mathcal Z_{vw}+\mathcal Z_{wv}=3$.
If $\mathcal Z_{oo}=0$, the right side of \eqref{bdloop} at $o$ is at
most two. Hence $\mathcal Z_{oo}>0$ and $o\in T_2$. Suppose
$\mathcal Z_{oo}=1$. As before
$\mathcal U e_o=\mathcal R e_o=e_o+e_z$ with $z\in T_2$ and $z\ne o$.
Let $z'$ be the second $\mathcal U$-partner of $z$. Applying $W$ to
$\mathcal U e_z=e_o+e_{z'}$ gives $We_{z'}=0$ and $z'\in T_2$. Both
$\mathcal U$-partners $o,z'$ of $z$ see $o$, so by \eqref{bdswap} both
$\mathcal U$-partners $o,z$ of $o$ see $z$. But $C_{zz}=0$. Thus
$\mathcal Z_{oo}=2$.

\paragraph{Zero diagonal.}
Now suppose that $\mathcal Z$ has zero diagonal. We will find four
labels closed under both matrices and use them to reach a
contradiction. For $i\in T_1$ with $\mathcal Z$-partner $j$ the left
side of \eqref{bdloop} is even, since $\mathcal Z$ is symmetric with
zero diagonal. Hence $R'_{ij}-U'_{ij}=\pm1$, and for one choice of
$\mathcal S$ we have $\mathcal S_{ij}=2$ and
$\overline{\mathcal S}_{ij}=1$. Write
\[
 \overline{\mathcal S}e_i=e_j+e_a,\qquad
 \overline{\mathcal S}e_j=e_i+e_b .
\]
Commutation gives $\mathcal S e_a=2e_b$. The diagonals of
$\mathcal R$ and $\mathcal U$ are zero as well, so $i,j,a,b$ are
distinct.

We can choose $i$ with $\overline{\mathcal S}_{ab}\ge1$. Indeed, if
this fails for some $i\in T_1$, then $|W_{ab}|=\mathcal S_{ab}=2$. As
$U'$ is binary this forces $\mathcal S=\mathcal R$ and
$\mathcal R_{ab}-\mathcal U_{ab}=2$. By \eqref{bdtwobounds} at most
$q/100$ labels $a$ occur in this way, each with at most two
$\mathcal U$-partners $i$. But $|T_1|\ge1.8q$ by \eqref{bdtwos}.

On the four labels we now have
\[
 \mathcal S=2P_1,\quad \overline{\mathcal S}=P_1+P_2,\qquad
 P_1:\ i\leftrightarrow j,\ a\leftrightarrow b,\qquad
 P_2:\ i\leftrightarrow a,\ j\leftrightarrow b .
\]
The pairs $ib$ and $ja$ have $W=0$. Let $v$ and $w$ be their unique
common neighbors. The pairs of $P_1$, if $\mathcal S=\mathcal U$, or
those of $P_2$, if $\mathcal S=\mathcal R$, have $U'=1$ and so no common
neighbor. In either case a label seeing $i$ and $b$ sees neither $j$
nor $a$. So $v\ne w$. In both matrices the partners of $j$ and the
partners of $a$ lie in $\{i,b\}$. By \eqref{bdswap} both partners of $v$
see $j$ and $a$, in either matrix. Hence
$\mathcal U e_v=\mathcal R e_v=2e_w$, and similarly
$\mathcal U e_w=\mathcal R e_w=2e_v$. So $v,w\in T_2$ see $o$, which is
their only common neighbor since $W_{vw}=0$. By \eqref{bdswap} both
partners of $o$, in either matrix, see $v$ and $w$. They are therefore
equal to $o$, and $\mathcal Z_{oo}=2$, a contradiction.
\end{proof}

\subsection{Classes outside the row of the loop}

Put $\mathcal O=N(o)\setminus\{o\}$ and
$\mathcal V_i=N(i)\setminus\{o\}$ for $i\in\mathcal O$. We call the
labels not in $N(o)$ \emph{outside labels}. They do not see $o$.

\begin{lemma}[The classes]\label{bdclasses}
We have $T_2=N(o)$. The sets $\mathcal V_i$ have size $q$ and partition
the $q^2$ outside labels, and every outside label sees exactly one
member of each of them. The matrices $\mathcal R$ and $\mathcal U$
agree on each $\mathcal V_i\times\mathcal V_i$. In either matrix the
partners of members of $\mathcal O$ lie in $\mathcal O$, and the
partners of outside labels are outside labels.
\end{lemma}
\begin{proof}
By \eqref{bdsingleton} we have
$\mathcal S\one_{N(o)}=\mathcal SCe_o=C\mathcal S e_o=2\one_{N(o)}$ for
both choices of $\mathcal S$. So partners of members of $N(o)$ lie in
$N(o)$, and partners of outside labels are outside labels. The only
partner of $o$ is $o$ itself, so partners of members of $\mathcal O$ lie
in $\mathcal O$.

Two distinct members of $N(o)$ have the common neighbor $o$. Hence $U'$
vanishes on $N(o)\times N(o)$, and its rows at $N(o)$ are zero. With
\eqref{bdtwos} this gives $T_2=N(o)$. The rows of $W$ on $T_2$ vanish.
So every member of $N(o)$ has exactly one common neighbor with every
other label.

Apply this to $o$. Each $i\in\mathcal O$ sees only $o$ in $N(o)$, and
each outside label sees exactly one member of $\mathcal O$. So the sets
$\mathcal V_i$ have size $q$ and partition the outside labels. Next
apply it to $i\in\mathcal O$. Each outside label has exactly one
neighbor in $N(i)$, and this is a member of $\mathcal V_i$. Finally, let
$x,y$ be distinct members of $\mathcal V_i$. No outside label sees both
of them, and $i$ is the only member of $N(o)$ that sees them. So $i$ is
their only common neighbor, $W_{xy}=0$ and
$\mathcal R_{xy}=\mathcal U_{xy}$. The diagonals agree as well.
\end{proof}

Since $\mathcal O\subseteq T_2$, the matrices
$\mathcal R,\mathcal U,\mathcal Z$ have the same restriction to
$\mathcal O$, which we denote by $\zeta$. Its row sums are two. For
$x\in\mathcal V_i$ and $j\in\mathcal O$, \eqref{bdswap} gives
\begin{equation}\label{bdfibers}
 \sum_{y\in\mathcal V_j}\mathcal R_{xy}
 =\sum_{y\in\mathcal V_j}\mathcal U_{xy}=\zeta_{ij}.
\end{equation}
Indeed the partners of $x$ that see $j$ are those in $\mathcal V_j$,
and $i$ is the only member of $\mathcal O$ that sees $x$.

\begin{lemma}[A diagonal entry on the row of the loop]\label{bdinduced}
There is $u\in\mathcal O$ with $\zeta_{uu}=1$.
\end{lemma}
\begin{proof}
Suppose that $\zeta$ has zero diagonal. By Lemma~\ref{bddiagonal} all
positive diagonal entries of $\mathcal Z$ occur on $T_2=N(o)$, so the
only one is $\mathcal Z_{oo}$. Let $z\in T_1$ have $\mathcal Z$-partner
$w$. Both are outside labels, so $o\notin N(z)$ and the left side of
\eqref{bdloop} at $z$ is even. Hence $\mathcal S_{zw}=2$ and
$\overline{\mathcal S}_{zw}=1$ for one choice of $\mathcal S$.

Let $x\in N(z)$ and suppose $x\in T_0$. Then $x$ is an outside label. As
$z$ is an $\overline{\mathcal S}$-partner of $w$ seeing $x$, some
$\overline{\mathcal S}$-partner $y$ of $x$ sees $w$. Let
$y\in\mathcal V_j$. By \eqref{bdfibers} $x$ also has an
$\mathcal S$-partner in $\mathcal V_j$. Both $\mathcal S$-partners of
$w$ equal $z$ and see $x$, so both $\mathcal S$-partners of $x$ see $w$.
But $w$ sees only one member of $\mathcal V_j$. So $y$ is a partner of
$x$ in both matrices, contrary to $x\in T_0$. We have shown that
$N(z)\subseteq T_1\cup T_2$ for every $z\in T_1$. This contradicts
\eqref{bdfive}, since $|T_1|\ge1.8q$.

So $\zeta_{uu}>0$ for some $u\in\mathcal O$, and
$\zeta_{uu}=\mathcal Z_{uu}\le1$ by Lemma~\ref{bdanchor}.
\end{proof}

\subsection{Two classes give a contradiction}

\begin{proof}[Proof of Lemma~\ref{bdtwins}]
Take $u$ from Lemma~\ref{bdinduced}. Since the row sums of $\zeta$ are
two, there is $v\in\mathcal O$ with $v\ne u$ and $\zeta_{uv}=1$.

\paragraph{The second class.}
We first show that $\zeta_{vv}=1$. Let $x\in\mathcal V_u$. By
\eqref{bdfibers} each of $\mathcal U,\mathcal R$ gives $x$ one partner in
$\mathcal V_u$, and by Lemma~\ref{bdclasses} this is the same label $a$
for both. Each also gives one partner in $\mathcal V_v$, say $b$ for
$\mathcal U$ and $c$ for $\mathcal R$. Here $b\ne c$ since
$x\notin T_2$. Let $d$ be the $\mathcal R$-partner of $a$ in
$\mathcal V_v$. In the same way $\mathcal U_{ad}=0$. Comparing
$\mathcal U\mathcal R$ and $\mathcal R\,\mathcal U$ at $(x,d)$ gives
\[
 \mathcal R_{ad}+\mathcal R_{bd}=\mathcal U_{ad}+\mathcal U_{cd}.
\]
So $\mathcal U_{cd}>0$ and $\zeta_{vv}>0$. Since $\zeta_{vu}=1$, we get
$\zeta_{vv}=1$. It follows that every label of
$\mathcal V_u\cup\mathcal V_v$ has one partner in its own class, common
to both matrices, and one in the other class.

\paragraph{The choice of a label.}
For each choice of $\mathcal S$ let $\mathcal M_{\mathcal S}$ be the set
of labels which, for some $a\in\mathcal V_u$, see two distinct members of
the set consisting of $a$ and its $\mathcal S$-partners. Such a set has
at most three members, and two distinct labels have at most three common
neighbors. So $|\mathcal M_{\mathcal S}|\le9q$. Every label is an
$\mathcal S$-partner of at most two labels, and
$|T_0|\ge N-4.1q>36q$. We can therefore choose $x\in T_0$ with no
$\mathcal U$-partner in $\mathcal M_{\mathcal U}$ and no
$\mathcal R$-partner in $\mathcal M_{\mathcal R}$.

The label $x$ is an outside label, since $N(o)=T_2$. Let
$a\in\mathcal V_u$ and $b\in\mathcal V_v$ be the members of the two
classes that $x$ sees, and let $a',b'$ be their partners in their own
classes.

\paragraph{The common entry.}
Consider either choice of $\mathcal S$. As $a$ is an
$\mathcal S$-partner of $a'$ seeing $x$, some $\mathcal S$-partner $y$
of $x$ sees $a'$. Let $w\in\mathcal V_v$ be the member of this class
that $y$ sees. By \eqref{bdswap} some $\mathcal S$-partner of $w$ sees
$x$. It lies in $\mathcal V_u\cup\mathcal V_v$, so it is $a$ or $b$. If
it were $a$, then $y$ would see the two distinct $\mathcal S$-partners
$a',w$ of $a$ and belong to $\mathcal M_{\mathcal S}$, which was
excluded. So it is $b$, and $w=b'$.

Thus for each $\mathcal S$ some $\mathcal S$-partner $y_{\mathcal S}$ of
$x$ sees both $a'$ and $b'$. The labels $a',b'$ do not depend on
$\mathcal S$. As $x\in T_0$, we have $y_{\mathcal U}\ne y_{\mathcal R}$.
So $a',b'$ have two common neighbors and $\mathcal R_{a'b'}>0$. Then
$y_{\mathcal R}$ sees $a'\in\mathcal V_u$ and its $\mathcal R$-partner
$b'$, so $y_{\mathcal R}\in\mathcal M_{\mathcal R}$. This contradicts
the choice of $x$.
\end{proof}

This completes the proof of Lemma~\ref{fewimpossible}. With it the
proofs of Proposition~\ref{short}, Theorem~\ref{blanket} and
Lemma~\ref{rem} are complete, and so are those of the theorems deduced
from Lemma~\ref{rem} in Section~\ref{sec:recovery}.

\section{Questions}\label{sec:questions}

Theorem~\ref{evenbound} ends when the absolute points are exhausted,
and Theorem~\ref{nearminimum} ends slightly earlier. We ask what
happens just beyond each of these ranges.

\begin{question}[The threshold at $2t=q$]\label{lastvalue}
Let $q$ be a sufficiently large even integer. Does every graph on
$N$ vertices with $E+q/2$ edges and fewer than
$(q/2+1)(q-1)-1$ four-cycles contain a polarity graph of order $q$?
\end{question}

At the minimum $q(q-1)/2$ the answer is yes by
Theorem~\ref{evenbound}. Lemma~\ref{thresholdexample} applies at
$2t=q$ and shows that, for powers of two, the number in the question
cannot be increased. The theorems of this paper do not cover the
counts
\[
           \tfrac12q(q-1)+s\qquad(1\le s\le q-3).
\]
Only one step of our proof is absent in this range. If such a graph
has a spanning $C_4$-free subgraph with at least $E-q/200$ edges,
then the argument in Section~\ref{sec:nearminimum} gives the
polarity graph, since Lemmas~\ref{recoverprice} and~\ref{manycut}
hold for all $2t\le q$. The obstacle is the shortfall estimate. With
$q(q-1)/2+s$ four-cycles, \eqref{slotidentity} gives only
\[
                         \Delta\ge4q+2-4s,
\]
which no longer exceeds the value $4q$ allowed by the comparison in
Lemma~\ref{shortupper}. Small shortfalls are then consistent with
both counts, and the matrix argument of Section~\ref{sec:boundary}
uses the bound $q(q-1)/2$ on the number of four-cycles. At $2t=q-2$
the degree deficits add up to three, and with $t(q-1)+s$ four-cycles
the same identity gives $\Delta\ge8q-2-4s$. This is close to $4q$ when
$s$ is close to $q$. The matrix argument would then have to allow
three units of deficit, while Section~\ref{sec:boundary} treats one.
Theorem~\ref{nearminimum} therefore omits this value of $t$. We do not
pose it as a question, since the shortfall estimate in the development
described in Appendix~\ref{sec:formal} covers graphs with three units
of deficit. We do not carry out the corresponding extension of
Section~\ref{sec:boundary} here.

\begin{question}[One edge past the matching]\label{pastend}
Let $q$ be a sufficiently large power of two and put $t=q/2+1$.
Is $h(N,t)=t(q-1)+1$, and does every minimizer contain an $E$-edge
polarity graph?
\end{question}

The value $t(q-1)+1$ is attained. Take an $E$-edge polarity graph
with a matching of $q/2$ edges on its absolute points, and join the
unmatched absolute point $x$ to a matched one, $y$. The new edge lies
on the $q-1$ four-cycles that it closes with paths of the polarity
graph, and on one further four-cycle through the partner of $y$ and
the nucleus. Among the graphs that contain an $E$-edge polarity graph
this is the minimum. Indeed $t(q-1)$ four-cycles would require the
$t$ added edges to form a matching on the $q+1$ absolute points, by
the proof of Theorem~\ref{linear}, and $2t>q+1$.

For arbitrary graphs Theorem~\ref{evenbound} gives much less. A graph
with $E+q/2+1$ edges has a four-cycle, and deleting an edge of it
leaves at least $q(q-1)/2$ others. Hence
\[
     \tfrac12q(q-1)+1\le h\bigl(N,\tfrac q2+1\bigr)
                     \le\tfrac12q(q-1)+q .
\]
Our method loses its starting point here. The sum $k-2t$ of the
degree deficits is now $-1$, and a graph with at most $t(q-1)+1$
four-cycles is only known to satisfy $\Delta\ge2$. The same change of
sign occurs for every $t>q/2$. This is also the first case left open
by Theorem~\ref{fullinterval} in the second question of He, Ma and
Yang recalled in Section~\ref{sec:earlier}.

\paragraph{What the supplement establishes.}
For sufficiently large even $q$, the Lean supplement gives three
additional bounds whose proofs are not included in the text.
With $E+t$ edges and fewer than $(t+1)(q-1)-1$ four-cycles, the
unique polarity graph persists also at $2t=q-2$
(\code{TwoB.persistence}). At $2t=q$, \code{TwoB.near\_last}
gives a positive answer to Question~\ref{lastvalue} for the subrange
$8\cdot10^{55}s\le q$ of the excess $s$ defined above.
With $E+q/2+1$ edges, \code{TwoB.next\_gap} gives strictly more
than $q(q-1)/2+q/(8\cdot10^{55})$ four-cycles. This leaves the
exact value in Question~\ref{pastend} open.

\appendix
\section{The formal statements and their relation to the text}
\label{sec:formal}

The supplement attached to this paper consists of the base
project \cite{lean} and a new collection of files, \code{TwoB}.
Theorems~\ref{fullinterval}, \ref{evenbound} and~\ref{nearminimum}
are formalized in \code{TwoB/Statement.lean}. The first two
statements also allow $t=0$. Existence of the extremal construction
is asserted for powers of two. For general even $q$ the classification
is an equivalence, with no assumption of existence.

In the base project, \code{HMY.full\_interval} gives the minimum
and its attainment for sufficiently large powers of two.
The declaration \code{HMY.even\_full\_classification} gives the
lower bound and the equality criterion for sufficiently large even $q$.

The file \code{Solution.lean} restates the two main declarations with
elementary definitions. There a polarity graph is obtained by clearing
the diagonal of a symmetric zero-one matrix of order $N$ with row sums
$k$ in which distinct rows meet at most once. By
Section~\ref{sec:linear} such a matrix is the incidence matrix of a
polarity. The third theorem of the file combines attainment and
classification for large powers of two.

\paragraph{Graphs and polarities.}
The files \code{TwoB} state the theorems for graphs. A graph is a finite
set of unordered pairs without loops, and a four-cycle is identified by its four
edges. The base project counts ordered quadruples, and
\code{TwoB.squares\_eight} and \code{TwoB.cycles\_copies} give the
factor eight between the two counts. A polarity graph is defined by a
symmetric matrix with row sums $k$ in which distinct rows have one
common entry. By \code{TwoB.polarity\_geometric} this is the same as
the graph of a polarity of a projective plane of order $q$. The file
\code{TwoB/Statement.lean} states Theorems~\ref{fullinterval},
\ref{evenbound} and~\ref{nearminimum} in terms of a plane, a polarity
and a matching.

\paragraph{The class of graphs in the finite estimates.}
The class of Definition~\ref{candidate} is \code{TwoB.Narrow}, and
\code{TwoB.Narrow.short} proves Proposition~\ref{short} with the
reduction of the text to a single vertex of degree $q$. The file
\code{TwoB/Route.lean} derives the cover, the removal step and the
classification from this estimate. Most lemmas of the base project are
stated for a larger class, which also contains graphs with three units
of degree deficit. They hold for the class of the text without change.
The proof of \code{TwoB.removal\_wide}, which reaches the
threshold $(t+1)(q-1)-1$ also at the additional value $2t=q-2$, needs the
shortfall estimate for the larger class.

\paragraph{Constants.}
Some lemmas of the base project have larger constants than the
text. The files \code{TwoB} prove Lemmas~\ref{refinedmass},
\ref{mixedbound}, \ref{droppedlemma}, \ref{shortupper},
\ref{rmresidual}, \ref{rmswitch}, \ref{rmlocalfourth} and
\ref{rmrowbounds} with the constants of the text. For
Lemma~\ref{rmresidual} this includes the displayed estimates of its
proof, for example \eqref{rmresmass}, \eqref{rmexpense},
\eqref{rmressize}, \eqref{rmexternal} and \eqref{rminternal}. The same
holds for the bounds of Section~\ref{sec:boundary} up to
Lemma~\ref{bdnear}, and \code{TwoB/Lifted.lean} completes the matrices
from these bounds. The last choice in the proof of Lemma~\ref{bdtwins}
avoids at most $27k$ labels in the base project and at most $9q$ in the
text. The bound $9q$ is \code{TwoB.shared\_size}.

The two base declarations use the larger class of graphs. In
contrast, \code{TwoB.Narrow.short} uses the single-deficit case of
Section~\ref{sec:boundary}.

\paragraph{Stability.}
The text uses Theorem~3.1 of \cite{hmy4}. For this input the three
main theorems in \code{TwoB} use \code{HMY.even\_stability}, which
is proved internally. We describe the argument in
Section~\ref{sec:formalstability}.

\paragraph{Counting conventions.}
In the base project $\operatorname{marks}(G)=2e(G)$, the target degree
sum is $2E$, and four-cycles are counted as ordered quadruples, eight
for each. The conclusion of Lemma~\ref{rem} and the hypothesis of
Lemma~\ref{stab} read
\[
        100\bigl(2E-2e(K)\bigr)\le q,\qquad
          4\bigl(2E-2e(K)\bigr)\le q ,
\]
respectively. The threshold in \code{HMY.Full.uniform\_removal} is an
integer $m\ge10^{1850}$ such that the conclusion holds for all $q\ge m$.
This does not say that $10^{1850}$ itself suffices.

The table gives the names of selected declarations in the attachment.
The correspondence is at the level of statements. The written proofs
are separate mathematical arguments.

\begin{center}
\small
\begin{tabular}{@{}p{0.40\linewidth}p{0.56\linewidth}@{}}
\toprule
In the text & Declaration in the supplement\\
\midrule
Theorem~\ref{fullinterval} & \code{TwoB.full\_interval\_geometric}\\
Theorem~\ref{evenbound} & \code{TwoB.even\_bound\_geometric}\\
Theorem~\ref{blanket} & \code{TwoB.cover\_graphs}\\
Theorem~\ref{nearminimum} & \code{TwoB.near\_minimum\_geometric}\\
Lemma~\ref{polarpaths} & \code{TwoB.polar\_path\_sets}\\
Equation~\eqref{singlecount} & \code{TwoB.count\_new}\\
Theorem~\ref{linear} & \code{TwoB.linear\_graphs}\\
Lemma~\ref{rem} & \code{TwoB.deletion\_lemma}\\
Lemma~\ref{stab} & \code{TwoB.stability\_graphs}\\
Lemma~\ref{recoverprice} & \code{TwoB.surviving\_paths}\\
Lemma~\ref{manycut} & \code{TwoB.many\_cut\_graphs}\\
Lemma~\ref{separation} & \code{TwoB.separation\_graphs}\\
Lemma~\ref{repair} & \code{TwoB.repair\_graphs}\\
Lemma~\ref{thresholdexample} & \code{TwoB.threshold\_example}\\
Lemma~\ref{farexample} & \code{TwoB.far\_example}\\
Proposition~\ref{short} & \code{TwoB.Narrow.short}\\
Lemma~\ref{shortupper} & \code{TwoB.short\_upper}\\
Proposition~\ref{cvuniform} & \code{TwoB.ample\_cover}\\
Lemma~\ref{rmresidual} & \code{TwoB.residual\_removal}\\
Proposition~\ref{rmuniform} & \code{TwoB.ample\_removal}\\
Lemma~\ref{fewimpossible} & \code{TwoB.shortfall\_by\_levels}\\
Lemma~\ref{bdnear} & \code{TwoB.Level.near\_correction}\\
Proposition~\ref{bdlift} & \code{TwoB.Level.commuting\_pair}\\
Lemma~\ref{bdtwins} & \code{TwoB.no\_commuting\_pair}\\
\bottomrule
\end{tabular}
\end{center}

For Proposition~\ref{sunrange}, \code{TwoB.sunrange\_graphs}
takes the three cited results of Sun as an explicit hypothesis
(\code{TwoB.SunTheorems}). The three main theorems do not depend
on this input.

\paragraph{Reproducing the checks.}
In \code{anc/lean} run \code{python3 -I reproduce.py} to restore
the sources and check their digests. In the resulting \code{project}
directory run \code{lake exe cache get}, then \code{lake build}
and \code{lake env lean AuditFull.lean}.
The local checks used Lean~4.37.0 and cached dependencies
(Mathlib revision \texttt{b19a33db3379}). The kernel replay
covered 317 modules in \code{HMY} and 38 in \code{TwoB}.
The axiom audit of 206 declarations and three wrapper theorems
in \code{Solution.lean} returned only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
Mathlib was not separately replayed. These are local checks.

\subsection{The stability argument in the development}
\label{sec:formalstability}

The text does not use this subsection. It explains how the
development obtains the containment in Lemma~\ref{stab}.

The general even-order result is \code{HMY.even\_stability}. Its
inputs are a $C_4$-free graph $K$ on $N$ vertices, the condition
$4(2E-2e(K))\le q$, evenness and the large-order hypothesis
\code{HMY.Large} of the development. The latter holds for all
sufficiently large $q$. In describing the reduction we take $q$
large enough also for the numerical comparisons below. We specify
the diagonal selection and packing inputs at their applications on
$N$ labels. The auxiliary matrices in this subsection may have
ones on the diagonal. A diagonal one counts once in the row sum.

\paragraph{Choosing a graph with an exchange inequality.}
Among all $C_4$-free graphs $G$ on the same vertices, maximize
\[
                   3e(G)-|E(K)\triangle E(G)|.
\]
The set of choices is finite and contains $K$. Comparison with $K$
gives
\begin{equation}\label{scoregain}
 |E(K)\triangle E(G)|\le3(e(G)-e(K)),\qquad e(G)\ge e(K).
\end{equation}
For any other $C_4$-free graph $G'$ on these labels put
$r=|E(G')\setminus E(G)|$ and $s=|E(G)\setminus E(G')|$.
The triangle inequality for symmetric difference and maximality
give $3(r-s)\le r+s$. In particular $r\le2s$, which implies the
exchange condition $r\le101s$ used in the structural reduction.
This is the choice made in \code{HMY.score\_best}.

We need two numerical consequences. First, the total degree
deficit of $G$ satisfies
\begin{equation}\label{stabledeficit}
 F_G:=Nk-2e(G)\le k+q/4=5q/4+1.
\end{equation}
Second, every vertex of $G$ has degree greater than $q/10$.
To prove the second assertion, consider a $C_4$-free graph $Z$
on $n=N-1=kq$ vertices, and put $b_i=k-d_Z(i)$,
$B_Z=\sum_i b_i$. Counting ordered pairs of distinct neighbors
of each vertex gives
\[
 nkq-(2q+1)B_Z+\sum_i b_i^2
       =\sum_i d_Z(i)(d_Z(i)-1)\le n(n-1).
\]
Since $b_i^2\ge b_i$ for every integer $b_i$, this implies
$2qB_Z\ge n$ and hence $B_Z\ge k/2$. As $nk=2E$, we obtain
\begin{equation}\label{smallerorder}
                         e(Z)\le E-k/4.
\end{equation}
Apply this to $G-w$ for any $w$. We get
$d_G(w)\ge k/4-q/8>q/10$. The same estimate
\eqref{smallerorder} applies to the edge count of a $C_4$-free
graph on $N$ vertices with an isolated vertex, by discarding that
vertex. These are the two uses of the smaller-order bound in the
stability proof.

\paragraph{The two structural alternatives.}
The calls to \code{initial\_bounds} and \code{sparse\_diagonal} in
the proof of \code{HMY.even\_stability} use the symmetry and
four-cycle-freeness of $G$, the order $N$, the degree bounds just
obtained, the large-order hypothesis and the exchange inequality.
The diagonal selection and the ensuing dichotomy are structural
inputs from~\cite{lean}. We describe the consequences used here.

In the first alternative there are distinct vertices $i,w$ and
disjoint sets $S\subseteq N_G(i)\setminus\{w\}$ and
$T\subseteq N_G(w)\setminus\{i\}$ such that the neighborhoods of
$x$ and $y$ in $G$ are disjoint for every $x\in S$, $y\in T$.
Delete both stars at $i,w$ and put back the star at $i$ with
neighbor set $S\cup T$. The size guarantees on these two sets give,
for the resulting graph $G'$,
\[
 1000\bigl(2e(G)-2e(G')\bigr)\le q
 \qquad\text{in }\code{HMY.SplitSets.near\_marks}.
\]
To see why the change preserves four-cycle-freeness, consider two
members of $S$. Their only possible common neighbor in $G$ was $i$.
For two members of $T$ it was $w$. A pair across $S,T$ had no
common neighbor at all. Thus after deleting the stars no two
members of $S\cup T$ have a common neighbor. Inserting the new
star creates no four-cycle. But $w$ is now isolated, whereas
\[
 e(G')\ge E-q/8-q/2000>E-k/4.
\]
This contradicts \eqref{smallerorder}.

In the other alternative the diagonal selection gives a symmetric
zero-one matrix $B_0$ with off-diagonal graph $G$ in which distinct
rows meet at most once. For such a matrix $B$ denote its row support
by $B(i)$ and put $f_B(i)=k-|B(i)|$. In this alternative
$f_{B_0}(i)^+\le10^7$ everywhere. Together with the sparsity of
the selected diagonal this gives
\begin{equation}\label{diagonalsmall}
          \sum_{x\in B_0(i)} f_{B_0}(x)^+\le q/10^{11}
                 \qquad\text{for every }i
\end{equation}
by \code{HMY.Sparse.pre\_small}. The point of this bound is that
it allows us to fill further diagonal entries while controlling
both the sign and the size of every remaining deficit.

\paragraph{Filling the diagonal.}
For a symmetric matrix $B$ of this kind, let $\mu_B(i)$ be the
number of other rows disjoint from row $i$. Each column in $B(i)$
accounts for $|B(x)|-1$ other rows, with $x$ the column label.
These other rows are all different, so
\begin{equation}\label{stablemiss}
 \mu_B(i)=N-1-\sum_{x\in B(i)}(|B(x)|-1)
          =qf_B(i)+\sum_{x\in B(i)}f_B(x).
\end{equation}
If $f_{B_0}(i)\le-1$, the right side is negative by
\eqref{diagonalsmall}. Thus all deficits are nonnegative.

Choose a maximal extension $B$ of $B_0$ by diagonal ones that
preserves the condition on intersections of distinct rows.
A full row of $B_0$ cannot acquire a diagonal one. Indeed, to add
one at $i$ all the rows indexed by $B_0(i)$ would have to be
disjoint from row $i$ beforehand, since afterwards they would all
meet it in column $i$. For a full row this would require
$\mu_{B_0}(i)\ge k$, contrary to \eqref{stablemiss} and
\eqref{diagonalsmall}. Hence
\[
 0\le f_B(i)\le10^7,\qquad
 \sum_{x\in B(i)}f_B(x)\le q/10^{11}+10^7\le q/10^{10}.
\]
The bound on the sum uses the fact that each row acquires at most
its own label, while the deficits at old entries can only decrease.
At every still missing diagonal entry $i$ we have $(B^3)_{ii}>0$.
Otherwise adding that entry could not complete a rectangle of four
ones in two distinct rows and two distinct columns. These are the
additional properties obtained by \code{HMY.Sparse.tighten}.

\paragraph{Why a remaining deficit would require one more label.}
Put $T=\{i:f_B(i)>0\}$. The augmentation result
\code{HMY.Budget.augment\_one} applies to this tightened matrix
with the exchange and size conditions above and $F_G\le2q-2$,
which follows from \eqref{stabledeficit}. If $T$ is nonempty, it
produces a symmetric zero-one matrix $C$ on $N+1$ labels, of
constant row sum $k$, with distinct rows meeting at most once and
with at most $F_G-q+1$ diagonal ones.

Here is how the packing and completion inputs of that result give
the stated cost. The packing step in its proof gives
$f_B(i)=\one_{\{i\in T\}}$, pairwise disjoint row supports for the
members of $T$, and
\[
                         q-10^{18}\le |T|\le k.
\]
Adjoin an unlooped label $*$ with precisely the old neighbors $T$,
adding the symmetric entries in column $*$ as well. Old rows which
now meet in column $*$ were disjoint. The new row meets each old
row in at most one column, since two members of $T$ in an old row
would contradict the disjointness of their supports by symmetry.
All old rows now have size $k$. The deficit of the new row is
$k-|T|$, between zero and $10^{18}+1$.

The small-deficit completion used here is
\code{HMY.complete\_cost}. It applies to a symmetric matrix with
intersections of distinct rows of size at most one, nonnegative
row deficits of total at most $10^{20}$, the large-order condition
and size $N+h$ with $0\le h\le3$. Here $h=1$. It supplies a
symmetric regular extension with the same intersection bound.
Every full row is unchanged in an extension of row sum $k$.
Thus the only possible further entry is the new diagonal one, and
$k-|T|\le1$. In particular $|T|\ge q$.

If $b(B)$ is the number of diagonal ones of $B$, then
$F_G=\sum_i f_B(i)+b(B)=|T|+b(B)$, because clearing the diagonal
recovers $G$. The resulting regular matrix $C$ therefore satisfies
\begin{equation}\label{extraupper}
             b(C)\le b(B)+1\le F_G-q+1\le q/4+2.
\end{equation}
The following parity argument excludes this possibility.

\begin{lemma}[Diagonal ones on $N+1$ labels]\label{extraloops}
Let $q\ge1$ be even. A symmetric zero-one matrix $C$ on $N+1$
labels with row sum $k$ and distinct rows meeting at most once has
more than $q/3$ diagonal ones.
\end{lemma}
\begin{proof}
Each row meets exactly $kq$ other rows among the $kq+1$ available,
so it misses exactly one. These missing pairs form a perfect
matching. Let $\pi$ be the partner involution and $P$ its
permutation matrix. Then
\[
                         C^2=qI+J-P.
\]
Since $CJ=JC=kJ$, the matrices $C$ and $P$ commute. In particular
$C_{ij}=C_{\pi(i)\pi(j)}$.

Let $X$ consist of the labels $i$ for which $C(i)$ contains no
label carrying a diagonal one, and put $Z=V(C)\setminus X$, where
$V(C)$ denotes the label set. For $i\in X$ we have $i\notin C(i)$.
The sum
\[
                    \sum_{j\in C(i)}|C(i)\cap C(j)|
\]
counts the ones of the symmetric submatrix on $C(i)$, whose
diagonal is zero. It is even. The $k$ summands are all one except
possibly the one for $j=\pi(i)$. Since $k$ is odd, we must have
$\pi(i)\in C(i)$.

Suppose $i,j\in X$ and $j\in C(i)$. Write $x=\pi(i)$ and
$y=\pi(j)$. We have $x\in C(i)$ and $j\in C(y)$. Commutation
gives $x\in C(y)$ as well. If $j\ne x$, then $i\ne y$, and rows
$i,y$ would meet in both $j$ and $x$. Thus $j=x$. Each row in
$X$ has at most one entry in $X$, so at least $q$ entries in $Z$.

Counting the entries across the cut gives $q|X|\le k|Z|$.
Moreover $|Z|\le k b(C)$ by counting incidences with the columns
whose labels carry diagonal ones. We conclude that
\[
       q(N+1)\le(2q+1)|Z|\le(2q+1)(q+1)b(C).
\]
Since $3(N+1)-(2q+1)(q+1)=q^2+5>0$, this implies $q<3b(C)$.
\end{proof}

\paragraph{Returning to the original graph.}
For $q>24$, Lemma~\ref{extraloops} contradicts
\eqref{extraupper}. Hence $T$ is empty, so $B$ on the original
$N$ labels is regular. A row meets $kq=N-1$ other rows, and thus
meets every other row exactly once. By the incidence argument in
Section~\ref{sec:linear}, $G$ is a polarity graph. In particular
$e(G)\le E$ by Lemma~\ref{nucleus}.

It remains to recover $K$ inside $G$, since the maximization of
the score allowed changes to edges of $K$. By \eqref{scoregain},
\[
      |E(G)\setminus E(K)|\le3(e(G)-e(K))\le3q/8.
\]
If $xy$ were an edge of $K$ outside $G$, Lemma~\ref{polarpaths}
would give at least $q-1$ edge-disjoint paths from $x$ to $y$ in
$G$. At least one of these paths survives in $G\cap K$, since
$3q/8<q-1$. The edge $xy$ would complete a four-cycle in $K$.
This proves $K\subseteq G$ and explains the final containment step
of the reduction.

\paragraph{The arithmetic version.}
There are two paths to the stability input in~\cite{lean}.
The argument with Lemma~\ref{extraloops} is the one used for
\code{HMY.even\_full\_classification}. The minimum statement
\code{HMY.full\_interval} uses \code{HMY.full\_classification}
and \code{HMY.base\_stability} under the additional hypothesis
\code{HMY.Arith}. In that reduction \eqref{stabledeficit} also
gives $F_G\le2q-4$ for large $q$. On $N$ labels the regular
extension to $N+1$ labels in the augmentation step is ruled out
there by \code{HMY.Arith.no\_extra}, using that $q-1$ is not a
square. The arithmetic hypothesis is available for sufficiently
large powers of two by \code{HMY.Arith.ofFour} and the eventual
large-order bound, since $4\mid2^a$ for $a\ge2$.
Both deductions use \code{HMY.Full.uniform\_removal} and the
surviving-path inequality \code{HMY.wide\_price}.

\paragraph{Research and writing.}
Yeongjun Kim directed the research. ChatGPT and Codex (OpenAI) contributed
to the mathematics, computations, formalization and writing. Claude Code
(Anthropic) contributed to drafting, formalization, internal proof checks
and revision.

\PrintPaperBibliography
\end{document}